\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{graphicx,array,bm,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={No Shape or Composite of Stable Centrosymmetric Solids Can Beat the Flexoelectric Coupling of Its Best Material},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\theoremstyle{definition}
\newtheorem{remark}{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[Limits for flexoelectric and ferroelectric bodies]{No Shape or Composite of Stable Centrosymmetric Solids Can Beat the Flexoelectric Coupling of Its Best Material}
\author{Dave Goel}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\bP}{\mathbf{P}}
\newcommand{\bD}{\mathbf{D}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bQ}{\mathbf{Q}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\bk}{\mathbf{k}}
\newcommand{\bn}{\mathbf{n}}
\newcommand{\bh}{\mathbf{h}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bG}{\mathbf{G}}
\newcommand{\bC}{\mathbb{C}}
\newcommand{\bH}{\mathbb{H}}
\newcommand{\bS}{\mathbb{S}}
\newcommand{\bT}{\mathbb{T}}
\newcommand{\beps}{\boldsymbol{\varepsilon}}
\newcommand{\bmeta}{\boldsymbol{\eta}}
\newcommand{\balpha}{\boldsymbol{\alpha}}
\newcommand{\bchi}{\boldsymbol{\chi}}
\newcommand{\bmu}{\boldsymbol{\mu}}
\newcommand{\bff}{\mathbf{f}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\epsz}{\varepsilon_0}
\newcommand{\epsb}{\varepsilon_b}
\newcommand{\epsp}{\varepsilon_\perp}
\newcommand{\epsD}{\varepsilon_D}
\newcommand{\epse}{\varepsilon_e}
\newcommand{\epsm}{\varepsilon_m}
\newcommand{\epst}{\boldsymbol{\varepsilon}_{\mathrm{tot}}}
\newcommand{\lameff}{\lambda_{\mathrm{eff}}}
\newcommand{\sigDW}{\sigma_{\mathrm{DW}}}
\newcommand{\dd}{\,\mathrm{d}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25721537}{December 28, 2026, 16:05 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/NKDXF.VJFBR}{mathpreprints.org/NKDXF.VJFBR}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
A strain gradient polarizes every insulating solid. The classical formula for this flexoelectric effect in thin beams has no upper limit as the thickness goes to zero. We prove a limit in three-dimensional strain-gradient elasticity. Take a body of any shape, composed in any way of centrosymmetric materials that are uniformly stable. Its electromechanical coupling factor $k^2$, the relative difference between its energies with open and with short-circuited electrodes, is strictly below the largest local coupling factor of its materials, whenever that value is positive. More precisely, $k^2$ is at most this value times the share of the strain gradients in the mechanical energy, taken at zero electric displacement. Very thin plates in constrained bending approach the limit of their bending channel. We also prove limits for ferroelectrics in the continuum theory of Landau, Ginzburg, and Devonshire. (1)~For a ball with isotropic gradient energy in a screening or insulating medium, we compute the lowest eigenvalue of the gradient and depolarization energy over all vector fields. For second-order transitions it decides when a small ball loses its polarization, and whether uniform polarization or a vortex appears first. For films we bound the corresponding critical thickness from both sides. (2)~For a laterally infinite ferroelectric layer on a dielectric layer, we show that the state of negative capacitance without domains has three regimes of thickness: its amplification is unbounded, or it has a finite cap, or the state is unstable for every finite dielectric layer. (3)~For a uniaxial quartic double well, we bound the energy barrier for switching from below, with explicit constants and without assuming a shape of the nucleus. In a weak field $E$, the bound grows like $E^{-5/2}$ in the bulk and like $h/E$ in a sufficiently thin film of thickness $h$ between ideal electrodes. (4)~In a film between ideal electrodes and without chiral interactions, we exclude localized stationary textures that are uniform across the film or purely of Bloch type, among them the corresponding polar skyrmions, if the uniform background has the lowest local energy and a standard dilation condition holds. Numerical computations illustrate the results.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/NKDXF.VJFBR}{mathpreprints.org/NKDXF.VJFBR} and \href{https://github.com/david44hello/paper_ferroelectric_and_flexoelectric_limits/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 16:05 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25721537}{doi:10.5281/zenodo.25721537} (latest \href{https://doi.org/10.5281/zenodo.25721536}{25721536}) \textperiodcentered{} \href{https://github.com/david44hello/paper_ferroelectric_and_flexoelectric_limits/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_ferroelectric_and_flexoelectric_limits/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\suppressfloats[t]
\begin{table}[t]
\centering
\caption{What was known, and what this paper proves. The exact hypotheses stand in the theorems.}
\label{tab:known_new}
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.12\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}@{}}
\toprule
Question & Known before & Proved here \\
\midrule
Flexoelectric coupling &
Stability bounds for the flexoelectric coefficients of a bulk material~\cite{Yudin2014,Yudin2015}; formulas for thin beams whose response grows as the thickness decreases~\cite{Majdoub2008,Majdoub2009}; a one-dimensional criterion for modulated phases~\cite{Morozovska2016} &
For stable bodies of any shape and composition, the coupling factor is at most the largest local one times the share of the strain gradients in the mechanical energy, for given displacements and for given loads; exact value for plates in constrained bending; exact stability margin from strain compatibility along $[100]$ in cubic crystals of class $m\bar3m$; lower bounds for the barrier when a strain gradient switches a ferroelectric (Theorem~\ref{thm:flexo}) \\ \addlinespace
Small particles and films &
Critical thickness in one-dimensional models with screening~\cite{Mehta1973,Junquera2003}; the curling mode of a sphere~\cite{Frei1957,Brown1963} and vortices in ferroelectric spheres~\cite{Levanyuk2013}; instability of screened films toward domains in a scalar model~\cite{Bratkovsky2006} &
The lowest eigenvalue of a ball over all vector fields and for any screening length, with all ground states at the radius where uniform polarization and vortex have equal energy; positive lower bounds for every connected Lipschitz body; two-sided bounds for films; an explicit condition under which domains lower the critical thickness (Theorem~\ref{thm:depol}) \\ \addlinespace
Negative capacitance &
The one-dimensional criterion~\cite{Salahuddin2008}; limits set by domains~\cite{Cano2010,Ravindran2023}; the dispersion relation of a bilayer in a scalar model and an approximate critical thickness for domain splitting~\cite{Eliseev2022} &
Three regimes of the ferroelectric thickness, with a finite cap for the amplification in the middle one; an exact identity for the energy-equivalent capacitance in hysteresis-free equilibrium, and an upper bound for the domain energy (Theorem~\ref{thm:nc}) \\ \addlinespace
Switching &
The $E^{-5/2}$ law for ellipsoidal nuclei~\cite{Landauer1957}; thin films~\cite{KayDunn1962}; scaling laws for sharp interfaces without an assumed shape~\cite{Knupfer2011,Knupfer2018,Knupfer2022} &
Lower bounds with explicit constants for diffuse interfaces and polarization of variable length, $E^{-5/2}$ in the bulk and $h/E$ in thin shorted films; no critical thickness for a model antiferroelectric at zero field (Theorem~\ref{thm:switching}) \\ \addlinespace
Polar skyrmions &
Scaling arguments~\cite{Derrick1964,Pohozaev1965}; observation of polar vortices and skyrmions~\cite{Yadav2016,Das2019} &
In shorted films without chiral interactions, no localized stationary texture that is uniform across the film, uniaxial, or purely of Bloch type, around a uniform background of lowest energy and under a dilation condition (Theorem~\ref{thm:skyrmion}) \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig5_flexo_mindlin_lifshitz.pdf}
\caption{The flexoelectric limit. (a)~Coupling factor of plates in constrained bending against their thickness $h$, in units of the material length $\ell_{\mathrm{SG}}$: computed values (circles) and formula \eqref{eq:thm5_plate} (solid line). The classical formula without strain-gradient stiffness (dashed) grows without limit, while the coupling factor stays below the material value $0.40$ (dotted). Squares show six composites, and the bar above each square is its bound from Theorem~\ref{thm:flexo}(b). (b)~Computed amplitude of a modulated polarization in a cubic crystal against the gradient stiffness $G$. A criterion that ignores the compatibility of strains for plane waves along $[100]$ gives the threshold $1.08$. With compatibility, the largest threshold over all directions is $0.81$, or $0.79$ with the fourth-order term of the computation. (c)~Published flexoelectric coefficients against a scale for bending that we estimate for $\mathrm{SrTiO}_3$ from the measurement in \cite{Harbola2021}; the other values are from \cite{Kolodziej2024,Hong2013}. Panel~(c) compares orders of magnitude and does not test the theorem.}
\label{fig:thm5}
\end{figure}

When an insulating crystal is bent, one side is stretched and the other compressed. This strain gradient polarizes the crystal, even if its symmetry forbids piezoelectricity. The effect is called flexoelectricity \cite{Tagantsev1986,Maranganti2006,Yudin2013,Zubko2013}. Since gradients of a given strain are larger in smaller bodies, it is strong at the nanoscale, where it can even switch a ferroelectric \cite{Lu2012}. Ferroelectric crystals have a polarization of their own. It can vanish in thin films \cite{Junquera2003,Fong2004}, form vortices and skyrmions \cite{Yadav2016,Das2019}, and give a negative capacitance \cite{Salahuddin2008,Zubko2016}. Much of the theory of these effects uses one-dimensional or scalar models, or assumes the shape of a domain. In this paper we prove limits for vector fields in three dimensions. Table~\ref{tab:known_new} shows what was known and what we prove. We begin with the result in the title, which is part~(b) of Theorem~\ref{thm:flexo}.

\paragraph{The flexoelectric limit.} Let $\Omega$ be a bounded connected body with Lipschitz boundary. Its material is centrosymmetric, so there is no piezoelectric effect, but otherwise it can vary from point to point. We describe it by Mindlin's strain-gradient elasticity \cite{Mindlin1968} with flexoelectric coupling. The body carries electrodes, and its displacement is prescribed on a part of the boundary. Let $U_{\mathrm{SC}}$ be the lowest energy when the electrodes are short-circuited, and $U_{\mathrm{OC}}$ the lowest energy when no charge can flow. The difference is the part of the energy that the electrical coupling can convert, so
\[
k_{\mathrm{eff}}^2=1-\frac{U_{\mathrm{SC}}}{U_{\mathrm{OC}}}
\]
measures the coupling of the whole body. At each point the material has its own coupling factor $\kappa_D^2(\bx)$, defined in \eqref{eq:kappa_def}. It is the largest fraction of the energy of a strain gradient, taken at zero electric displacement, that the electrical coupling can remove. Let $\kappa_{\max}^2$ be the supremum of $\kappa_D^2$ over the body. Stability of the material means that $\kappa_{\max}^2<1$ and that the strain-gradient stiffness at fixed electric displacement is uniformly positive. We prove that, for every prescribed displacement that is not a rigid motion,
\begin{equation}
\label{eq:intro-ceiling}
k_{\mathrm{eff}}^2\;\le\;\kappa_{\max}^2\,\frac{S}{E+S}\;<\;\kappa_{\max}^2
\qquad\text{if }\kappa_{\max}^2>0 .
\end{equation}
Here $E$ is the elastic energy and $S$ the energy of the strain gradients at zero electric displacement, both for the displacement with short-circuited electrodes. The reason is short. If no charge can flow, a vanishing electric displacement $\bD=0$ is allowed. Hence $U_{\mathrm{OC}}\le E+S$. On the other hand, the electrical coupling can lower the energy of a strain gradient at each point at most to the fraction $1-\kappa_D^2(\bx)$ of its value. Hence $U_{\mathrm{SC}}\ge E+S-\kappa_{\max}^2S$. The two estimates give the first inequality in \eqref{eq:intro-ceiling}. The second one is strict, because a strain gradient requires a strain, so $E>0$. The same bound holds when the body is loaded by forces. Neither the shape of the body nor the arrangement of its materials can therefore raise the coupling factor above that of the best material. They can only bring it closer to this limit, for example by raising the share $S/(E+S)$ of the strain gradients.

For a homogeneous plate of thickness $h$ in constrained cylindrical bending, the coupling factor is
\[
k_{\mathrm{eff}}^2(h)=\kappa_{\mathrm{bend}}^2\,\frac{12\,\ell_{\mathrm{SG}}^2}{h^2+12\,\ell_{\mathrm{SG}}^2},
\]
where $\ell_{\mathrm{SG}}$ is a material length and $\kappa_{\mathrm{bend}}^2\le\kappa_{\max}^2$ is the coupling factor of the strain gradient that bending produces. If the strain-gradient stiffness is neglected, the denominator is $h^2$, and the formula grows without limit as $h\to0$ (Figure~\ref{fig:thm5}(a)). The theorem also treats the instability of a crystal toward a modulated polarization, and it bounds from below the barrier that a strain gradient must overcome to switch a ferroelectric.

\paragraph{Small particles and films.} A uniformly polarized body carries charges on its surface, and their field opposes the polarization. Polarization that turns within the body can avoid these charges, but then it costs gradient energy. For a ball of radius $R$ with isotropic gradient stiffness $g$, we compute the smallest value $\Lambda_1$ of the gradient energy plus the depolarization energy, relative to $\frac12\int|\bP|^2$, over all vector fields. In an insulating medium of permittivity $\epsm$ it is
\[
\Lambda_1(B_R)=\min\!\Big(\frac{1}{\epsz(\epsb+2\epsm)},\;\frac{g\,\beta_{1,1}^2}{R^2}\Big),\qquad \beta_{1,1}=2.0815\ldots,
\]
where $\epsb$ is the background permittivity of the ball. The first value belongs to uniform polarization. The second belongs to a vortex without any charge, the curling mode that is known from small magnets \cite{Frei1957,Brown1963} and from ferroelectric spheres \cite{Levanyuk2013}. Theorem~\ref{thm:depol} contains the general formula for a medium that screens charges. If the local energy density lies above $-\frac12|\alpha_{\mathrm{env}}|\,|\bP|^2$, measured from its value at $\bP=0$, the unpolarized state is the only state of lowest energy whenever $|\alpha_{\mathrm{env}}|<\Lambda_1(B_R)$. For films between electrodes we enclose the corresponding eigenvalue between two bounds, and we give an explicit condition under which domains lower the critical thickness, defined by this eigenvalue, below that of the one-dimensional theory.

\paragraph{Negative capacitance.} At zero polarization the energy of a ferroelectric layer is concave. A dielectric layer in series can stabilize this state, and the capacitance of the stack is then larger than that of the dielectric layer alone \cite{Salahuddin2008}. In the one-dimensional theory this works whenever the dielectric layer is thicker than a threshold $t_{D,c}^{\mathrm{1D}}$, and the amplification $(1-t_{D,c}^{\mathrm{1D}}/t_D)^{-1}$ has no upper limit as its thickness $t_D$ approaches the threshold. Domains change this picture \cite{Cano2010}. For layers of infinite lateral extent and under the hypotheses of Theorem~\ref{thm:nc}(a), we prove that there are two thicknesses $0<t_F^{\mathrm{low}}<t_F^{\mathrm{NC}}<\infty$ of the ferroelectric layer. Up to the first one, the one-dimensional result remains true. Between them, the state without domains is stable only for thicker dielectric layers, and its amplification has a finite cap. From the second one on, it is unstable for every finite thickness of the dielectric layer. For equilibrium states with domains and without hysteresis, we derive an exact relation between the energy-equivalent capacitance and the energy of the ferroelectric layer at zero average charge, and an upper bound for this energy (Theorem~\ref{thm:nc}).

\paragraph{Switching.} A field $E$ against the polarization favors the opposite orientation, but a small nucleus of it costs more energy in its wall and its stray field than it gains. Landauer \cite{Landauer1957} estimated the barrier for ellipsoidal nuclei. For isolated domains with sharp walls, Kn\"upfer, Muratov, Nolte, and Stantejsky proved scaling laws without assuming a shape \cite{Knupfer2011,Knupfer2018,Knupfer2022}. We consider the full vector model with diffuse walls and a quartic double well along the polar axis. We prove that in a sufficiently weak field every continuous path to a state of lower energy has to cross a barrier for which we give an explicit lower bound. As $E\to0$ this bound grows like $E^{-5/2}$ in the bulk. In a film of thickness $h$ between ideal electrodes it grows like $h/E$, as long as $h$ is below an explicit thickness $h_*(E)$. The same theorem shows that the antipolar state of a model antiferroelectric \cite{Kittel1951} has no critical thickness at zero field. It also gives the slope of the field at which the antipolar and the polar state have equal energy, as a function of the depolarization coupling, for uniform states along the axis (Theorem~\ref{thm:switching}).

\paragraph{Polar skyrmions.} Magnetic skyrmions are usually stabilized by a chiral interaction. Polar skyrmions have been observed in superlattices of ordinary ferroelectrics and dielectrics \cite{Das2019}. We ask what can stabilize them without a chiral interaction. We use the argument of Derrick and Pohozaev \cite{Derrick1964,Pohozaev1965}: if a texture is stationary, stretching it in the plane of the film should not change its energy to first order. In a film between ideal electrodes this excludes localized textures that are uniform across the thickness, purely uniaxial, or purely of Bloch type. The hypotheses are that the texture is stationary also with respect to this stretching, that the uniform background has the lowest local energy, and that the elastic strain follows locally. A polar skyrmion of this model therefore needs either electrodes that screen incompletely, or a polarization that varies across the film and has in-plane charges (Theorem~\ref{thm:skyrmion}).

\paragraph{Method.} In all five parts, the electrostatic energy is written as a maximum over potentials or a minimum over electric displacements. In several parts the transverse polarization, or in Theorem~\ref{thm:flexo} the whole polarization, can then be eliminated by a Schur complement, for each wave vector or at each point. For Theorem~\ref{thm:depol} we split the field into its mean and the rest. For Theorem~\ref{thm:switching} we prove an interpolation inequality with an explicit constant between the area of a wall, the stray-field energy, and the volume of a nucleus, and carry it over to diffuse walls by a suitable change of variable.

Section~\ref{sec:unified_functional} fixes the setting. Sections~\ref{sec:thm1} to~\ref{sec:thm5} state the results, and Section~\ref{sec:conclusion} discusses their scope and five open questions. Appendix~\ref{app:proofs} contains the proofs. Appendix~\ref{sec:numerics} reports numerical computations and compares scales with published data. The computations cover only some of the regimes. In particular, none of the bulk switching computations satisfies the hypotheses of the bulk bound for diffuse walls. Appendix~\ref{app:summary} lists the five theorems with their conditions in one table.

\subsection{Earlier work}
\label{sec:earlier}

\emph{Flexoelectricity.} The strain-gradient theory goes back to Mindlin \cite{Mindlin1968}, and the theory of the flexoelectric response to Tagantsev \cite{Tagantsev1986}; see \cite{Maranganti2006,Yudin2012,Yudin2013,Zubko2013,Edstrom2026,Zhen2026} for later work and reviews. Yudin, Ahluwalia, and Tagantsev \cite{Yudin2014,Yudin2015} derived upper bounds for the flexoelectric coefficients of a bulk material from its stability, with acoustic modes and strain compatibility taken into account. We take the stability of the material as a hypothesis and bound the coupling of a whole body. Majdoub, Sharma, and Cagin \cite{Majdoub2008,Majdoub2009} studied how the flexoelectric effect enhances the electromechanical response of thin beams. Morozovska et al.\ \cite{Morozovska2016} analyzed the thresholds of spatially modulated phases in a one-dimensional scalar model with second gradients. The criterion with $\gamma_4>0$ in Theorem~\ref{thm:flexo}(d) treats directions and polarizations in three dimensions.

\emph{Depolarization.} The one-dimensional theory of screening by electrodes is due to Mehta, Silverman, and Jacobs \cite{Mehta1973}. For the critical thickness of films see \cite{Pertsev1998,Junquera2003,Fong2004,Pertsev2007,Cheema2020}, and for stripe domains \cite{Kittel1946,Streiffer2002,Bratkovsky2001PRB,Bratkovsky2001PRL}. Bratkovsky and Levanyuk \cite{Bratkovsky2006} analyzed the instability of films with finite screening in a scalar model. Levanyuk and Blinc \cite{Levanyuk2013} studied the competition between homogeneous polarization and vortices in ferroelectric spheres.

\emph{Negative capacitance.} Salahuddin and Datta \cite{Salahuddin2008} proposed the effect; for multidomain states see \cite{Bratkovsky2001PRB,Zubko2016,Lukyanchuk2018}. Cano and Jim\'enez \cite{Cano2010} and Ravindran et al.\ \cite{Ravindran2023} found limits that domains impose. Eliseev et al.\ \cite{Eliseev2022} derived the dispersion relation of the bilayer in a scalar model and an approximate critical thickness of the dielectric layer. Equation \eqref{eq:thm2_root} becomes their relation when $\epsp(k)$ is replaced by $\epsb$. For magnets, whose magnetization has fixed length, Choksi, Kohn, and Otto \cite{Choksi1999} proved the scaling law of domain branching, and DeSimone et al.\ \cite{DeSimone2002} derived a reduced theory of thin films.

\emph{Switching.} For nucleation in ferroelectrics see \cite{Landauer1957,KayDunn1962,Tagantsev2010}. The scaling $V^{5/7}$ for the energy of an isolated domain of volume $V$, with its logarithmic factor, is due to \cite{Knupfer2018,Knupfer2022}; see also \cite{Knupfer2011}. It implies the exponent $-5/2$. New here are the explicit constant, the diffuse walls, the variable length of the polarization, and the bound for films.

\emph{Skyrmions.} Polar vortices and skyrmions were observed in \cite{Yadav2016,Das2019}; see also \cite{Lukyanchuk2024}. Our computations use the topological charge of Berg and L\"uscher \cite{Berg1981} and the elastic theory of Khachaturyan \cite{Khachaturyan1983}.

\section{Setting and notation}
\label{sec:unified_functional}

The polarization is a vector field $\bP=(\bP_\perp,P_z)$, where $z$ is the polar axis and $\perp$ marks the components in the plane, and $\bu$ is the elastic displacement with strain $\beps(\bu)=\frac12(\nabla\bu+\nabla\bu^\top)$. The tensors $\bC$ and $\bQ$ contain the elastic stiffnesses and the electrostriction coefficients, and $\bu_m$ is the displacement of the unpolarized reference state, which can be strained by a substrate. Expanding the elastic energy in \eqref{eq:master_energy} around the equilibrium $\bu_m$ of the unpolarized state moves the constant misfit energy and the linear coupling of $\bP\otimes\bP$ to $\beps(\bu_m)$ into the renormalized $f_{\mathrm{LGD}}$ and its envelope $\balpha_{\mathrm{env}}$. What remains is the residual
\[
\cE_{\mathrm{el}}^{\mathrm{res}}[\bP,\bu]=\frac12\int_\Omega\big(\beps(\bu-\bu_m)-\bQ:\bP\otimes\bP\big):\bC:\big(\beps(\bu-\bu_m)-\bQ:\bP\otimes\bP\big)\dd\bx\;\ge\;0 .
\]
The maximizer $\phi$ in \eqref{eq:depol_def} is the electrostatic potential of $\bP$. The relative background permittivity $\epsb$ collects the dielectric response of everything except $\bP$. The medium outside the body has relative permittivity $\epse$ and screens charges over the length $\lambda_s$. The value $\lambda_s=0$ stands for ideal electrodes, and we then call a slab \emph{shorted}. The value $\lambda_s=\infty$ stands for an insulator. We write $\T^2_L=(\R/L\Z)^2$ for a periodic cell of side $L$, $\Omega_{\mathrm{ext}}$ for the exterior of the body, and $\langle\cdot,\cdot\rangle$ for the scalar product of $L^2$. A hat marks unit vectors and Fourier coefficients, $\bk$ is the wave vector, in slabs the one in the plane, and $k=|\bk|$. We write $\bn$ for the outer unit normal, $\bS^3$ for the symmetric $3\times3$ matrices, and $x_+=\max(x,0)$. For symmetric matrices, $A\succ0$ means that $A$ is positive definite, and $A\succeq B$ that $A-B$ is positive semidefinite. A statement holds \emph{raywise} if it holds along $\epsilon\mapsto\epsilon\bP_*$ for each fixed $\bP_*$. The letters FE, DE, and AFE stand for ferroelectric, dielectric, and antiferroelectric, LGD for Landau--Ginzburg--Devonshire, and DMI for the Dzyaloshinskii--Moriya interaction, the chiral interaction of magnets. The labels TF, DF, DW, SG, and LB mean Thomas--Fermi, domain-free, domain wall, strain gradient, and lower bound. Some letters, such as $g$, $u$, $v$, $w$, $K$, and $E_{\mathrm{tot}}$, have a different meaning in different sections. The opening of each section fixes them.

Throughout Sections~\ref{sec:thm1}--\ref{sec:thm4}, $\epsz>0$ is vacuum permittivity and $\Omega\subset\R^3$ is a bounded connected Lipschitz solid embedded in an exterior Thomas--Fermi medium $(\epse,\lambda_s)$ ($\epse>0$, $\lambda_s\in(0,\infty]$, $\lameff\equiv\lambda_s/\epse$; $\lambda_s=\infty$ denotes an insulating dielectric $\epsm\equiv\epse$), a periodic thin-film slab $\Omega_h = \T^2_L\times(0,h)$ (or infinite lateral plane $\R^2\times(0,h)$), or $\R^3$. On $\cH(\Omega)=H^1(\Omega;\R^3)$ (or $H^1_{\mathrm{per}}(\Omega_h;\R^3)$), we analyze the extended-valued 3D vector LGD--Gauss--Poisson--electrostriction free energy (finite on bounded $\Omega$ whenever $f_{\mathrm{LGD}}(\bP)\in L^1(\Omega)$---automatic for polynomial potentials up to sixth order in 3D via Sobolev embedding $H^1\hookrightarrow L^6$---and on unbounded $\Omega=\R^3$ or $\R^2\times(0,h)$ for potentials of polynomial growth up to sixth order after subtracting the uniform background density $f_{\mathrm{LGD}}(\bP_{\mathrm{bg}})$ around a quadratic minimum $\bP_{\mathrm{bg}}$ so $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(\bP_{\mathrm{bg}})\in L^1(\Omega)$ via $H^1\hookrightarrow L^2\cap L^6$; stationarity assumes $C^1$ differentiability and integrability of $\nabla_{\bP}f_{\mathrm{LGD}}(\bP)\cdot\boldsymbol{\varphi}$ for test variations $\boldsymbol{\varphi}\in\cH(\Omega)$):
\begin{equation}
\label{eq:master_energy}
\cF[\bP,\bu] = \int_\Omega \Big[\tfrac{1}{2}\nabla\bP:\bG:\nabla\bP + f_{\mathrm{LGD}}(\bP) + \mathcal{W}_{\mathrm{el}}(\beps(\bu),\bP)\Big]\dd\bx + \cE_{\mathrm{dep}}[\bP],
\end{equation}
where $\bG$ is symmetric positive definite with minimum eigenvalue $g_{\min}\equiv\lambda_{\min}(\bG)>0$ (so $\nabla\bP:\bG:\nabla\bP\ge g_{\min}|\nabla\bP|^2$, specializing to isotropic $g|\nabla\bP|^2$ or transversely isotropic $g_\parallel|\nabla_\perp P_z|^2 + g_z|\partial_z P_z|^2 + g_{\mathrm{in}}|\nabla\bP_\perp|^2$, with $g_z,g_{\mathrm{in}}\ge 0$ permitted where explicitly noted), $f_{\mathrm{LGD}}:\R^3\to\R$ is continuous (e.g., classical perovskite potentials \cite{Haun1987,Li2005}) with exact quadratic lower envelope $f_{\mathrm{LGD}}(\bP) - f_{\mathrm{LGD}}(0) \ge \frac{1}{2}\bP\cdot\balpha_{\mathrm{env}}\bP$ (incorporating both second-order transitions $\balpha_{\mathrm{env}}=\balpha$ and first-order sixth-order transitions $f(P)=\frac{\alpha}{2}P^2+\frac{\beta}{4}P^4+\frac{\gamma}{6}P^6$ with $\beta<0,\gamma>0$, where square completion gives $\alpha_{\mathrm{env}} = \alpha - \frac{3\beta^2}{16\gamma}$; small-amplitude survival additionally requires the local Hessian expansion $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(0)=\frac{1}{2}\bP\cdot\balpha_0\bP+o(|\bP|^2)$ as $|\bP|\to 0$), $\mathcal{W}_{\mathrm{el}}(\beps(\bu),\bP) = \frac{1}{2}(\beps(\bu)-\bQ:\bP\otimes\bP):\bC:(\beps(\bu)-\bQ:\bP\otimes\bP)$ with uniformly elliptic $\bC\succ 0$ and paraelectric epitaxial reference $\bu_m$ absorbed into the renormalized potential \cite{Pertsev1998,Khachaturyan1983} (leaving a pointwise nonnegative residual $\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$), and $\cE_{\mathrm{dep}}[\bP]$ is the weak Lax--Milgram Gauss--Poisson electrostatic energy
\begin{equation}
\label{eq:depol_def}
\cE_{\mathrm{dep}}[\bP] \equiv \sup_{\psi\in\cV}\left[\int_\Omega \bP\cdot\nabla\psi\dd\bx - \frac{1}{2}a_{\mathrm{elec}}(\psi,\psi)\right] = \frac{1}{2\epsz}\langle \bP,\cN_{\mathrm{dep}}\bP\rangle_{L^2(\Omega)},
\end{equation}
where $a_{\mathrm{elec}}(\psi,\psi) = \int_\Omega \epsz\epsb|\nabla\psi|^2\dd\bx + \int_{\Omega_{\mathrm{ext}}}\epsz\epse(|\nabla\psi|^2+\lambda_s^{-2}\psi^2)\dd\bx$ and $\cV$ is the coercive electrostatic energy space: $\dot{H}^1(\R^3)$ for bounded $\Omega$ at $\lambda_s=\infty$; $H^1(\R^3)$ for bounded $\Omega$ at $\lambda_s\in(0,\infty)$; $H^1_{\mathrm{per}}(\T^2_L\times\R)$ for slabs at finite $\lambda_s\in(0,\infty)$; the homogeneous quotient energy space $\dot{H}^1_{\mathrm{per}}(\T^2_L\times\R)/\R \equiv \{\psi\in H^1_{\mathrm{loc,per}}(\T^2_L\times\R):\nabla\psi\in L^2(\T^2_L\times\R)\}/\R$ for unscreened slabs ($\lambda_s=\infty$, equivalent via exterior Dirichlet-to-Neumann reduction to $\psi\in H^1_{\mathrm{per}}(\Omega_h)/\R$ with exterior penalty $\sum_{\bk\neq 0}\epsz\epse k(|\hat{\psi}(0)|^2+|\hat{\psi}(h)|^2)$ and zero exterior penalty at $k=0$, allowing the constant potentials in $z<0$ and $z>h$ to differ by $h\bar{P}_z/(\epsz\epsb)$); and $H^1_{0,\mathrm{per}}(\Omega_h)$ (or $H^1_0(\R^2\times(0,h))$) for ideally shorted slabs ($\lambda_s=0$); on unconfined bulk $\Omega=\R^3$ (where $\Omega_{\mathrm{ext}}=\emptyset$, so there is no exterior screening medium and $a_{\mathrm{elec}}(\psi,\psi)=\int_{\R^3}\epsz\epsb|\nabla\psi|^2\dd\bx$ is coercive on the homogeneous space $\cV=\dot{H}^1(\R^3)/\R$ independently of $\lambda_s$, yielding a unique Lax--Milgram maximizer $\phi\in\dot{H}^1(\R^3)/\R$ and $\cE_{\mathrm{dep}}[\delta\bP]=\frac{1}{2\epsz\epsb}\int_{\R^3}\frac{|\bk\cdot\widehat{\delta\bP}(\bk)|^2}{|\bk|^2}\frac{\dd\bk}{(2\pi)^3}$ for every $\delta\bP\in L^2(\R^3;\R^3)$); and on infinite lateral slabs $\Omega_h=\R^2\times(0,h)$ with finite-energy perturbations $\delta\bP\in L^2(\Omega_h;\R^3)$, $\cV=H^1_0(\Omega_h)$ at $\lambda_s=0$, $\cV=H^1(\R^3)$ at $\lambda_s\in(0,\infty)$ (coercive via the nonempty screened exterior $\Omega_{\mathrm{ext}}=\R^2\times((-\infty,0)\cup(h,\infty))$ and 1D strip trace inequality), and $\cV=\dot{H}^1(\R^3)/\R$ at $\lambda_s=\infty$. Two explicit extensions of \eqref{eq:master_energy} are analyzed: in Theorem~\ref{thm:switching}(c), the two-sublattice Kittel antiferroelectric functional $(\bP,\bQ_{\mathrm{AF}})$ (distinct from the electrostriction tensor $\bQ$); and in Section~\ref{sec:thm5} (Theorem~\ref{thm:flexo}), the separate fourth-order Mindlin--Toupin--Tagantsev strain-gradient and Lifshitz flexoelectric functional on arbitrary bounded Lipschitz heterogeneous bodies.

\section{Small particles and thin films (Theorem 1)}
\label{sec:thm1}

A body loses its polarization when gradients and depolarization cost more than the local energy gains. The smallest possible cost, relative to $\frac12\int|\bP|^2$, is the eigenvalue $\Lambda_1$ defined below. Part~(a) of the theorem computes it for a ball. Part~(b) bounds it from below for other bodies. Part~(c) encloses the corresponding value $\Lambda_{\mathrm{slab}}$ for films, where the cost includes $\alpha_\perp|\bP_\perp|^2$ and is taken relative to $\frac12\int P_z^2$, and it shows when domains lower the critical thickness of the one-dimensional theory of Mehta, Silverman, and Jacobs \cite{Mehta1973}. The proof is in Appendix~\ref{app:proof1}.

We write $j_1(x)=x^{-2}\sin x-x^{-1}\cos x$ for the spherical Bessel function, $r=|\bx|$, and $\hat{\mathbf{r}}=\bx/r$. The operator $\cN_{\mathrm{dep}}$ is defined by \eqref{eq:depol_def}. In films, $g_\parallel$ is the stiffness against gradients of $P_z$ in the plane, $g_z$ against $\partial_zP_z$, and $g_{\mathrm{in}}$ against all gradients of $\bP_\perp$. In part~(a), $\balpha_{\mathrm{env}}=\alpha_{\mathrm{env}}I$ and $\balpha_0=\alpha_0I$ with scalars $\alpha_{\mathrm{env}}$ and $\alpha_0$. In part~(c), these scalars stand for the $zz$-components. The eigenvalue $\mu_1^{\mathrm{vort}}(\Omega)$ is the minimum of $\int_\Omega|\nabla\bP|^2/\int_\Omega|\bP|^2$ over the nonzero fields in $H^1_{\sigma,n}(\Omega)$. The rigid-rotation threshold belongs to the trial field $\hat{\be}_z\times\bx$. The state $\bP\equiv0$ is called unstable if $\cF[\epsilon\bP_*,\bu_m]<\cF[0,\bu_m]$ for some $\bP_*$ and all small $\epsilon>0$. In part~(c), let $\Lambda_{\mathrm{slab}}(k;h)$ be the infimum over fields with wave number $k$ in the plane. Then $g_*$ is defined by $\dd\Lambda_{\mathrm{slab}}(k;h)/\dd(k^2)|_{k=0^+}=g_\parallel-g_*$, and \eqref{eq:thm1_gstar} is its value.

Under the LGD--Poisson--electrostriction setup of Section~\ref{sec:unified_functional}, define the global depolarization--gradient eigenvalue
\begin{equation}
\label{eq:Lambda1_def}
\Lambda_1(\Omega) \equiv \inf_{\bP\in\cH(\Omega)\setminus\{0\}} \frac{\int_\Omega \nabla\bP:\bG:\nabla\bP\dd\bx + 2\cE_{\mathrm{dep}}[\bP]}{\|\bP\|_{L^2(\Omega)}^2}.
\end{equation}

\begin{theorem}[3D Depolarization Extinction, Ball Toroidal Polar-Vortex Eigenvalue, and Slab Spectral Bounds]
\label{thm:depol}
Under the standing hypotheses of Section~\ref{sec:unified_functional} (with quadratic lower envelope $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(0) \ge \frac{1}{2}\bP\cdot\balpha_{\mathrm{env}}\bP$ and nonnegative electrostrictive residual $\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$):
\begin{enumerate}[label=\textbf{(\alph*)},leftmargin=*]
\item \textbf{Exact 3D Ball Toroidal Polar-Vortex Dichotomy:} Let $\Omega=B_R\subset\R^3$ be the open ball of radius $R>0$ with isotropic gradient stiffness $g>0$, isotropic $\alpha_{\mathrm{env}}<0$, background permittivity $\epsb>0$, and exterior Thomas--Fermi medium $(\epse,\lambda_s)$ ($\lambda_s\in(0,\infty]$). Let $\beta_{1,1}=2.0815759778\ldots$ be the smallest positive root of $j_1'(x)=0$ (equivalently $\tan x = \frac{2x}{2-x^2}$). Then the exact fundamental eigenvalue \eqref{eq:Lambda1_def} over all $\bP\in H^1(B_R;\R^3)$ is
\begin{equation}
\label{eq:thm1_ball}
\begin{aligned}
\Lambda_1(B_R) &= \min\!\left(\lambda_{\mathrm{unif}}^{\mathrm{TF}}(R,\lambda_s),\;\frac{g\beta_{1,1}^2}{R^2}\right), \\
\lambda_{\mathrm{unif}}^{\mathrm{TF}}(R,\lambda_s) &\equiv \frac{1}{\epsz\!\left[\epsb + \epse\!\left(2 + \dfrac{(R/\lambda_s)^2}{1+R/\lambda_s}\right)\right]},
\end{aligned}
\end{equation}
where $(R/\lambda_s)^2/(1+R/\lambda_s)\equiv 0$ at $\lambda_s=\infty$. The first branch is saturated by the uniform monodomain $\bP_0=\hat{\be}_z$, and the second by the divergence-free tangential $l=1$ toroidal polar vortex $\bP_{\mathrm{vort}}(\bx)=j_1(\beta_{1,1}r/R)\,(\hat{\be}_z\times\hat{\mathbf{r}})$ (which satisfies $\cE_{\mathrm{dep}}[\bP_{\mathrm{vort}}]=0$ identically, transferring the classical spherical curling mode \cite{Frei1957,Brown1963,Levanyuk2013} to coupled 3D vector electrostatics).
\textup{(i) Global extinction:} Whenever $|\alpha_{\mathrm{env}}|\le \Lambda_1(B_R)$, $\bP\equiv 0$ is a global minimizer of $\cF$ (unique in $\bP$---with accompanying $\bu=\bu_m$ unique under clamped boundary conditions or unique modulo rigid-body motions under traction-free boundary conditions---if $|\alpha_{\mathrm{env}}|<\Lambda_1(B_R)$ or $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(0)-\frac{1}{2}\alpha_{\mathrm{env}}|\bP|^2>0$ for $\bP\neq 0$). In particular, an unscreened ball ($\lambda_s=\infty$) with $\epsz(\epsb+2\epsm)|\alpha_{\mathrm{env}}|<1$ extinguishes all 3D polarization for $R < R_c^{\mathrm{ext}}\equiv \beta_{1,1}\sqrt{g/|\alpha_{\mathrm{env}}|}$ (strictly below the rigid-rotation threshold $\sqrt{5g/|\alpha_{\mathrm{env}}|}$).
\textup{(ii) Small-amplitude survival:} If in addition $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(0)=\frac{1}{2}\alpha_0|\bP|^2 + o(|\bP|^2)$ as $|\bP|\to 0$ with $\alpha_0<0$ (note that raywise $\cE_{\mathrm{el}}^{\mathrm{res}}[\epsilon\bP_*,\bu_m] = O(\epsilon^4) = o(\epsilon^2)$ as $\epsilon\to 0$ holds automatically for every $\bP_*\in H^1(B_R;\R^3)$ by $H^1\hookrightarrow L^4$ and quartic homogeneity of $\mathcal{W}_{\mathrm{el}}$ around $\bu_m$; for standard second-order Landau potentials $\alpha_0=\alpha_{\mathrm{env}}$), then $\bP\equiv 0$ is linearly and globally unstable whenever $|\alpha_0|>\Lambda_1(B_R)$; in particular, for an \emph{unscreened} ball ($\lambda_s=\infty$) with $\epsz(\epsb+2\epsm)|\alpha_0|<1$, this yields the exact quadratic instability threshold $R_c^{\mathrm{vort}}=\beta_{1,1}\sqrt{g/|\alpha_0|}$ (at finite $\lambda_s<\infty$, the uniform branch $\lambda_{\mathrm{unif}}^{\mathrm{TF}}(R,\lambda_s)$ can destabilize at smaller $R<R_c^{\mathrm{vort}}$). For every $\lambda_s\in(0,\infty]$, there is a unique quadratic crossover radius $R_*(\lambda_s)>0$ solving $g\beta_{1,1}^2/R_*^2 = \lambda_{\mathrm{unif}}^{\mathrm{TF}}(R_*,\lambda_s)$ (explicitly $R_*(\infty)=\beta_{1,1}\sqrt{g\epsz(\epsb+2\epsm)}$ at $\lambda_s=\infty$) separating uniform-monodomain ($R<R_*$) from toroidal-vortex ($R>R_*$) quadratic dominance; at $R=R_*(\lambda_s)$ the ground eigenspace has dimension $6$ and equals $\{\mathbf{a} + j_1(\beta_{1,1}r/R)(\mathbf{b}\times\hat{\mathbf{r}}) : \mathbf{a},\mathbf{b}\in\R^3\}$.

\item \textbf{General Bounded Connected Lipschitz 3D Bodies and Ellipsoids:} On any bounded connected Lipschitz domain $\Omega\subset\R^3$, the solenoidal-tangential subspace $H_{\sigma,n}^1(\Omega)\equiv\{\bP\in H^1(\Omega;\R^3):\nabla\cdot\bP=0\text{ in }\Omega,\;\bP\cdot\bn=0\text{ on }\partial\Omega\}$ has strictly positive fundamental gradient eigenvalue $\mu_1^{\mathrm{vort}}(\Omega)>0$ (supplying the depolarization-free upper bound $\Lambda_1(\Omega)\le g_{\max}\mu_1^{\mathrm{vort}}(\Omega)$ where $g_{\max}=\lambda_{\max}(\bG)$). Setting $a\equiv \inf_{|\mathbf{c}|=1}\frac{2\cE_{\mathrm{dep}}[\mathbf{c}]}{|\Omega|}>0$, $b\equiv g_{\min}\mu_1^{\mathrm{Neu}}(\Omega)>0$ (first nonzero scalar Neumann Laplacian eigenvalue), and $c\equiv (\epsz\epsb)^{-1}\ge a$,
\begin{equation}
\label{eq:thm1_lipschitz}
\Lambda_1(\Omega) \ge \frac{2ab}{a+b+c+\sqrt{(a+b+c)^2-4ab}} > 0.
\end{equation}
On any unscreened ellipsoid $E$ with principal depolarization factors $0<N_1\le N_2\le N_3$ ($N_1+N_2+N_3=1$), Maxwell orthogonality eliminates the cross-term and sharpens \eqref{eq:thm1_lipschitz} to
\begin{equation}
\label{eq:thm1_ellipsoid}
\Lambda_1(E) \ge \min\!\left(\frac{N_1}{\epsz[\epsm+N_1(\epsb-\epsm)]},\; g_{\min}\mu_1^{\mathrm{Neu}}(E)\right).
\end{equation}

\item \textbf{3D Vector-Polarization Finite-Screening Slab Enclosures and Exact $O(k^2)$ Undercut Threshold:} Let $\Omega_h = \T^2_L\times(0,h)$ with transversely isotropic $(g_\parallel>0,g_z\ge 0,g_{\mathrm{in}}\ge 0)$, $\balpha_{\mathrm{env}}=\mathrm{diag}(\alpha_\perp,\alpha_\perp,\alpha_z)$ ($\alpha_\perp>0,\alpha_z<0$), and semi-infinite Thomas--Fermi electrodes $(\epse,\lambda_s)$ ($\lambda_s\in(0,\infty]$, $\lameff=\lambda_s/\epse$). Define $\epsp(k)\equiv \epsb + [\epsz(\alpha_\perp + g_{\mathrm{in}}k^2)]^{-1}\le \epsp\equiv \epsb+(\epsz\alpha_\perp)^{-1}$, $\kappa_s(k)\equiv\sqrt{k^2+\lambda_s^{-2}}$ (with $\kappa_s(k)=|k|$ at $\lambda_s=\infty$), and for each $k>0$ let $\omega_0(k,h)\in(0,\pi/h)$ be the unique root of
\begin{equation}
\label{eq:thm1_slab_root}
\omega_0\tan\!\left(\frac{\omega_0 h}{2}\right) = \frac{\epsp(k)\,k^2}{\epse\kappa_s(k)}, \qquad \mu_{\min}(k;h)\equiv \frac{1}{\epsb + \epsp(k)\,k^2/\omega_0(k,h)^2},
\end{equation}
with continuous limit $\mu_{\min}(0;h)=[\epsb + h/(2\lameff)]^{-1}$ (equal to $\epsb^{-1}$ at $\lambda_s=\infty$). Defining the slab variational eigenvalue over non-vanishing $P_z$,
\[
\Lambda_{\mathrm{slab}}(h) \equiv \inf_{\bP\in H^1_{\mathrm{per}}(\Omega_h;\R^3):\,P_z\not\equiv 0}\frac{\int_{\Omega_h}(\nabla\bP:\bG:\nabla\bP + \alpha_\perp|\bP_\perp|^2)\dd\bx + 2\cE_{\mathrm{dep}}[\bP]}{\|P_z\|_{L^2(\Omega_h)}^2},
\]
and the 3D quadratic-envelope variational critical thickness $h_c^{\mathrm{3D}}\equiv \sup\{h>0 : \Lambda_{\mathrm{slab}}(h)\ge |\alpha_z|\}$ (with the empty-set convention $\sup\emptyset=0$, so $h_c^{\mathrm{3D}}=0$ when $\Lambda_{\mathrm{slab}}(h)<|\alpha_z|$ for all $h>0$ and $h_c^{\mathrm{3D}}=\infty$ when $\Lambda_{\mathrm{slab}}(h)\ge|\alpha_z|$ for all $h>0$; since $h\mapsto\Lambda_{\mathrm{slab}}(h)$ is monotone non-increasing at every fixed lateral period $L>0$ and as $L\to\infty$, equivalently $h_c^{\mathrm{3D}}=\inf\{h>0:\Lambda_{\mathrm{slab}}(h)<|\alpha_z|\}$ with $\inf\emptyset=\infty$; for first-order potentials with $\alpha_{\mathrm{env}}<\alpha_0$, this variational extinction threshold need not coincide with the nonlinear first-order jump thickness), we have (over $\bk\in\frac{2\pi}{L}\Z^2$ with $k=|\bk|$, approaching $[0,\infty)$ as $L\to\infty$) the two-sided spectral enclosure
\begin{multline}
\label{eq:thm1_slab_enclosure}
\Lambda_{\mathrm{slab}}^{\mathrm{LB}}(h,\lambda_s) \equiv \inf_{k\ge 0}\!\left[g_\parallel k^2 + \frac{\mu_{\min}(k;h)}{\epsz}\right] \le \Lambda_{\mathrm{slab}}(h) \\
\le \min\!\left(\frac{1}{\epsz(\epsb + h/(2\lameff))},\;\inf_{\bk\in\frac{2\pi}{L}\Z^2\setminus\{0\}}\!\left[g_\parallel k^2 + \frac{\pi^2 g_z}{h^2} + \frac{(\pi/h)^2}{\epsz(\epsb(\pi/h)^2 + \tilde{\varepsilon}_\perp(k) k^2)}\right]\right),
\end{multline}
where $\tilde{\varepsilon}_\perp(k)\equiv \epsb + [\epsz(\alpha_\perp + g_{\mathrm{in}}(k^2+\pi^2/h^2))]^{-1}$; in the large-area limit $L\to\infty$, evaluating the inner infimum at the continuous wavevector $k_*^2 \equiv \frac{\pi}{h}\sqrt{(\epsz\epsp g_\parallel)^{-1}} - \frac{\pi^2\epsb}{\epsp h^2} > 0$ (valid for $h > \pi\sqrt{\epsz\epsb^2 g_\parallel/\epsp}$, and exact minimum at $g_{\mathrm{in}}=0$) yields $\frac{2\pi}{h}\sqrt{\frac{g_\parallel}{\epsz\epsp}} + \frac{\pi^2 g_z}{h^2} - \frac{\pi^2\epsb g_\parallel}{\epsp h^2}$ at $g_{\mathrm{in}}=0$. Furthermore, for all $k\ge 0$, $h>0$, and $\lambda_s\in(0,\infty]$, the elementary Euler-product lower bound holds (exact at $k=0$ and asymptotically exact as $k\to\infty$):
\begin{equation}
\label{eq:thm1_slab_closed}
\begin{aligned}
\mu_{\min}(k;h) &\ge \frac{1}{\epsb + \tfrac{1}{2} h\epse\kappa_s(k) + \epsp(k) h^2 k^2/\pi^2}, \\
\Lambda_{\mathrm{slab}}(h) &\ge \inf_{k\ge 0}\!\left[g_\parallel k^2 + \frac{1}{\epsz\!\left(\epsb + \tfrac{1}{2} h\epse\kappa_s(k) + \epsp h^2 k^2/\pi^2\right)}\right].
\end{aligned}
\end{equation}
Whenever $|\alpha_z|\le \Lambda_{\mathrm{slab}}(h)$, $\bP\equiv 0$ is a global minimizer over all 3D nonlinear textures (yielding explicit two-sided bounds on $h_c^{\mathrm{3D}}$ from \eqref{eq:thm1_slab_enclosure}--\eqref{eq:thm1_slab_closed}). Finally, for finite $\lambda_s\in(0,\infty)$ (noting that $\lambda_s=\infty$ produces an unscreened $-O(|k|)$ cusp with $g_*(\infty,h)=+\infty$), the exact $O(k^2)$ dispersion curvature of the full coupled $(\phi,P_z,\bP_\perp)$ slab eigenvalue at $k\to 0^+$ (for any $g_z\ge 0, g_{\mathrm{in}}\ge 0$, where $g_z$ enters only at $O(k^4)$) defines the exact wall-stiffness transition
\begin{equation}
\label{eq:thm1_gstar}
g_*(\lambda_s,h) \equiv \frac{h\,\lambda_s^2\!\left(3\epse\lambda_s + \epsp^{\mathrm{slab}}(h)\,h\right)}{3\epsz(2\epsb\lambda_s + \epse h)^2}, \qquad
\epsp^{\mathrm{slab}}(h) \equiv \epsb + \frac{\Theta_{\mathrm{slab}}\!\left(h\sqrt{\alpha_\perp/g_{\mathrm{in}}}\right)}{\epsz\alpha_\perp},
\end{equation}
where $\Theta_{\mathrm{slab}}(s)\equiv 1 - \frac{12}{s^2}\!\left(1 - \frac{2}{s}\tanh\frac{s}{2}\right)\in(0,1]$ (with $\Theta_{\mathrm{slab}}(\infty)=1$ at $g_{\mathrm{in}}=0$): whenever $\epsz\epsb|\alpha_z|<1$ (so the 1D Mehta--Silverman--Jacobs critical thickness $h_c^{\mathrm{1D}} = 2\lameff((\epsz|\alpha_z|)^{-1}-\epsb) > 0$) and $g_\parallel < g_*(\lambda_s,h_c^{\mathrm{1D}})$ (with $L$ sufficiently large), finite-$k$ 3D multidomain modes strictly undercut the 1D threshold, proving $h_c^{\mathrm{3D}} < h_c^{\mathrm{1D}}$.
\end{enumerate}
\end{theorem}

\section{Negative capacitance (Theorem 2)}
\label{sec:thm2}

At $\bP=0$ the energy of a ferroelectric is concave in $P_z$. A dielectric layer in series can stabilize this state, and the stack then has a larger capacitance than the dielectric layer alone. We call the state \emph{domain-free negative capacitance} (NC) if $\bP\equiv0$ is stable against every pattern of polarization in the sense made precise in part~(a) of the theorem. Part~(a) finds the thicknesses for which this happens. Part~(b) treats equilibrium states with domains. The proof is in Appendix~\ref{app:proof2}.

In the theorem, $\cE_{\mathrm{dep}}^{\mathrm{bi}}$ is the electrostatic energy \eqref{eq:depol_def} of the bilayer with zero potential on both electrodes and permittivity $\epsz\epsD$ in $\Omega_D$. The number $C_{\mathrm{tot}}$ is the small-signal capacitance of the stack per area at zero voltage, and $\cA_{\mathrm{DF}}$ is the amplification of the domain-free state. Indices of stiffnesses and of electrostriction coefficients are contracted in the usual way ($11\to1$, $33\to3$, and so on), and $\zeta$ is the Riemann zeta function. The permittivities $\epsp(k)$ and $\epsp$ are those of Theorem~\ref{thm:depol}(c). For $t_D=\infty$, the factors $\tanh(kt_D)$ and $\coth(kt_D)$ are replaced by $1$, and $\mu_{\min}^{\mathrm{NC}}(0;t_F,\infty)=1/\epsb$. In part~(b), the first equation of \eqref{eq:thm2_split} defines $e_{\mathrm{FE}}^{\mathrm{coupled}}$, and $f_0$ is the energy of the relaxed state $\bP\equiv0$ per volume. The function $f_{\mathrm{ren}}(P_z)$ is the local energy density of the uniform state $P_z\hat{\mathbf{z}}$ after the strain has relaxed as far as the mechanical boundary conditions allow, minus $c_{\mathrm{ref}}$. Its quartic coefficient is called $\beta_{\mathrm{clamped}}$ for clamped in-plane strain and $\beta$ for stress-free average strain. A \emph{sine-ramp stripe} is the odd field $P_z(x)$ of period $2d$ that equals $P_s\sin(\pi x/(2\delta))$ on $[0,\delta]$, $P_s$ on $[\delta,d-\delta]$, and $P_s\sin(\pi(d-x)/(2\delta))$ on $[d-\delta,d]$, with $\bP_\perp\equiv0$. A ferroelectric is called \emph{flat-band} if domain walls cost almost no gradient energy.

Consider a 3D FE/DE bilayer $\Omega = \Omega_F\cup\Omega_D$ in the infinite-plane limit ($L\to\infty$, with finite-torus $\T^2_L$ quantization noted explicitly below) comprising a ferroelectric layer $\Omega_F$ of thickness $t_F$ (background permittivity $\epsb>0$, gradient stiffness $(g_\parallel>0,g_z\ge 0,g_{\mathrm{in}}\ge 0)$, symmetric $f_{\mathrm{LGD}}(\bP)=f_{\mathrm{LGD}}(-\bP)$ satisfying both the quadratic lower envelope and matching small-amplitude Hessian $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(0)=\frac{\alpha_z}{2}P_z^2+\frac{\alpha_\perp}{2}|\bP_\perp|^2+o(|\bP|^2)$ with $\alpha_\perp>0$, $\alpha_z<0$, in the negative-capacitance regime $\eta_b\equiv \epsz\epsb|\alpha_z|\in(0,1)$, and $\bC\succ 0$ (for which raywise $\cE_{\mathrm{el}}^{\mathrm{res}}[\epsilon\bP_*,\bu_m]=O(\epsilon^4)=o(\epsilon^2)$ as $\epsilon\to 0$ automatically)) in series with a linear dielectric $\Omega_D$ of thickness $t_D$ and permittivity $\epsD>0$ (areal capacitance $C_D\equiv \epsz\epsD/t_D$), bounded by ideal electrodes at $z=0$ and $z=t_F+t_D$. Let $t_{D,c}^{\mathrm{1D}}(t_F)\equiv \frac{\epsz|\alpha_z|\epsD}{1-\eta_b}t_F$ be the 1D Salahuddin--Datta threshold \cite{Salahuddin2008}, and let
\[
\Lambda_{\mathrm{NC}}(t_F,t_D) \equiv \inf_{\bP:\,P_z\not\equiv 0}\frac{\int_{\Omega_F}(\nabla\bP:\bG:\nabla\bP + \alpha_\perp|\bP_\perp|^2)\dd\bx + 2\cE_{\mathrm{dep}}^{\mathrm{bi}}[\bP]}{\|P_z\|_{L^2(\Omega_F)}^2}
\]
be the global 3D short-circuit quadratic eigenvalue of $\cF$ on $\Omega_F\cup\Omega_D$.

\begin{theorem}[3D Negative-Capacitance Regime Trichotomy, Finite Amplification Cap, and Multidomain Ceiling]
\label{thm:nc}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textbf{(\alph*)},leftmargin=*]
\item \textbf{3D Vector Domain-Free NC Phase Diagram and Amplification Cap ($L\to\infty$):} For $k>0$, let $\omega_0(k)\in(0,\frac{\pi}{2 t_F})$ be the unique root of
\begin{equation}
\label{eq:thm2_root}
\omega_0\tan(\omega_0 t_F) = \frac{\epsp(k)}{\epsD}\,k\tanh(k t_D), \qquad \mu_{\min}^{\mathrm{NC}}(k;t_F,t_D) \equiv \frac{1}{\epsb + \epsp(k)\,k^2/\omega_0(k)^2},
\end{equation}
with $\mu_{\min}^{\mathrm{NC}}(0;t_F,t_D) = t_D/(\epsb t_D + \epsD t_F)$. Over continuous in-plane wavevectors $k\in[0,\infty)$ (with $k\in\frac{2\pi}{L}\Z^2$ on a finite torus $\T^2_L$, where $g_\parallel(2\pi/L)^2>|\alpha_z|$ suppresses all $k\neq 0$ modes):
\begin{multline}
\label{eq:thm2_enclosure}
\inf_{k\ge 0}\!\left[g_\parallel k^2 + \frac{\mu_{\min}^{\mathrm{NC}}(k;t_F,t_D)}{\epsz}\right] \le \Lambda_{\mathrm{NC}}(t_F,t_D) \\
\le \min\!\left(\frac{\mu_{\min}^{\mathrm{NC}}(0;t_F,t_D)}{\epsz},\;\inf_{k>0}\!\left[g_\parallel k^2 + \frac{\pi^2 g_z}{4 t_F^2} + \frac{(\pi/(2t_F))^2}{\epsz\!\left(\epsb(\pi/(2t_F))^2 + \tilde{\varepsilon}_\perp^{\mathrm{NC}}(k) k^2\right)}\right]\right),
\end{multline}
where $\tilde{\varepsilon}_\perp^{\mathrm{NC}}(k)\equiv \epsb + [\epsz(\alpha_\perp + g_{\mathrm{in}}(k^2+\frac{\pi^2}{4t_F^2}))]^{-1}$ (evaluating at $g_{\mathrm{in}}=0$ for $t_F>\frac{\pi}{2}\sqrt{\epsz\epsb^2 g_\parallel/\epsp}$ to $\frac{\pi}{t_F}\sqrt{\frac{g_\parallel}{\epsz\epsp}} + \frac{\pi^2 g_z}{4 t_F^2} - \frac{\pi^2\epsb g_\parallel}{4\epsp t_F^2}$), together with the elementary Euler-product lower bound valid for all $k\ge 0$, $t_F>0$, and $t_D\in(0,\infty]$:
\begin{equation}
\label{eq:thm2_euler}
\mu_{\min}^{\mathrm{NC}}(k;t_F,t_D) \ge \frac{1}{\epsb + t_F\epsD k\coth(k t_D) + 4\epsp(k)t_F^2 k^2/\pi^2}.
\end{equation}
Define the $k\to 0^+$ curvature threshold $t_F^*>0$ (uniquely well-posed for $g_{\mathrm{in}}>0$ because $s\mapsto\Theta(s)$ is strictly increasing from $\frac{3}{4}$ to $1$, making the right-hand side strictly decreasing in $t_F^*$, and explicit closed-form at $g_{\mathrm{in}}=0$) via $\Theta(s)\equiv 1-\frac{3}{s^2}(1-\frac{2}{s}\tanh\frac{s}{2})\in[\frac{3}{4},1]$ ($s=t_F\sqrt{\alpha_\perp/g_{\mathrm{in}}}$, $\Theta(\infty)=1$ at $g_{\mathrm{in}}=0$) and $\epsp^{\mathrm{eff}}(t_F)\equiv \epsb + \Theta(s)/(\epsz\alpha_\perp)$:
\begin{equation}
\label{eq:thm2_tFstar}
t_F^* \equiv \frac{1}{|\alpha_z|}\sqrt{\frac{3 g_\parallel}{\epsz\!\left(\epsp^{\mathrm{eff}}(t_F^*) + \dfrac{\epsz|\alpha_z|\epsD^2}{1-\eta_b}\right)}},
\end{equation}
together with $t_F^{\mathrm{low}}\equiv\sup\{t_F>0 : \Lambda_{\mathrm{NC}}(t_F,t_{D,c}^{\mathrm{1D}}(t_F))=|\alpha_z|\}$ and $t_F^{\mathrm{NC}}\equiv\sup\{t_F>0 : \Lambda_{\mathrm{NC}}(t_F,\infty)>|\alpha_z|\}$. Both $t_F\mapsto\Lambda_{\mathrm{NC}}(t_F,t_{D,c}^{\mathrm{1D}}(t_F))$ and $t_F\mapsto\Lambda_{\mathrm{NC}}(t_F,\infty)$ are monotone non-increasing; unconditionally, $0 < \frac{1}{|\alpha_z|}\sqrt{g_\parallel/[\epsz(\frac{4}{\pi^2}\epsp + \frac{\epsz|\alpha_z|\epsD^2}{3(1-\eta_b)})]} \le t_F^{\mathrm{low}} < t_F^{\mathrm{NC}} < \infty$ (with $t_F^{\mathrm{low}}\le t_F^*$), so the intermediate interval $(t_F^{\mathrm{low}}, t_F^{\mathrm{NC}})$ is always non-empty. Moreover, for $g_{\mathrm{in}}=0$, whenever $\eta_b < \eta_b^{\mathrm{crit}}\equiv 1 - \frac{1 - 4\sqrt{3}/\pi + 12/\pi^2}{1 - \pi^2/16} = 0.972494768\ldots$ (rounded inward to $0.9724$), we additionally have $t_F^* < t_F^{\mathrm{NC}}$ strictly for all $\epsD>0$ and $\epsp\ge\epsb$ (so the explicit subinterval $(t_F^*, t_F^{\mathrm{NC}})\subset(t_F^{\mathrm{low}}, t_F^{\mathrm{NC}})$ is non-empty). Defining strict quadratic stability of $\bP\equiv 0$ by $\Lambda_{\mathrm{NC}}(t_F,t_D)>|\alpha_z|$ (and linear instability by $<|\alpha_z|$), three regimes emerge:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $0<t_F\le t_F^{\mathrm{low}}$, strict domain-free NC holds for every $t_D > t_{D,c}^{\mathrm{1D}}$, allowing unbounded zero-bias small-signal amplification $\cA_{\mathrm{DF}}\equiv C_{\mathrm{tot}}/C_D = (1-t_{D,c}^{\mathrm{1D}}/t_D)^{-1}\to\infty$ as $t_D\to(t_{D,c}^{\mathrm{1D}})^+$;
\item For $t_F^{\mathrm{low}} < t_F < t_F^{\mathrm{NC}}$ (containing $(t_F^*,t_F^{\mathrm{NC}})$ whenever $g_{\mathrm{in}}=0$ and $\eta_b<\eta_b^{\mathrm{crit}}$), there is a unique threshold $t_{D,\min}^{\mathrm{3D}}(t_F) > t_{D,c}^{\mathrm{1D}}$ solving $\Lambda_{\mathrm{NC}}(t_F,t_{D,\min}^{\mathrm{3D}})=|\alpha_z|$: finite-$k$ modes destabilize $\bP\equiv 0$ for $t_D<t_{D,\min}^{\mathrm{3D}}$, restricting strict domain-free NC to $t_D > t_{D,\min}^{\mathrm{3D}}(t_F)$ and imposing the finite amplification ceiling
\begin{equation}
\label{eq:thm2_Amax}
\cA_{\mathrm{DF}} < \cA_{\max}^{\mathrm{DF}}(t_F) \equiv \frac{t_{D,\min}^{\mathrm{3D}}(t_F)}{t_{D,\min}^{\mathrm{3D}}(t_F) - t_{D,c}^{\mathrm{1D}}} < \infty;
\end{equation}
\item For $t_F \ge t_F^{\mathrm{NC}}$, $\Lambda_{\mathrm{NC}}(t_F,t_D)<|\alpha_z|$ for every finite $t_D\in(0,\infty)$ (and $\le|\alpha_z|$ at $t_D=\infty$, strictly $<$ for $t_F>t_F^{\mathrm{NC}}$): unconditional 3D linear instability of $\bP\equiv 0$ at all finite $t_D$.
\end{enumerate}

\item \textbf{Non-Perturbative 3D Multidomain Energy-Averaged Capacitance Ceiling:} Subtract the constant monodomain bulk-plus-elastic energy density $c_{\mathrm{ref}}$ and assume that under the standing mechanical boundary conditions (2D in-plane epitaxial clamping \cite{Pertsev1998} or stress-free average strain) the uniform poled states $(\pm P_s\hat{\mathbf{z}},\bu_{\mathrm{dom}})$ ($P_s>0$) are global minimizers of $\int_{\Omega_F}[f_{\mathrm{LGD}}(\bP)+\mathcal{W}_{\mathrm{el}}(\beps(\bu),\bP)-c_{\mathrm{ref}}]\dd\bx \ge 0$ attaining $0$, while relaxed uniform $\bP\equiv 0$ attains $f_0>0$. For prescribed average electrode charge density $\bar{D}\in\R$, define the Thomson-dual stack functional $\cF_{\mathrm{stack}}[\bP,\bu,\bD]\equiv \int_{\Omega_F}[\frac{1}{2}\nabla\bP:\bG:\nabla\bP + f_{\mathrm{LGD}}(\bP) + \mathcal{W}_{\mathrm{el}}(\beps(\bu),\bP) - c_{\mathrm{ref}} + \frac{1}{2\epsz\epsb}|\bD-\bP|^2]\dd\bx + \int_{\Omega_D}\frac{1}{2\epsz\epsD}|\bD|^2\dd\bx$ over $\bP\in H^1_{\mathrm{per}}(\Omega_F;\R^3)$, admissible $\bu$, and $\bD\in H_{\mathrm{per}}(\mathrm{div};\Omega_F\cup\Omega_D)$ with $\nabla\cdot\bD=0$ and average $\bar{D}_z=\bar{D}$, and let
\[
e_{\mathrm{tot}}(\bar{D})\equiv L^{-2}\inf_{\bP,\bu,\bD:\,\bar{D}_z=\bar{D}}\cF_{\mathrm{stack}}[\bP,\bu,\bD]
\]
be the equilibrium energy per unit area over all admissible 3D textures. Then
\begin{equation}
\label{eq:thm2_split}
e_{\mathrm{tot}}(\bar{D}) = \frac{\bar{D}^2}{2 C_D} + e_{\mathrm{FE}}^{\mathrm{coupled}}(\bar{D}), \qquad e_{\mathrm{FE}}^{\mathrm{coupled}}(\pm P_s)=0, \qquad e_{\mathrm{FE}}^{\mathrm{coupled}}(0)\ge 0.
\end{equation}
Whenever the stack is hysteresis-free on $[-P_s,P_s]$ ($e_{\mathrm{tot}}$ convex on $[-P_s,P_s]$ with equilibrium voltage $V(\bar{D})\in\partial e_{\mathrm{tot}}(\bar{D})$), the stored energy $E_{\mathrm{tot}}(P_s)\equiv\int_0^{P_s}V(\bar{D})\dd\bar{D} = e_{\mathrm{tot}}(P_s)-e_{\mathrm{tot}}(0)\ge 0$ obeys the exact multiplicative identity
\begin{equation}
\label{eq:thm2_mult}
2 C_D\,E_{\mathrm{tot}}(P_s) = P_s^2 - 2 C_D\,e_{\mathrm{FE}}^{\mathrm{coupled}}(0) \ge 0 \implies 2 C_D\,e_{\mathrm{FE}}^{\mathrm{coupled}}(0)\le P_s^2.
\end{equation}
Whenever $2 C_D\,e_{\mathrm{FE}}^{\mathrm{coupled}}(0) < P_s^2$ (strictly positive stored energy), the energy-equivalent capacitance $C_{\mathrm{eff}}\equiv P_s^2/(2 E_{\mathrm{tot}}(P_s))$ (distinct from the chord ratio $\Delta\bar{D}/\Delta V$ and from biased differential capacitance) obeys
\begin{equation}
\label{eq:thm2_Ceff}
\frac{1}{C_{\mathrm{eff}}} = \frac{1}{C_D} - \frac{2\,e_{\mathrm{FE}}^{\mathrm{coupled}}(0)}{P_s^2}, \qquad \frac{C_{\mathrm{eff}}}{C_D} = \frac{1}{1 - 2 C_D\,e_{\mathrm{FE}}^{\mathrm{coupled}}(0)/P_s^2}.
\end{equation}
For the quartic renormalized potential $f_{\mathrm{ren}}(P_z)=\frac{\beta_{\mathrm{dom}}}{4}(P_z^2-P_s^2)^2$ ($\beta_{\mathrm{dom}}>0$, $f_0=\frac{\beta_{\mathrm{dom}}}{4}P_s^4$; with $\beta_{\mathrm{dom}}=\beta_{\mathrm{clamped}}$ under 2D in-plane clamping or $\beta_{\mathrm{dom}}=\beta$ under stress-free average strain) as $L\to\infty$, let $\beta_{\mathrm{wall}}=\beta_{\mathrm{dom}}+2\Delta_{\mathrm{el}}^{\mathrm{wall}}\ge\beta_{\mathrm{dom}}$ denote the 3D-clamped intra-wall quartic stiffness obtained by holding the compatible monodomain displacement $\bu_{\mathrm{dom}}$ fixed across the wall: partitioning the Voigt strain into clamped in-plane components $\mathbf{e}_c=(\varepsilon_{11},\varepsilon_{22},2\varepsilon_{12})^\top$ and free out-of-plane components $\mathbf{e}_f=(\varepsilon_{33},2\varepsilon_{13},2\varepsilon_{23})^\top$, with $\mathbf{q}=(\mathbf{q}_c,\mathbf{q}_f)$ in matching engineering-shear Voigt convention ($\mathbf{q}_c=(Q_{1133},Q_{2233},2Q_{1233})^\top$, $\mathbf{q}_f=(Q_{3333},2Q_{1333},2Q_{2333})^\top$) from $\bQ:(\hat{\mathbf{z}}\otimes\hat{\mathbf{z}})$ and stiffness blocks $\bC_{ff},\bC_{fc}$, the general 2D-clamped excess is $\Delta_{\mathrm{el}}^{\mathrm{wall}}=\mathbf{v}^\top\bC_{ff}\mathbf{v}$ with $\mathbf{v}\equiv\mathbf{q}_f+\bC_{ff}^{-1}\bC_{fc}\mathbf{q}_c$ (reducing for orthorhombic/tetragonal symmetry with decoupled out-of-plane shears to $C_{33}(Q_{33}+\frac{C_{13}Q_{13}+C_{23}Q_{23}}{C_{33}})^2$, and for holohedral cubic ($m\bar{3}m$) symmetry with $Q_{13}=Q_{23}=Q_{12}$ to $c_{11}(Q_{11}+\frac{2c_{12}}{c_{11}}Q_{12})^2$); under stress-free average strain $\Delta_{\mathrm{el}}^{\mathrm{wall}}=\mathbf{q}:\bC:\mathbf{q}$; and $\Delta_{\mathrm{el}}^{\mathrm{wall}}=0$ when $\bQ=\mathbf{0}$. Testing explicit sine-ramp $180^\circ$ Kittel stripes \cite{Kittel1946} paired with $\bu_{\mathrm{dom}}$ yields the zero-asymptotic upper bound valid for all $g_{\mathrm{in}}\ge 0$ and all $\bC\succ 0$:
\begin{equation}
\label{eq:thm2_kittel}
e_{\mathrm{FE}}^{\mathrm{coupled}}(0) \le \min\!\left(t_F f_0,\; e_{\mathrm{Kittel}}^{\mathrm{upper}}(t_F)\right), \quad e_{\mathrm{Kittel}}^{\mathrm{upper}}(t_F)\equiv \begin{cases} 2\sqrt{c_{\mathrm{K}}\sigma_{\mathrm{sin}}P_s^2 t_F}, & d_*\ge 2\delta_*, \\[4pt] \dfrac{\sigma_{\mathrm{sin}}t_F}{2\delta_*} + 2 c_{\mathrm{K}} P_s^2\delta_*, & d_* < 2\delta_*, \end{cases}
\end{equation}
where $\sigma_{\mathrm{sin}}\equiv \frac{\pi\sqrt{6}}{8}\sqrt{g_\parallel\beta_{\mathrm{wall}}}\,P_s^3$, $\delta_*\equiv \frac{\pi\sqrt{6}}{3}\sqrt{g_\parallel/(\beta_{\mathrm{wall}} P_s^2)}$, $c_{\mathrm{K}}\equiv \frac{7\zeta(3)}{2\pi^3\epsz(\epsb+\epsD)}$, and $d_*\equiv\sqrt{\sigma_{\mathrm{sin}}t_F/(c_{\mathrm{K}}P_s^2)}$. Thus unbranched 3D domain formation caps $e_{\mathrm{FE}}^{\mathrm{coupled}}(0)=O(t_F^{1/2})$ (providing an $O(g_\parallel^{1/4})$ upper estimate at fixed remaining parameters, versus 1D $O(t_F)$ scaling) and---whenever $e_{\mathrm{tot}}$ is convex and hysteresis-free on $[-P_s,P_s]$---enforces $\lim_{g_\parallel\to 0^+} C_{\mathrm{eff}}/C_D = 1$ in zero-wall-energy flat-band ferroelectrics (such as idealized flat-band $\mathrm{HfO}_2$).
\end{enumerate}
\end{theorem}

\begin{remark}[Thick-Film Domain Branching Comparison]
In rigid two-well uniaxial ferromagnets ($|\mathbf{m}|\equiv 1$), Choksi, Kohn, and Otto \cite{Choksi1999} proved that multi-scale domain branching further lowers the stray-field plus wall energy from $O(t_F^{1/2})$ to $O(t_F^{1/3})$. In our average-charge bilayer model at fixed finite $t_D$, however, increasingly wide equal-area $\pm P_s$ domains paired with divergence-free $D_z = a P_z(x)$ yield $e_{\mathrm{FE}}^{\mathrm{coupled}}(0) \le \frac{P_s^2}{2}\frac{AB}{A+B} < \frac{P_s^2}{2C_D} = O(1)$ ($A=t_F/(\epsz\epsb)$, $B=t_D/(\epsz\epsD)$), which already implies the finite ceiling $C_{\mathrm{eff}}/C_D \le 1 + A/B$ under convex hysteresis-free equilibrium and precludes a matching $O(t_F^{1/3})$ lower bound at fixed $t_D$. Extending sharp-interface branching rigorously to variable-modulus vector LGD bilayers with finite electrostriction therefore requires an appropriate joint thick-film scaling limit (such as $t_D\to\infty$ or fixed $t_D/t_F$) or local fixed-potential/stray-field boundary condition (Open Question~8.1).
\end{remark}

\section{Switching barriers and antiferroelectrics (Theorem 3)}
\label{sec:thm3}

A ferroelectric with polarization against the field $E$ stays in this state until a nucleus of the other orientation is large enough to grow. The barrier is the smallest energy that a continuous path to a state of lower energy has to reach. Part~(a) of the theorem bounds it from below in the bulk, first for nuclei with sharp walls and then for diffuse walls. Part~(b) bounds it for diffuse walls in shorted films. Part~(c) concerns the model of Kittel \cite{Kittel1951} for antiferroelectrics, in which $\bQ_{\mathrm{AF}}$ is the difference of the polarizations of two sublattices and $\bP$ their sum. The proof is in Appendix~\ref{app:proof3}.

The excess energy is
\[
\Delta\cF_E[\bP,\delta\bu]=\int\Big[\tfrac12\nabla\bP:\bG:\nabla\bP+f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(P_-\hat{\mathbf{z}})-E(P_z-P_-)\Big]\dd\bx+\cE_{\mathrm{dep}}[\bP-P_-\hat{\mathbf{z}}]+\cE_{\mathrm{el}}^{\mathrm{res}},
\]
where $\cE_{\mathrm{el}}^{\mathrm{res}}\ge0$ is the elastic energy of $\beps(\delta\bu)-\delta\beps^0(\bP)$, with $\delta\beps^0$ as below. The field $E_c^{\mathrm{hom}}$ is the one at which the local minimum $P_-(E)$ disappears, and $\sigDW$ is the energy of a flat wall per area. We write $u=(P_z-P_-(E))/\Delta P(E)$. The barrier $\Delta\cF^\ddagger_{\mathrm{sharp}}(E)$ is the infimum, over the paths from $\emptyset$ to $\mathcal{T}_{\mathrm{sharp}}$ described in part~(a), of the maximum of $\sigDW\mathrm{Per}_\perp(\mathbf{1}_A)+\kappa_dD_\rho(\mathbf{1}_A)-2P_sE|A|$. Here $\kappa_d=2P_s^2/(\epsz\epsp)$ and $\rho=\epsb/\epsp$. The barrier $\Delta\cF^\ddagger_{\mathrm{slab}}(E;h)$ is defined like $\Delta\cF^\ddagger(E)$, with paths in $P_-\hat{\mathbf{z}}+H^1(\Omega_h;\R^3)$ that end in $\mathcal{T}_{\mathrm{slab}}$. On a slab, the integral in $\mathrm{Per}_\perp$ runs over $z\in(0,h)$, and $\T_{2h}=\R/2h\Z$. In \eqref{eq:thm3_diffuse}, $\Theta(\cdot)$ means equality up to constant factors.

The numbers $\sigma_{\mathrm{eff}}$ and $\kappa_{\mathrm{eff}}$ are free in \eqref{eq:thm3_Etot}. For the diffuse functional, in \eqref{eq:thm3_gamma2} and in part~(b), they are $\sigma_{\mathrm{eff}}=\sigma_{\mathrm{half}}\sqrt{\theta}$ and $\kappa_{\mathrm{eff}}=\kappa_d/(1+K/(1-\theta))$. The energy $\Delta\cF_{E,\mathrm{slab}}$ is $\Delta\cF_E$ on the shorted slab. In part~(c), $\alpha_P,\alpha_Q,\beta_1,\beta_2$ are constants, and for uniform axial states $e(P,Q;\lambda_0)$ denotes the energy density $w_{\mathrm{AFE}}+\frac12\lambda_0P^2$ at $E=0$. The number $\lambda_0\ge0$ is the depolarization coupling, which in a film has the value given in part~(c). Further, $e_{\mathrm{eq}}(P)=\min_Qe(P,Q;\lambda_0)$, and $\bQ_{\mathrm{AF,eq}}(P)=Q\hat{\mathbf{z}}$ with a minimizing $Q$, the constant $e_{\mathrm{AFE}}(0)=-\alpha_Q^2/(4\beta_1)$ is the energy density of the antipolar state, $g_{\mathrm{FE}}$ and $g_{\mathrm{AFE}}$ are the values of $e-EP$ on the two branches, $E_{\mathrm{AF}}^{\mathrm{bulk}}=E_{\mathrm{AF}}(0)$ is the coexistence field without depolarization, and $E_{\max}$ is the largest field on the unloading path.

For uniform applied field $E\in(0,E_c^{\mathrm{hom}})$ along $+\hat{\mathbf{z}}$ and quartic axial double well $f_z(P_z)=\frac{\beta}{4}(P_z^2-P_s^2)^2$ ($E_c^{\mathrm{hom}}=\frac{2\beta P_s^3}{3\sqrt{3}}$, $\sigDW = \frac{2\sqrt{2}}{3}\sqrt{g_\parallel\beta}\,P_s^3$), assume the global transverse coercivity lower bound
\[
f_{\mathrm{LGD}}(\bP) - f_{\mathrm{LGD}}(P_-(E)\hat{\mathbf{z}}) \ge f_z(P_z) - f_z(P_-(E)) + \frac{\alpha_\perp}{2}|\bP_\perp|^2 \qquad \forall\,\bP\in\R^3
\]
(with $\alpha_\perp>0$, satisfied by separable uniaxial LGD potentials $f_z(P_z)+\frac{\alpha_\perp}{2}|\bP_\perp|^2+f_{\mathrm{rem}}(\bP)$ with $f_{\mathrm{rem}}\ge 0$, $f_{\mathrm{rem}}(0,0,P_z)=0$). The tilted axial potential $W_E(p)=f_z(p)-Ep$ has false minimum $P_-(E)$, barrier top $P_{\mathrm{top}}(E)$, and global minimum $P_+(E)$, with polarization jump $\Delta P(E)=P_+(E)-P_-(E)\in(\sqrt{3}\,P_s, 2P_s)$ (strictly decreasing from $2P_s$ at $E=0^+$ to $\sqrt{3}\,P_s$ at $E=E_c^{\mathrm{hom}}$), $u_{\mathrm{top}}(E)=(P_{\mathrm{top}}-P_-)/\Delta P$, and driving force $\Delta f(E)=W_E(P_-)-W_E(P_+)>0$. Define the elastically relaxed excess energy $\Delta\cF_E[\bP]\equiv\inf_{\delta\bu}\Delta\cF_E[\bP,\delta\bu]$ relative to $P_-(E)\hat{\mathbf{z}}$ on $\bP\in P_-(E)\hat{\mathbf{z}}+H^1(\R^3;\R^3)$ (with $\epsp=\epsb+(\epsz\alpha_\perp)^{-1}$, $\rho=\epsb/\epsp\in(0,1]$, $g_\parallel>0$, $g_z,g_{\mathrm{in}}\ge 0$, $\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$), the supercritical terminal set
\[
\mathcal{T} \equiv \left\{\bP\in P_-(E)\hat{\mathbf{z}}+H^1(\R^3;\R^3) : \Delta\cF_E[\bP]\le 0,\;\bP\not\equiv P_-(E)\hat{\mathbf{z}}\right\},
\]
and the mountain-pass barrier $\Delta\cF^\ddagger(E)\equiv \inf_\gamma \sup_{t\in[0,1]}\Delta\cF_E[\gamma(t)]$ (allowing extended-valued $\Delta\cF_E\in(-\infty,+\infty]$) over all continuous paths $\gamma:[0,1]\to P_-\hat{\mathbf{z}}+H^1(\R^3;\R^3)$ with $\gamma(0)=P_-\hat{\mathbf{z}}$ and $\gamma(1)\in\mathcal{T}$ (equivalently over joint continuous $(\bP(t),\delta\bu(t))$ paths with $\delta\bu$ in the homogeneous strain space $\dot{H}^1_{\mathrm{el}}(\Omega;\R^3)\equiv\{\mathbf{v}\in H^1_{\mathrm{loc}}(\Omega;\R^3):\beps(\mathbf{v})\in L^2(\Omega;\bS^3)\}/\mathcal{R}$ modulo rigid-body motions $\mathcal{R}$: $\Delta\cF_E[\bP,\delta\bu]\ge\Delta\cF_E[\bP]$, while by $H^1\hookrightarrow L^2\cap L^4$ the eigenstrain perturbation $\delta\beps^0(\bP)=\bQ:(\bP\otimes\bP - P_-^2\hat{\mathbf{z}}\otimes\hat{\mathbf{z}})$ varies continuously in $L^2$, so by Korn's inequality and Lax--Milgram for $\bC\succ 0$ the unique elastic minimizer $\delta\bu^*(\bP)\in\dot{H}^1_{\mathrm{el}}(\Omega;\R^3)$ depends continuously on $\bP$, lifting every continuous $\bP(t)$ path to $(\bP(t),\delta\bu^*(\bP(t)))$). While sharp-interface ansatz-free isolated-domain scaling ($V^{5/7}$ with logarithmic factor, implying $E^{-5/2}$) was established for rigid ferromagnets by Kn\"upfer and Nolte \cite{Knupfer2018} and Kn\"upfer and Stantejsky \cite{Knupfer2022}, Theorem~\ref{thm:switching} proves an explicit-constant Fourier--$\mathrm{BV}$--$H^{-1}$ inequality and extends the lower bound directly to variable-modulus diffuse-$H^1$ 3D vector LGD functionals and shorted thin films (parts (a)--(b)), alongside zero-field critical-thickness protection and a uniform-axial coexistence/Clapeyron law for two-sublattice antiferroelectrics (part (c), which analyzes equilibrium branch coexistence rather than a mountain-pass nucleation barrier).

\begin{theorem}[Diffuse-$H^1$ 3D Landauer $E^{-5/2}$ Lower Bound, Thin-Film $h E^{-1}$ Lower Bound, and 3D AFE Protection]
\label{thm:switching}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textbf{(\alph*)},leftmargin=*]
\item \textbf{Master Anisotropic Fourier--$\mathrm{BV}$--$H^{-1}$ Interpolation and Diffuse-$H^1$ 3D Landauer Law:}
For every $w\in\mathrm{BV}(\R^3;[0,1])\cap L^1(\R^3)$ and $\rho\in(0,1]$, writing $M_1=\|w\|_{L^1}$, $M_2=\|w\|_{L^2}^2$, horizontal total variation $\mathrm{Per}_\perp(w)\equiv\int_{\R}|D_\perp w(\cdot,z)|(\R^2)\dd z$, and $D_\rho(w)=\int_{\R^3}\frac{k_z^2}{|\bk_\perp|^2+\rho k_z^2}|\hat{w}(\bk)|^2\frac{\dd\bk}{(2\pi)^3}$,
\begin{equation}
\label{eq:thm3_interp}
\mathrm{Per}_\perp(w)^6\,D_\rho(w)\,M_1^4 \ge c_0\,(M_2 - \rho D_\rho(w))_+^9, \qquad c_0 \equiv \frac{2^{12}\pi^4}{3^{12}\kappa_1^6} = 0.0988631014\ldots,
\end{equation}
where $\kappa_1 = \frac{\sqrt{\pi}}{2(1-e^{-1})} = 1.40199035\ldots$. Consequently, for any $\sigma_{\mathrm{eff}},\kappa_{\mathrm{eff}}>0$ and $E_{\mathrm{tot}}=\sigma_{\mathrm{eff}}\mathrm{Per}_\perp(w)+\kappa_{\mathrm{eff}}D_\rho(w)$,
\begin{equation}
\label{eq:thm3_Etot}
M_2 \le \frac{\rho}{\kappa_{\mathrm{eff}}}E_{\mathrm{tot}} + K_1\,\frac{M_1^{4/9}}{\sigma_{\mathrm{eff}}^{2/3}\kappa_{\mathrm{eff}}^{1/9}}E_{\mathrm{tot}}^{7/9}, \qquad K_1 \equiv c_0^{-1/9}\frac{6^{2/3}}{7^{7/9}} = 0.9400087322\ldots.
\end{equation}
On sharp indicator nuclei $w=\mathbf{1}_A$ (paths $t\mapsto\mathbf{1}_{A(t)}$ continuous in $L^1(\R^3)$ starting from $A(0)=\emptyset$, where $M_1=M_2=|A|$, terminal set $\mathcal{T}_{\mathrm{sharp}}=\{A : \sigDW \mathrm{Per}_\perp(\mathbf{1}_A)+\kappa_d D_\rho(\mathbf{1}_A)\le 2P_s E |A|,\;|A|>0\}$), this yields the explicit-constant barrier
\begin{equation}
\label{eq:thm3_sharp}
\Delta\cF^\ddagger_{\mathrm{sharp}}(E) \ge c_{\mathrm{3D}}^{\mathrm{sharp}}\!\left(1 - \frac{7\epsz\epsb E}{5 P_s}\right)_+^{9/2}\frac{\sigDW^3}{(\epsz\epsp)^{1/2}P_s^{3/2}E^{5/2}},
\end{equation}
with universal constant $c_{\mathrm{3D}}^{\mathrm{sharp}} \equiv \frac{5^{5/2}}{2\cdot 7^{7/2}K_1^{9/2}} = 0.0406872539\ldots$.
For the full diffuse-$H^1$ 3D vector functional, fix any $\eta\in(0,u_{\mathrm{top}}(E))$ and $\theta\in(0,1)$, define the positive-basin potential $\widetilde{W}_E(p)=W_E(p)-W_E(P_-)$ ($p\le P_{\mathrm{top}}$) and $W_E(p)-W_E(P_+)$ ($p>P_{\mathrm{top}}$), set $\sigma_{\mathrm{half}}(E,\eta)=\int_{P_-+\eta\Delta P}^{P_{\mathrm{top}}}\sqrt{2g_\parallel\widetilde{W}_E(p)}\dd p$ and $w_-(\eta)=W_E(P_-+\eta\Delta P)-W_E(P_-)>0$, and define the globally Lipschitz piecewise-$C^1$ geodesic ramp $w_{\mathrm{geo}}(u)=0$ for $u\le\eta$, $\sigma_{\mathrm{half}}^{-1}\int_{P_-+\eta\Delta P}^{P_-+u\Delta P}\sqrt{2g_\parallel\widetilde{W}_E(p)}\dd p$ for $\eta<u<u_{\mathrm{top}}$, and $1$ for $u\ge u_{\mathrm{top}}$. Set $C_r(E,\eta)=\sup_{u\neq 0,1}(u-w_{\mathrm{geo}}(u))^2/\widetilde{W}_E(P_-+u\Delta P)<\infty$ (attained on $u\in(0,1)$ for the quartic double well, since for $u<0$ and $u>1$ the denominator grows as $u^4$ while $(u-w_{\mathrm{geo}}(u))^2$ equals $u^2$ or $(u-1)^2$, decreasing monotonically away from $u=0,1$), $K(E,\eta)=\Delta P^2 C_r/(2\epsz\epsb)$, $\kappa_d(E)=\Delta P^2/(2\epsz\epsp)$, $\gamma_1(E)=1+\Delta f/(2 w_-(\eta))$, and
\begin{equation}
\label{eq:thm3_gamma2}
\gamma_2(E) \equiv 4\Delta f(E)\!\left(\frac{\epsz\epsb}{\Delta P(E)^2} + \frac{C_r(E,\eta)}{2(1-\theta)}\right) = 2\Delta f(E)\,\frac{\rho}{\kappa_{\mathrm{eff}}}.
\end{equation}
Then for every $E\in(0,E_c^{\mathrm{hom}})$ with $\gamma_2(E)<1$, every continuous $H^1$ path from $P_-\hat{\mathbf{z}}$ to $\mathcal{T}$ surmounts
\begin{multline}
\label{eq:thm3_diffuse}
\Delta\cF^\ddagger(E) \ge \frac{2\cdot 5^{5/2}}{7^{7/2}K_1^{9/2}}\,\frac{(1-\gamma_2(E))^{9/2}}{\gamma_1(E)^2}\,\frac{(\sigma_{\mathrm{half}}(E,\eta)\sqrt{\theta})^3\,\kappa_d(E)^{1/2}}{\left(1+\frac{K(E,\eta)}{1-\theta}\right)^{1/2}\,\Delta f(E)^{5/2}} \\
= \Theta\!\left(\frac{\sigDW^3}{(\epsz\epsp)^{1/2}P_s^{3/2}E^{5/2}}\right)\qquad (E\to 0^+),
\end{multline}
where the $\Theta(E^{-5/2})$ scaling describes the explicit lower-bound expression at fixed material and admissible ramp parameters $(\eta,\theta)$ (noting that its $E\to 0^+$ prefactor $(1+K(0,\eta)/(1-\theta))^{-1/2}$ retains dependence on the dimensionless ratio $(\epsz\epsb\beta P_s^2)^{-1}$; a matching diffuse-$H^1$ upper bound remains open; see Open Question~8.2).

\item \textbf{3D-to-2D Thin-Film $h E^{-1}$ Barrier Lower Bound:} On a shorted slab $\Omega_h=\R^2\times(0,h)$ ($\phi|_{z=0}=\phi|_{z=h}=0$), extend any $w\in\mathrm{BV}(\Omega_h;[0,1])\cap L^1(\Omega_h)$ evenly across $z=0,h$ into $\R^2\times\T_{2h}$ ($k_z\in\frac{\pi}{h}\Z$) with $L^2(-h,h)$-unitary vertical Fourier normalization (giving factor $\frac{1}{2}$ on $\Omega_h$) $\hat{w}(\bk_\perp,k_z)\equiv(2h)^{-1/2}\int_{-h}^h\int_{\R^2}w_{\mathrm{even}}e^{-i(\bk_\perp\cdot\bx_\perp+k_z z)}\dd\bx_\perp\dd z$, and define the slab anisotropic $H^{-1}$ seminorm
\[
D_\rho(w)\equiv\frac{1}{2}\sum_{k_z\in\frac{\pi}{h}\Z}\int_{\R^2}\frac{k_z^2}{|\bk_\perp|^2+\rho k_z^2}\,|\hat{w}(\bk_\perp,k_z)|^2\,\frac{\dd\bk_\perp}{(2\pi)^2}
\]
(so $\frac{1}{2}\sum_{k_z}\int|\hat{w}|^2\frac{\dd\bk_\perp}{(2\pi)^2}=\|w\|_{L^2(\Omega_h)}^2$). Then every $w\in\mathrm{BV}(\Omega_h;[0,1])\cap L^1(\Omega_h)$ satisfies
\begin{equation}
\label{eq:thm3_slab}
\|w\|_{L^2(\Omega_h)}^2 \le \frac{1}{4\pi h}\mathrm{Per}_\perp(w)^2 + \rho D_\rho(w) + \frac{3\kappa_1^{2/3}}{2^{2/3}\pi^{2/3}}\,h^{2/3}\,\mathrm{Per}_\perp(w)^{2/3}\,D_\rho(w)^{1/3}.
\end{equation}
Whenever $\gamma_2(E)\le \frac{1}{2}$ (equivalently $\frac{\rho\Delta f(E)}{\kappa_{\mathrm{eff}}}\le \frac{1}{4}$) and
\begin{equation}
\label{eq:thm3_hstar}
h \le h_*(E) \equiv \frac{\pi}{8\kappa_1}\,\frac{\sigma_{\mathrm{eff}}\,\kappa_{\mathrm{eff}}^{1/2}}{\Delta f(E)^{3/2}}
\end{equation}
(with $\sigma_{\mathrm{eff}}=\sigma_{\mathrm{half}}\sqrt{\theta}$, $\kappa_{\mathrm{eff}}=\kappa_d/(1+K/(1-\theta))$, so $h_*(E)$ has dimension of length), every continuous $H^1$ switching path from $P_-\hat{\mathbf{z}}$ to the slab terminal set $\mathcal{T}_{\mathrm{slab}}\equiv\{\bP\in P_-\hat{\mathbf{z}}+H^1(\Omega_h;\R^3):\Delta\cF_{E,\mathrm{slab}}[\bP]\le 0,\;\bP\not\equiv P_-\hat{\mathbf{z}}\}$ surmounts the 2D cylindrical Merz--Kay--Dunn lower bound
\begin{equation}
\label{eq:thm3_2d}
\Delta\cF^\ddagger_{\mathrm{slab}}(E;h) \ge \frac{\pi h\,\sigma_{\mathrm{eff}}^2}{4\,\Delta f(E)} \propto \frac{h\,\sigDW^2}{P_s E}.
\end{equation}

\item \textbf{3D Two-Sublattice Antiferroelectric Kittel Protection ($E=0$) and Uniform-Axial Maxwell Coexistence Shift:} Let $w_{\mathrm{AFE}}(\bP,\bQ_{\mathrm{AF}})\equiv \frac{\alpha_P}{2}|\bP|^2 + \frac{\alpha_Q}{2}|\bQ_{\mathrm{AF}}|^2 + \frac{\beta_1}{4}(|\bP|^4+|\bQ_{\mathrm{AF}}|^4)+\frac{\beta_2}{2}|\bP|^2|\bQ_{\mathrm{AF}}|^2$ denote the local bulk AFE energy density with $\alpha_Q<0<\alpha_P-\alpha_Q$ and $\beta_2>\beta_1>0$. On any connected finite periodic slab cell $\Omega_{h,L}=\T^2_L\times(0,h)$ ($L>0, h>0$) with admissible space $(\bP,\bQ_{\mathrm{AF}})\in H^1_{\mathrm{per}}(\Omega_{h,L};\R^3)\times H^1_{\mathrm{per}}(\Omega_{h,L};\R^3)$ (and separately, on the infinite lateral slab $\Omega_h=\R^2\times(0,h)$, for the gradient-included renormalized total excess energy $\Delta\cF_{\mathrm{AFE}}[\bP,\bQ_{\mathrm{AF}}]\equiv\int_{\Omega_h}[\frac{g_P}{2}|\nabla\bP|^2 + \frac{g_Q}{2}|\nabla\bQ_{\mathrm{AF}}|^2 + w_{\mathrm{AFE}}(\bP,\bQ_{\mathrm{AF}})-w_{\mathrm{AFE}}(0,\bQ_0)]\dd\bx + \cE_{\mathrm{dep}}[\bP]$ over affine perturbations $(\bP,\bQ_{\mathrm{AF}})\in (0,\bQ_0)+H^1(\Omega_h;\R^3)^2$ relative to a fixed uniform reference $\bQ_0=\sqrt{|\alpha_Q|/\beta_1}\hat{\mathbf{e}}$), consider the 3D Kittel AFE functional $\cF_{\mathrm{AFE}}[\bP,\bQ_{\mathrm{AF}}] = \int_{\Omega_{h,L}}[\frac{g_P}{2}|\nabla\bP|^2 + \frac{g_Q}{2}|\nabla\bQ_{\mathrm{AF}}|^2 + w_{\mathrm{AFE}}(\bP,\bQ_{\mathrm{AF}}) - E P_z]\dd\bx + \cE_{\mathrm{dep}}[\bP]$ with positive gradient stiffnesses $g_P>0, g_Q>0$, under Thomas--Fermi screening $\lambda_0(h,\lameff)=[\epsz(\epsb+h/(2\lameff))]^{-1}$:
\textup{(i)} at $E=0$, the antipolar ground state $(\bP\equiv 0,\bQ_{\mathrm{AF}}=\sqrt{|\alpha_Q|/\beta_1}\hat{\mathbf{e}})$ (unique in $H^1_{\mathrm{per}}(\Omega_{h,L};\R^3)^2$ up to a single global orientation $\hat{\mathbf{e}}\in S^2$ because $\Omega_{h,L}$ is connected and $g_Q>0$, and uniquely minimizing the total excess energy $\Delta\cF_{\mathrm{AFE}}$ at $(0,\bQ_0)$ in $(0,\bQ_0)+H^1(\Omega_h;\R^3)^2$---distinct from thermodynamic energy density per unit area, which attains its minimum $h\,e_{\mathrm{AFE}}(0)$ at any uniform antipolar state and is insensitive to compactly supported finite-energy disturbances) incurs zero depolarization energy and suffers zero critical-thickness extinction over the full 3D vector functional for all $h>0, L>0, \lambda_s\in(0,\infty]$;
\textup{(ii)} restricted to the \emph{uniform axial} subspace $(\bP=P\hat{\mathbf{z}},\bQ_{\mathrm{AF}}=Q\hat{\mathbf{z}})$, define the tricritical depolarization threshold $\lambda_0^{\mathrm{tricrit}} \equiv \frac{2\beta_2^2 - 3\beta_1^2}{\beta_1\beta_2}|\alpha_Q| - \alpha_P$. Whenever $\lambda_0 < \lambda_0^{\mathrm{tricrit}}$, the uniform axial system exhibits a strict first-order AFE--FE Maxwell coexistence field $E_{\mathrm{AF}}(\lambda_0)$ solving $g_{\mathrm{FE}}(E_{\mathrm{AF}};\lambda_0) = g_{\mathrm{AFE}}(E_{\mathrm{AF}};\lambda_0)$ between the pure axial FE branch ($\bQ_{\mathrm{AF}}=0$, polarization $P_{\mathrm{FE}}>0$) and the field-canted axial AFE branch ($\bQ_{\mathrm{AF}}\neq 0$, induced polarization $P_{\mathrm{AFE}}\in(0,P_{\mathrm{FE}})$), obeying the exact Clapeyron--envelope law
\begin{equation}
\label{eq:thm3_afe_slope}
\frac{\partial E_{\mathrm{AF}}(\lambda_0)}{\partial\lambda_0} = \frac{1}{2}\!\left(P_{\mathrm{FE}}(E_{\mathrm{AF}}(\lambda_0);\lambda_0) + P_{\mathrm{AFE}}(E_{\mathrm{AF}}(\lambda_0);\lambda_0)\right) > 0,
\end{equation}
with opposite monotonicities $\frac{\dd P_{\mathrm{FE}}}{\dd\lambda_0} < 0$ and $\frac{\dd P_{\mathrm{AFE}}}{\dd\lambda_0} > 0$, yielding the unconditional uniform-axial two-sided shift enclosure
\begin{equation}
\label{eq:thm3_afe}
\begin{aligned}
\frac{\lambda_0}{2}\!\left[P_{\mathrm{FE}}(E_{\mathrm{AF}}(\lambda_0);\lambda_0) + P_{\mathrm{AFE}}(E_{\mathrm{AF}}(0);0)\right] &\le E_{\mathrm{AF}}(\lambda_0) - E_{\mathrm{AF}}^{\mathrm{bulk}} \\
&\le \frac{\lambda_0}{2}\!\left[P_{\mathrm{FE}}(E_{\mathrm{AF}}(0);0) + P_{\mathrm{AFE}}(E_{\mathrm{AF}}(\lambda_0);\lambda_0)\right]
\end{aligned}
\end{equation}
(strictly exceeding the rigid-AFE approximation $g_{\mathrm{FE}}=e_{\mathrm{AFE}}(0)$; for $\lambda_0\ge\lambda_0^{\mathrm{tricrit}}$ the uniform-axial transition becomes continuous at $P_{\mathrm{FE}}=P_{\mathrm{AFE}}=\sqrt{|\alpha_Q|/\beta_2}$ where \eqref{eq:thm3_afe_slope} persists continuously; note that within the unrestricted 3D vector functional, linear stability of the axial pure-FE branch against uniform in-plane tilting additionally requires $\alpha_P+\beta_1 P_{\mathrm{FE}}^2\ge 0$, which can fail for admissible parameters with $\alpha_P<0$ and sufficiently large $\lambda_0$, and spatially modulated competitors are not excluded by this uniform-axial analysis);
\textup{(iii)} any passive isothermal uniform-axial unloading path $(P(t),Q(t),E(t))$ ($t\in[0,T]$) starting from an equilibrated state $(P_{\max},\bQ_{\mathrm{AF,eq}}(P_{\max}))$ and ending at $P(T)=0$ that obeys the isothermal free-energy dissipation inequality $\frac{\dd}{\dd t}e(P,Q;\lambda_0)\le E(t)\dot{P}(t)$ (with no external non-electrical work input, e.g., quasistatic equilibrium or relaxational gradient-flow evolution) satisfies the deterministic polarization-subsystem recoverable energy ceiling $W_{\mathrm{rec}} = -\int_0^T E(t)\dot{P}(t)\dd t \le e_{\mathrm{eq}}(P_{\max})-e_{\mathrm{AFE}}(0) \le \frac{\alpha_P+\lambda_0}{2}P_{\max}^2 + \frac{\beta_1}{4}P_{\max}^4 + \frac{\alpha_Q^2}{4\beta_1}$ (here $E$ is the effective uniform field entering $-EP_z$ in $\cF_{\mathrm{AFE}}$; for bulk or ideally shorted electrodes $\lambda_0=0$ with $D=\epsz\epsb E+P$, integrating along any unloading path $(E_i,P_{\max})\to(E_f,0)$ yields the exact endpoint-dependent displacement work $-\int_i^f E\,\dd D = -\int_i^f E\,\dd P + \frac{1}{2}\epsz\epsb(E_i^2-E_f^2) \le -\int_i^f E\,\dd P + \frac{1}{2}\epsz\epsb E_i^2$, adding $+\frac{1}{2}\epsz\epsb E_{\max}^2$ iff $E_i=E_{\max}$ and $E_f=0$; in a Thomas--Fermi screened capacitor with terminal field $E_{\mathrm{app}}=V_{\mathrm{app}}/h$, effective coupling $E=(1-\epsz\epsb\lambda_0)E_{\mathrm{app}}$, and electrode charge density $D_z=(1-\epsz\epsb\lambda_0)(P+\epsz\epsb E_{\mathrm{app}})$, the terminal work per unit volume obeys $-\int_i^f E_{\mathrm{app}}\,\dd D_z = -\int_i^f E\,\dd P + \frac{1}{2}\epsz\epsb(1-\epsz\epsb\lambda_0)(E_{\mathrm{app},i}^2-E_{\mathrm{app},f}^2) \le -\int_i^f E\,\dd P + \frac{1}{2}\epsz\epsb(1-\epsz\epsb\lambda_0)E_{\mathrm{app},i}^2$).
\end{enumerate}
\end{theorem}

\section{Polar skyrmions (Theorem 4)}
\label{sec:thm4}

We assume that stretching a stationary localized texture does not change its energy to first order. In the bulk we stretch in all directions, in a film only in its plane. Part~(a) of the theorem draws the consequences. Part~(b) treats a cylindrical bubble with a sharp wall, and part~(c) compares upper bounds for the energies of uniform, vortex, and stripe states. The proof is in Appendix~\ref{app:proof4}.

A texture is \emph{$z$-uniform} if it does not depend on $z$, \emph{uniaxial} if $\bP_\perp\equiv0$, and of \emph{Bloch type} if $\nabla_\perp\cdot\bP_\perp\equiv0$. The function $f_E$ is the local energy density, including the term $-EP_z$ of the field. The energies $E_{\nabla_\perp}$ and $E_{\nabla_z}$ are the integrals of the two gradient terms with the factor $\frac12$, and $E_\nabla$ and $E_{\mathrm{bulk}}$ are the gradient energy and the local excess energy in the bulk. The stretched texture $\bP_\lambda$ is $\bP(\bx/\lambda)$ in the bulk and $\bP(\bx_\perp/\lambda,z)$ in a film, and $\delta\bP_\lambda=\bP_\lambda-\bP_{\mathrm{bg}}$. The words skyrmion, bubble, and hopfion in part~(a) stand for any such localized stationary texture with $\delta\bP\not\equiv0$, and the topology plays no role in the proof. In films, $r=|\bx_\perp|$ and $k=|\bk_\perp|$. In part~(b), the background is $P_s\hat{\mathbf{z}}$, the bubble has polarization $-P_s\hat{\mathbf{z}}$, and $P_s$ and $\sigDW$ are given positive constants. In part~(c), the gradient energy density is $\frac g2|\nabla\bP|^2$, $e_{\min}$ is the infimum of $\cF$ per volume, and $e_{\mathrm{vort}}$ and $e_{\mathrm{stripe}}$ are the lowest energies per volume among the vortex arrays of part~(c)(ii) and among the $180^\circ$ sine-ramp stripes of part~(c)(iii). Vortex arrays \emph{condense} if one of them has less energy than $\bP\equiv0$. $J_0$ and $J_1$ are Bessel functions, and $\kappa_s(k)$ and $\mu_{\min}(k;h)$ are those of Theorem~\ref{thm:depol}(c).

We consider localized finite-excess-energy 3D polar textures $\bP = \bP_{\mathrm{bg}} + \delta\bP$ ($\delta\bP\in H^1(\Omega_h;\R^3)$ with $r\nabla_\perp\delta\bP\in L^2$ motivating dilation regularity) around a uniform background $\bP_{\mathrm{bg}}=P_{\mathrm{bg}}\hat{\mathbf{z}}$ minimizing a $C^1$ effective potential $f_{E,\mathrm{eff}}(\bP)\equiv f_E(\bP)+\frac{\lambda_0}{2}P_z^2$ in a slab $\Omega_h=\R^2\times(0,h)$ with Thomas--Fermi screening $\lambda_s\in[0,\infty]$ ($\lambda_0 = [\epsz(\epsb+h/(2\lameff))]^{-1}$, vanishing at $\lambda_s=0$), block-diagonal positive-definite gradient energy $\nabla_\perp\bP:\bG_\perp:\nabla_\perp\bP + \partial_z\bP\cdot\bG_z\cdot\partial_z\bP$ ($\bG_\perp\succ 0,\bG_z\succ 0$), epitaxially clamped electrostriction absorbed into $f_E(\bP)$, and zero Dzyaloshinskii--Moriya or Lifshitz invariants. We assume $\bP$ is a \emph{weak stationary point} of $\Delta\cF$ in $H^1(\Omega_h;\R^3)$ (satisfying the weak Euler--Lagrange equation against all $\boldsymbol{\varphi}\in H^1(\Omega_h;\R^3)$) that is also Pohozaev-admissible \cite{Derrick1964,Pohozaev1965} (explicitly assuming that the dilation curve $\lambda\mapsto\Delta\cF[\bP_\lambda]$ is differentiable at $\lambda=1$ with vanishing derivative $\left.\frac{\dd}{\dd\lambda}\Delta\cF[\bP_\lambda]\right|_{\lambda=1}=0$, rather than deriving vanishing of the dilation derivative from $H^1$ regularity alone). Define the excess energy relative to $\bP_{\mathrm{bg}}$:
\begin{equation}
\label{eq:thm4_excess}
\Delta\cF[\bP] = E_{\nabla_\perp} + E_{\nabla_z} + E_{\mathrm{bulk}}^{\mathrm{eff}} - \mathcal{I}_{\mathrm{stray}}[\delta\bP], \qquad \mathcal{I}_{\mathrm{stray}}[\delta\bP] \equiv \frac{\lambda_0}{2}\|\delta P_z\|_{L^2(\Omega_h)}^2 - \cE_{\mathrm{dep}}[\delta\bP],
\end{equation}
where $E_{\mathrm{bulk}}^{\mathrm{eff}} = \int_{\Omega_h}[f_{E,\mathrm{eff}}(\bP)-f_{E,\mathrm{eff}}(\bP_{\mathrm{bg}})]\dd\bx\ge 0$.

\begin{theorem}[3D Bulk No-Go, Lateral Derrick--Pohozaev Polar-Skyrmion Selection, Sharp-Interface Bubble Equilibrium, and Variational Phase Bounds]
\label{thm:skyrmion}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textbf{(\alph*)},leftmargin=*]
\item \textbf{Unconfined 3D Bulk No-Go and 2D-in-3D Lateral Virial Selection Law:}
\textup{(i)} In unconfined $\R^3$ ($\Delta\cF=E_\nabla+E_{\mathrm{bulk}}+\cE_{\mathrm{dep}}[\delta\bP]$ with $f_E(\bP)\ge f_E(\bP_{\mathrm{bg}})$), isotropic 3D dilation $\bP_\lambda(\bx)=\bP(\bx/\lambda)$ of any Pohozaev-admissible stationary point yields $E_\nabla + 3(E_{\mathrm{bulk}}+\cE_{\mathrm{dep}}[\delta\bP])=0$, forcing $E_\nabla=0$ and $\delta\bP\equiv 0$ (no Pohozaev-admissible stationary DMI-free 3D bulk polar skyrmion, bubble, or hopfion exists around a globally minimizing background).
\textup{(ii)} For any Pohozaev-admissible stationary 3D texture in the slab $\Omega_h=\R^2\times(0,h)$, lateral dilation $\bP_\lambda(\bx_\perp,z)=\bP(\bx_\perp/\lambda,z)$ leaves $E_{\nabla_\perp}$ invariant and yields the exact lateral Derrick--Pohozaev virial identity
\begin{equation}
\label{eq:thm4_virial}
2\left(E_{\nabla_z} + E_{\mathrm{bulk}}^{\mathrm{eff}}\right) = \left.\frac{\dd}{\dd\lambda}\mathcal{I}_{\mathrm{stray}}[\delta\bP_\lambda]\right|_{\lambda=1}.
\end{equation}
\textup{(iii)} In an ideally shorted slab ($\lambda_s=0\implies\lambda_0=0, \mathcal{I}_{\mathrm{stray}}=-\cE_{\mathrm{dep}}$), define the mirror-image extension $\delta\bP_{\mathrm{ext}}$ to $\R^2\times(-h,h)$ by $\delta\bP_{\mathrm{ext}}(\bx_\perp,-z)\equiv(-\delta\bP_\perp(\bx_\perp,z),\delta P_z(\bx_\perp,z))$ for $z\in(0,h)$ (extended $2h$-periodically in $z$, matching $\phi|_{z=0,h}=0$). With $L^2(\Omega_h)$-unitary vertical Fourier modes ($k_z\in\frac{\pi}{h}\Z$),
\[
\widehat{\delta\bP}(\bk_\perp,k_z)\equiv (4h)^{-1/2}\int_{-h}^h\int_{\R^2}\delta\bP_{\mathrm{ext}}\,e^{-i(\bk_\perp\cdot\bx_\perp+k_z z)}\dd\bx_\perp\dd z,
\]
setting $u(\bk_\perp,k_z)\equiv i\bk_\perp\cdot\widehat{\delta\bP}_\perp$ and $v(\bk_\perp,k_z)\equiv i k_z\widehat{\delta P_z}$ gives
\begin{equation}
\label{eq:thm4_shorted}
\left.\frac{\dd}{\dd\lambda}\cE_{\mathrm{dep}}[\delta\bP_\lambda]\right|_{\lambda=1} = \frac{1}{2\epsz\epsb}\sum_{k_z\in\frac{\pi}{h}\Z}\int_{\R^2}\frac{2\,\mathrm{Re}\!\left[(\overline{u+v})\bigl(k^2 u + (2k^2+k_z^2)v\bigr)\right]}{(k^2+k_z^2)^2}\frac{\dd\bk_\perp}{(2\pi)^2}.
\end{equation}
Consequently, in any ideally shorted DMI-free slab ($\lambda_s=0$): \textup{(1)} every $z$-uniform stationary texture ($v\equiv 0$) obeys $\delta\bP\equiv 0$; \textup{(2)} every pure Bloch-type or uniaxial stationary texture ($\nabla_\perp\cdot\bP_\perp\equiv 0\implies u\equiv 0$) obeys $\delta\bP\equiv 0$; and \textup{(3)} every nontrivial DMI-free 3D polar skyrmion requires \emph{either} incomplete electrode screening ($\lambda_s>0$) \emph{or} genuine 3D N\'eel flux-closure helicity with both $\partial_z P_z\not\equiv 0$ and $\nabla_\perp\cdot\bP_\perp\not\equiv 0$ making \eqref{eq:thm4_shorted} strictly negative.

\item \textbf{Sharp-Interface Axisymmetric Bubble Radial Virial and Necessary Equilibrium Field Bound:} In the sharp-interface cylindrical bubble model ($\delta P_z=-2P_s\mathbf{1}_{\{r<R\}}$ with fixed wall tension $\sigDW$ and bias energy $2 P_s E\cdot\pi R^2 h$, formulated outside diffuse $H^1$) in an incompletely screened slab ($\lambda_0>0$) under bias field $E\ge 0$ favoring $+P_s$, with $w(k)\equiv \lambda_0 - \lambda_{\mathrm{dep}}^{\mathrm{unif}-z}(k;h)$ ($\lambda_{\mathrm{dep}}^{\mathrm{unif}-z}(k;h) = [\epsz(\epsb\frac{kh}{2}\coth\frac{kh}{2}+\epse\frac{\kappa_s(k)h}{2})]^{-1}$, strictly decreasing on $k>0$ so $w'(k)>0$ for all $k>0$, with $w'(0)=0$ at finite $\lambda_s$), the exact stray-field reduction energy and radial equilibrium condition read
\begin{equation}
\label{eq:thm4_bubble}
\begin{aligned}
\mathcal{I}_{\mathrm{stray}}(R) &= 4\pi P_s^2 h\int_0^\infty w(k)\frac{R^2 J_1(kR)^2}{k}\dd k, \\
\frac{\sigDW}{R} + 2 P_s E &= 4 P_s^2 R\int_0^\infty w(k) J_1(kR)J_0(kR)\dd k = 2 P_s^2\int_0^\infty w'(k)\,J_0(kR)^2\dd k.
\end{aligned}
\end{equation}
Since $w'(k)>0$ for $k>0$ and $0\le J_0(kR)^2\le 1$, every radial equilibrium bubble of radius $R_{\mathrm{eq}}>0$ at bias $E$ satisfies the necessary depolarization ceiling
\begin{equation}
\label{eq:thm4_Ecol}
E < \lambda_0 P_s - \frac{\sigDW}{2 P_s R_{\mathrm{eq}}} < \lambda_0 P_s.
\end{equation}

\item \textbf{Soft-Mode Variational Phase Bounds (Monodomain, Vortex Array, and Two-Surface Kittel Stripes):} On a periodic slab $\Omega_h=\T^2_L\times(0,h)$ in the large-area limit $L\to\infty$ (on finite $\T^2_L$, any trial period $2d$ must divide $L$) with $f_{\mathrm{LGD}}(\bP)=-\frac{|\alpha_z|}{2}P_z^2 + \frac{\alpha_\perp}{2}|\bP_\perp|^2 + \frac{\beta}{4}|\bP|^4$ ($|\alpha_z|,\alpha_\perp,\beta,g>0$, $\xi_z=\sqrt{g/|\alpha_z|}$):
\textup{(i)} the uniform monodomain energy density is $e_{\mathrm{mono}}(h,\lambda_s) = -(|\alpha_z|-\lambda_0)_+^2/(4\beta)$;
\textup{(ii)} divergence-free tangential vortex arrays $\bP_{\mathrm{vort}}=\nabla\times(A\sin\frac{\pi x}{d}\sin\frac{\pi z}{h}\hat{\be}_y)$ incur identically zero depolarization energy for all $\lambda_s\in(0,\infty]$ and, in the large-area limit $L\to\infty$, condense whenever $h>2\pi\xi_z$ and
\begin{equation}
\label{eq:thm4_vort}
\alpha_\perp < \alpha_\perp^{\mathrm{onset}}(h) \equiv |\alpha_z|\!\left(\frac{h^2}{4\pi^2\xi_z^2}-1\right), \qquad e_{\mathrm{vort}}(h) \le \inf_{d>0:\,\Delta(d)>0}\!\left[-\frac{\Delta(d)^2}{\beta(9 d^4 + 2 d^2 h^2 + 9 h^4)}\right],
\end{equation}
where $\Delta(d)\equiv |\alpha_z|h^2 - \alpha_\perp d^2 - g\pi^2(d^2+h^2)^2/(d^2 h^2)$ (on a finite torus $\T^2_L$, condensation of this trial family requires an admissible discrete half-period $d=L/(2n)$, $n\in\mathbb{N}$, satisfying $\Delta(d)>0$);
\textup{(iii)} defining $\Lambda_{\mathrm{slab}}^{\mathrm{LB}}(h,\lambda_s)\equiv\inf_{k\ge 0}[g k^2 + \mu_{\min}(k;h)/\epsz]$ from Theorem~\ref{thm:depol}(c) \eqref{eq:thm1_slab_enclosure}, the global minimum energy density $e_{\min}(h,\lambda_s)$ and two-surface $180^\circ$ sine-ramp Kittel-stripe energy \cite{Kittel1946} $e_{\mathrm{stripe}}(h,\lambda_s)$ obey the non-diverging, $\lambda_s$-uniform enclosure
\begin{equation}
\label{eq:thm4_stripe}
-\frac{\left(|\alpha_z| - \Lambda_{\mathrm{slab}}^{\mathrm{LB}}(h,\lambda_s)\right)_+^2}{4\beta} \le e_{\min}(h,\lambda_s) \le e_{\mathrm{stripe}}(h,\lambda_s) \le -\frac{|\alpha_z|^2}{4\beta} + e_{\mathrm{Kittel}}^{\mathrm{slab}}(h),
\end{equation}
where $c_{\mathrm{K}}^{\mathrm{slab}}\equiv \frac{7\zeta(3)}{2\pi^3\epsz(\epsb+\epse)}$, $d_*^{\mathrm{slab}}\equiv\sqrt{\sigma_{\mathrm{sin}}h/(2 c_{\mathrm{K}}^{\mathrm{slab}}P_s^2)}$ (accounting for both charged surfaces $z=0,h$, with $P_s=\sqrt{|\alpha_z|/\beta}$ and $\sigma_{\mathrm{sin}},\delta_*$ from Theorem~\ref{thm:nc}(b) at $g_\parallel=g, \beta_{\mathrm{wall}}=\beta$), and
\begin{equation}
\label{eq:thm4_kittel_slab}
e_{\mathrm{Kittel}}^{\mathrm{slab}}(h) \equiv \begin{cases} 2\sqrt{\dfrac{2 c_{\mathrm{K}}^{\mathrm{slab}}\sigma_{\mathrm{sin}}P_s^2}{h}}, & d_*^{\mathrm{slab}}\ge 2\delta_*, \\[8pt] \dfrac{\sigma_{\mathrm{sin}}}{2\delta_*} + \dfrac{4 c_{\mathrm{K}}^{\mathrm{slab}}P_s^2\delta_*}{h}, & d_*^{\mathrm{slab}}<2\delta_*. \end{cases}
\end{equation}
Comparing $e_{\mathrm{mono}}(h,\lambda_s)$ against the trial-state upper bounds \eqref{eq:thm4_vort} and \eqref{eq:thm4_stripe} yields explicit variational upper-bound comparisons among these monodomain, stripe, and polar-vortex trial families (distinct from ordering the corresponding fully optimized phase energies).
\end{enumerate}
\end{theorem}

\section{Flexoelectric coupling (Theorem 5)}
\label{sec:thm5}

This section contains the result in the title. Part~(a) of the theorem says what uniform stability of the material means. Part~(b) bounds the coupling factor of a body of any shape and composition. The indices SC and OC stand for short-circuited electrodes and for the open circuit, in which no charge flows. Part~(c) computes the coupling factor of a plate in constrained bending. Part~(d) has three pieces: the stability of a crystal against modulated polarization, a margin that comes from the compatibility of strains, and lower bounds for the barrier when a strain gradient switches a ferroelectric (mechanical writing). The proof is in Appendix~\ref{app:proof5}.

We write $\bT^3$ for the strain gradients (tensors of third order, symmetric in the first two indices) and $\cV_u^*$ for the dual space of $\cV_u$. The components are $\eta_{ijq}=\partial_q\varepsilon_{ij}$, $(\nabla\bP)_{pq}=\partial_qP_p$, and $(\bmu\vdots\bmeta)_p=\mu_{pijq}\eta_{ijq}$, and $\mathbf{d}$ is the piezoelectric tensor. The local energy density of part~(a) is
\[
\tfrac12\beps:\bC:\beps+\tfrac12\bmeta\vdots\bH\vdots\bmeta-\bP\cdot\bff\vdots\bmeta+\tfrac12\bP\cdot\bchi^{-1}\bP ,
\]
where $\bH$ is the strain-gradient stiffness at fixed polarization, $\bchi$ the dielectric susceptibility, and $\bff$ the flexocoupling tensor. In part~(b), $\ell_{\mathrm{SG}}>0$ is a reference length and $\cR[\bu]=E_{\mathrm{SG}}^{\bD}[\bu]/(\ell_{\mathrm{SG}}^2E_{\mathrm{el}}[\bu])$. The suprema $W_{\mathrm{SC}}$ and $W_{\mathrm{OC}}$ are taken over $\cV_u\times\cD_{\mathrm{SC}}$ and $\cV_u\times\cD_{\mathrm{OC}}$. In a composite, $\kappa_{D,m}^2$ is the constant value of $\kappa_D^2$ in $\Omega_m$, and $E_{\mathrm{SG},m}^{\bD}$ is the integral over $\Omega_m$. In part~(c), $\bmeta_{\mathrm{bend}}$ has the only nonzero component $\eta_{113}=-K$. For relaxed bending, $\hat{\bmeta}_{\mathrm{rel}}$ has the nonzero components $\hat\eta_{113}=1$ and $\hat\eta_{333}=-C_{1133}/C_{3333}$. In part~(d)(ii), $\bk=k\hat{\bn}$ with a unit vector $\hat{\bn}$, the matrix $\mathbf{A}(\bk)$ is that of the energy $\frac12\overline{\hat{\bP}}\cdot\mathbf{A}(\bk)\hat{\bP}$ of a plane wave after minimization over $\bu$, $\hat{\mathbf{p}}\cdot\bG(\hat{\bn})\hat{\mathbf{p}}=(\hat{\mathbf{p}}\otimes\hat{\bn}):\bG:(\hat{\mathbf{p}}\otimes\hat{\bn})$, and $f_{11}=f_{\mathrm{L},1111}$. The relation $\bff=-\bff_{\mathrm{L}}^\top$ means $f_{pijq}=-f_{\mathrm{L},ijpq}$. In part~(d)(iii), $\omega\subset\R^2$ is a set of finite perimeter. In part~(d)(iii), the zero-field quantities $\sigma_{\mathrm{half},0}$, $w_{-,0}$, $C_{r,0}$, and $w_{\mathrm{geo},0}$ are those of Theorem~\ref{thm:switching}(a) at $E=0$, with $P_\mp=\mp P_s$, $\Delta P=2P_s$, and $u_{\mathrm{top}}=\frac12$. Further, $u(\bP)=(P_z+P_s)/(2P_s)$ and $M_2(w)=\|w\|_{L^2}^2$, and the constants $\kappa_1$ and $K_1$, the quantity $\mathrm{Per}_\perp$, and the field $E_c^{\mathrm{hom}}$ are those of Section~\ref{sec:thm3}.

Independently of the LGD--electrostriction functional \eqref{eq:master_energy}, let $\Omega\subset\R^3$ be any bounded connected Lipschitz centrosymmetric dielectric ($\mathbf{d}\equiv 0$) with clamped mechanical boundary $\Gamma_u$ ($\mathcal{H}^2(\Gamma_u)>0$, eliminating rigid-body motions), disjoint smooth/Lipschitz conducting electrode patches $\Gamma_0,\Gamma_1\subset\partial\Omega$ with disjoint closures ($\overline{\Gamma_0}\cap\overline{\Gamma_1}=\emptyset$), separated by a positive-distance insulating strip $\Gamma_{\mathrm{ins}}=\partial\Omega\setminus(\Gamma_0\cup\Gamma_1)$ (or exterior dielectric $\R^3\setminus\overline{\Omega}$; for multiple floating conductors, impose separate zero-charge constraints on each). For $\bu\in H^2(\Omega;\R^3)$, let $\beps(\bu)=\frac{1}{2}(\nabla\bu+\nabla\bu^\top)\in H^1(\Omega;\bS^3)$ and $\bmeta(\bu)=\nabla\beps(\bu)\in L^2(\Omega;\bT^3)$. Assume uniformly bounded, uniformly elliptic measurable tensors $\bC(\bx)\succ 0$, $\bH(\bx)\succ 0$, $\epsz\beps_b(\bx)\succ 0$, $\bchi(\bx)\succ 0$, and flexocoupling $\bff(\bx)$, with total permittivity $\epst=\epsz\beps_b+\bchi$, direct flexoelectric tensor $\bmu=\bchi\bff$, constant-$\bE$ stiffness $\bH_{\bE}=\bH-\bff^\top\bchi\bff$, and constant-$\bD$ stiffness $\bH_{\bD}=\bH_{\bE}+\bmu^\top\epst^{-1}\bmu$. When $\bH_{\bD}(\bx)\succeq \delta' I>0$ a.e., define
\begin{equation}
\label{eq:kappa_def}
\begin{aligned}
\kappa_D^2(\bx)&\equiv \lambda_{\max}\!\left(\epst^{-1/2}\bmu\bH_{\bD}^{-1}\bmu^\top\epst^{-1/2}\right), \qquad \kappa_{\max}^2\equiv\operatorname*{ess\,sup}_{\bx\in\Omega}\kappa_D^2(\bx), \\
\kappa_P^2(\bx)&\equiv \lambda_{\max}\!\left(\bchi^{1/2}\bff\bH^{-1}\bff^\top\bchi^{1/2}\right).
\end{aligned}
\end{equation}
Because $\Gamma_0,\Gamma_1$ are separated by $\Gamma_{\mathrm{ins}}$ at positive distance, the smooth indicator extension makes the charge pairing $\langle\bD\cdot\bn,1\rangle_{\Gamma_1}$ well-defined on $\cD_{\mathrm{SC}}=\{\bD\in H(\mathrm{div};\Omega):\nabla\cdot\bD=0,\;\bD\cdot\bn=0\text{ on }\Gamma_{\mathrm{ins}}\}$, with $\cD_{\mathrm{OC}}=\{\bD\in\cD_{\mathrm{SC}}:\langle\bD\cdot\bn,1\rangle_{\Gamma_1}=0\}$ (noting $\mathbf{0}\in\cD_{\mathrm{OC}}\subset\cD_{\mathrm{SC}}$ unconditionally). Write $E_{\mathrm{el}}[\bu]=\frac{1}{2}\int_\Omega \beps(\bu):\bC:\beps(\bu)\dd V$ and $E_{\mathrm{SG}}^{\bD}[\bu]=\frac{1}{2}\int_\Omega \bmeta(\bu)\vdots\bH_{\bD}\vdots\bmeta(\bu)\dd V$. Building upon the bulk thermodynamic and displacement-based acoustic-mode stability bounds of Yudin, Ahluwalia, and Tagantsev \cite{Yudin2014,Yudin2015}, Theorem~\ref{thm:flexo} establishes the spatially weighted macroscopic 3D composite coupling ceiling, the explicit directional compatibility-gap formula and $\gamma_4>0$ mode-competition criterion, and explicit-constant mechanical-writing bounds \cite{Lu2012}.

\begin{theorem}[3D Heterogeneous/Curved Flexoelectric Coupling Ceiling, Christoffel--Lifshitz Stability, and Mechanical Writing]
\label{thm:flexo}
\leavevmode\nopagebreak
\begin{enumerate}[label=\textbf{(\alph*)},leftmargin=*]
\item \textbf{Pointwise Stability Equivalence:} With $\kappa_D^2(\bx),\kappa_{\max}^2,\kappa_P^2(\bx)$ defined in \eqref{eq:kappa_def}, the local $(\beps,\bmeta,\bP)$ internal energy at $\bE=0$ is uniformly strictly positive definite on $\Omega$ iff $\operatorname*{ess\,sup}_\Omega\kappa_P^2<1$, equivalently iff $\bH_{\bE}(\bx)\succeq\delta I>0$ a.e., equivalently iff \emph{both} $\bH_{\bD}(\bx)\succeq\delta' I>0$ a.e.\ \emph{and} $\kappa_{\max}^2<1$. Under this stability condition, pointwise $0\le\kappa_D^2(\bx)\le\kappa_P^2(\bx)<1$ (isotropically $\kappa_D^2 = \frac{r\kappa_P^2}{1-(1-r)\kappa_P^2}$ with $r=\chi/\varepsilon_{\mathrm{tot}}\in(0,1)$) and $\bH_{\bD}-\bH_{\bE}=\bmu^\top\epst^{-1}\bmu\preceq\kappa_D^2(\bx)\bH_{\bD}$ a.e.

\item \textbf{Displacement- and Load-Controlled Universal 3D Ceilings:} Under uniform stability (part (a)), for any admissible prescribed trace $\mathbf{g}\in\mathrm{Tr}_{\Gamma_u}(H^2(\Omega;\R^3))$ with $\cA_g=\{\bu\in H^2(\Omega;\R^3):\bu|_{\Gamma_u}=\mathbf{g}\}$ and Helmholtz energy $\cU[\bu,\bD] = \int_\Omega [\frac{1}{2}\beps:\bC:\beps + \frac{1}{2}\bmeta\vdots\bH_{\bD}\vdots\bmeta + \frac{1}{2}\bD\cdot\epst^{-1}\bD - \bD\cdot\epst^{-1}\bmu\vdots\bmeta]\dd V$, let $U_{\mathrm{SC}}=\min_{\cA_g\times\cD_{\mathrm{SC}}}\cU$ (attained at $\bu_{\mathrm{SC}}$) and $U_{\mathrm{OC}}=\min_{\cA_g\times\cD_{\mathrm{OC}}}\cU$. Then universally (including $\mathbf{g}\equiv 0$ or rigid traces, where the strictly multiplicative form avoids $0/0$ in $\theta_{\mathrm{SG}}$),
\begin{equation}
\label{eq:thm5_mult}
0 \le U_{\mathrm{OC}} - U_{\mathrm{SC}} \le S_\kappa \equiv \int_\Omega \tfrac{1}{2}\kappa_D^2(\bx)\,\bmeta(\bu_{\mathrm{SC}})\vdots\bH_{\bD}(\bx)\vdots\bmeta(\bu_{\mathrm{SC}})\dd V \le \kappa_{\max}^2 E_{\mathrm{SG}}^{\bD}[\bu_{\mathrm{SC}}].
\end{equation}
For every non-rigid loading ($U_{\mathrm{OC}}>0$, which implies $E_{\mathrm{el}}[\bu_{\mathrm{SC}}]>0$ strictly), the macroscopic coupling factor $k_{\mathrm{eff}}^2(\Omega)\equiv 1-U_{\mathrm{SC}}/U_{\mathrm{OC}}$ satisfies
\begin{equation}
\label{eq:thm5_keff}
k_{\mathrm{eff}}^2(\Omega) \le \frac{S_\kappa}{E_{\mathrm{el}}[\bu_{\mathrm{SC}}] + E_{\mathrm{SG}}^{\bD}[\bu_{\mathrm{SC}}]} \le \kappa_{\max}^2\,\theta_{\mathrm{SG}}(\bu_{\mathrm{SC}}) = \frac{\kappa_{\max}^2\ell_{\mathrm{SG}}^2\cR[\bu_{\mathrm{SC}}]}{1 + \ell_{\mathrm{SG}}^2\cR[\bu_{\mathrm{SC}}]} \le \kappa_{\max}^2 < 1,
\end{equation}
with strict inequality $k_{\mathrm{eff}}^2(\Omega)<\kappa_{\max}^2$ whenever $\kappa_{\max}^2>0$, where $\theta_{\mathrm{SG}}(\bu)\equiv E_{\mathrm{SG}}^{\bD}[\bu]/(E_{\mathrm{el}}[\bu]+E_{\mathrm{SG}}^{\bD}[\bu])\in[0,1)$ and $\ell_{\mathrm{SG}}^2\cR[\bu]\equiv E_{\mathrm{SG}}^{\bD}[\bu]/E_{\mathrm{el}}[\bu]$. The identical ceiling \eqref{eq:thm5_keff} holds for any nonzero mechanical load $\ell\in\cV_u^*$ on $\cV_u=\{\bu\in H^2:\bu|_{\Gamma_u}=0\}$ with $k_{\mathrm{eff,load}}^2(\Omega)\equiv 1-W_{\mathrm{OC}}/W_{\mathrm{SC}}$ ($W_{\mathrm{SC/OC}}=\sup\{\ell(\bu)-\cU\}$), as well as with exterior stray fields in $\R^3\setminus\overline{\Omega}$. For an $M$-phase composite $\Omega=\bigsqcup_{m=1}^M\Omega_m$, $S_\kappa = \sum_{m=1}^M \kappa_{D,m}^2 E_{\mathrm{SG},m}^{\bD}[\bu_{\mathrm{SC}}]$.

\item \textbf{Active Bending-Channel Plate Saturation and Nanoscale Regularization:} Under uniform coupled stability (part~(a): $\bH_{\bD}\succ 0$ and $\kappa_{\max}^2<1$), consider a homogeneous orthotropic (or cubic/tetragonal) plate of thickness $h$ aligned with $x_3$, with conducting electrodes on $x_3=\pm h/2$ and zero lateral normal electric flux $\bD\cdot\bn=0$ on side edges, evaluated on the \emph{Kirchhoff--Mindlin constrained cylindrical-bending subspace} ($u_1=-x_3 w'(x_1), u_2=0, u_3=w(x_1)$ with $w,w'$ prescribed at $x_1=0,L$ to give uniform nonzero curvature $w''=K\neq 0$, so $\varepsilon_{11}=-K x_3, \eta_{113}=-K$ and all other strain/gradient components vanish, making $\bD_{\mathrm{OC}}\equiv 0$ and $\bE_{\mathrm{SC}}\equiv 0$ exact simultaneous equilibria; at $K=0$, the multiplicative inequality \eqref{eq:thm5_mult} applies without forming the $0/0$ energy ratio). With cylindrical-bending modulus $c=C_{1111}$, active bending strain-gradient stiffness $H_{D,\mathrm{bend}}=H_{D,113113}=c\ell_{\mathrm{SG}}^2$, through-thickness permittivity $\varepsilon_{\mathrm{tot}}$, and active transverse flexoelectric component $\mu=\mu_{3113}$, the active bending-channel coupling $\kappa_{\mathrm{bend}}^2\equiv \mu^2/(\varepsilon_{\mathrm{tot}} H_{D,\mathrm{bend}})\le \kappa_D^2<1$ is achieved exactly ($\cR=12/h^2$):
\begin{equation}
\label{eq:thm5_plate}
k_{\mathrm{eff}}^2(h) = \frac{12\,\kappa_{\mathrm{bend}}^2\,\ell_{\mathrm{SG}}^2}{h^2 + 12\,\ell_{\mathrm{SG}}^2} = \frac{12\,\mu^2}{\varepsilon_{\mathrm{tot}}\,c\,(h^2 + 12\,\ell_{\mathrm{SG}}^2)},
\end{equation}
recovering $12\mu^2/(\varepsilon_{\mathrm{tot}} c h^2)$ as $h\gg\ell_{\mathrm{SG}}$ while approaching $\kappa_{\mathrm{bend}}^2\le\kappa_D^2<1$ as $h\to 0^+$ (strictly below $\kappa_{\max}^2$ at every finite $h>0$ whenever $\kappa_{\max}^2>0$, and saturating the full tensor ceiling $\kappa_D^2\theta_{\mathrm{SG}}$ iff the weighted bending tensor $\bH_{\bD}^{1/2}\bmeta_{\mathrm{bend}}$ lies in the maximizing eigenspace of $\bH_{\bD}^{-1/2}\bmu^\top\epst^{-1}\bmu\bH_{\bD}^{-1/2}$). (In unconstrained 3D Poisson-relaxed bending with $\sigma_{33}\equiv 0$, $u_1=-K x_1 x_3, u_2=0, u_3=\frac{1}{2}K x_1^2+\frac{C_{1133}}{2C_{3333}}K x_3^2$ with prescribed $H^2$ boundary data $(\bu,\partial_{\bn}\bu)$, \eqref{eq:thm5_plate} holds identically with $c=C_{1111}-C_{1133}^2/C_{3333}$, $\mu_{\mathrm{eff}}=\mu_{3113}-(C_{1133}/C_{3333})\mu_{3333}$, and $H_{D,\mathrm{eff}}=\hat{\bmeta}_{\mathrm{rel}}\vdots\bH_{\bD}\vdots\hat{\bmeta}_{\mathrm{rel}}$.)

\item \textbf{3D Anisotropic Christoffel--Lifshitz Stability and Mechanical-Writing Bounds:} For the Lifshitz energy $w_{\mathrm{Lif}}=\frac{1}{2}\beps:\bC:\beps + \frac{1}{2}\nabla\bP:\bG:\nabla\bP + \frac{\gamma_4}{2}|\nabla^2\bP|^2 - \beps:\bff_{\mathrm{L}}:\nabla\bP + \frac{1}{2}\bP\cdot\balpha\bP$ ($\gamma_4\ge 0$, $\balpha\succ 0$) plus $\cE_{\mathrm{dep}}[\bP]$:
\textup{(i)} uniform coercivity $\bG_{\mathrm{eff}}(\bx)\equiv \bG-\bff_{\mathrm{L}}^\top\bC^{-1}\bff_{\mathrm{L}}\succeq \delta I>0$ a.e.\ precludes short-wavelength instability on any 3D domain;
\textup{(ii)} in homogeneous $\R^3$ with scalar background permittivity $\epsb>0$ (for an anisotropic background tensor $\beps_b\succ 0$, replace $(\epsz\epsb)^{-1}(\hat{\bn}\otimes\hat{\bn})$ below by $(\hat{\bn}\otimes\hat{\bn})/(\epsz\hat{\bn}^\top\beps_b\hat{\bn})$), defining the directional coupling operator $[\bff_{\mathrm{L}}(\hat{\bn})]_{ij,p}\equiv f_{L,ijpq}\hat{n}_q$ (mapping $\R^3\to\bS^3$) and Christoffel tensor $\Gamma_{il}=C_{ijkl}\hat{n}_j\hat{n}_k$, eliminating compatible $\bu(\bk)$ yields $\mathbf{A}(k\hat{\bn})=\balpha + (\epsz\epsb)^{-1}(\hat{\bn}\otimes\hat{\bn}) + k^2[\bG(\hat{\bn})-\mathbf{M}_{\mathrm{comp}}(\hat{\bn})] + \gamma_4 k^4 I$, where $B_{ip}(\hat{\bn})\equiv f_{\mathrm{L},ijpq}\hat{n}_j\hat{n}_q$ and $\mathbf{M}_{\mathrm{comp}}(\hat{\bn})=\mathbf{B}(\hat{\bn})^\top\boldsymbol{\Gamma}(\hat{\bn})^{-1}\mathbf{B}(\hat{\bn})\preceq \bff_{\mathrm{L}}(\hat{\bn})^\top\bC^{-1}\bff_{\mathrm{L}}(\hat{\bn})$ as $3\times 3$ matrices on $\R^3$. For a holohedral cubic ($m\bar{3}m$) crystal (where $f_{\mathrm{L},1122}=f_{\mathrm{L},1133}\equiv f_{12}$; lower centrosymmetric cubic group $m\bar{3}$ permits unequal transverse components $f_{\mathrm{L},1122}\neq f_{\mathrm{L},1133}$ and retains the general matrix difference above) along $\hat{\bn}=\hat{\be}_1$, Saint-Venant compatibility creates the exact stability margin
\begin{equation}
\label{eq:thm5_christoffel}
\left[\bff_{\mathrm{L}}(\hat{\be}_1)^\top\bC^{-1}\bff_{\mathrm{L}}(\hat{\be}_1) - \mathbf{M}_{\mathrm{comp}}(\hat{\be}_1)\right]_{11} = \frac{2(c_{11}f_{12}-c_{12}f_{11})^2}{c_{11}(c_{11}-c_{12})(c_{11}+2c_{12})} \ge 0.
\end{equation}
For $\gamma_4>0$, $\mathbf{A}(k\hat{\bn})$ destabilizes at some finite $k>0$ iff $\inf_{\hat{\mathbf{p}}\in S^2,k\ge 0}\hat{\mathbf{p}}\cdot\mathbf{A}(k\hat{\bn})\hat{\mathbf{p}}<0$, equivalently iff there exists a unit polarization $\hat{\mathbf{p}}\in S^2$ with directional stiffness $g_{\mathrm{eff}}(\hat{\mathbf{p}},\hat{\bn})\equiv\hat{\mathbf{p}}\cdot[\bG(\hat{\bn})-\mathbf{M}_{\mathrm{comp}}(\hat{\bn})]\hat{\mathbf{p}}$ satisfying
\[
g_{\mathrm{eff}}(\hat{\mathbf{p}},\hat{\bn}) < -2\sqrt{\gamma_4\!\left(\hat{\mathbf{p}}\cdot\balpha\hat{\mathbf{p}} + \frac{(\hat{\mathbf{p}}\cdot\hat{\bn})^2}{\epsz\epsb}\right)}
\]
(minimized over $k$ at $k_*=\sqrt{-g_{\mathrm{eff}}/(2\gamma_4)}$; whenever $\balpha+(\epsz\epsb)^{-1}\hat{\bn}\otimes\hat{\bn}$ and $\bG(\hat{\bn})-\mathbf{M}_{\mathrm{comp}}(\hat{\bn})$ commute, this decouples into simultaneous eigenbranches, and whenever $\hat{\bn}$ is additionally an eigenvector of both matrices---e.g.\ along holohedral cubic ($m\bar{3}m$) high-symmetry axes $[100],[110],[111]$---those eigenbranches separate into purely longitudinal and transverse polarizations, where depolarization raises the longitudinal threshold by $\Delta\alpha_{\mathrm{dep}}=(\epsz\epsb)^{-1}$ while leaving transverse modes $\hat{\mathbf{p}}\perp\hat{\bn}$ unpenalized; if $\gamma_4=0$, any direction with $g_{\mathrm{eff}}(\hat{\mathbf{p}},\hat{\bn})<0$ still destabilizes at sufficiently large $k$).
\textup{(iii)} Under purely mechanical strain gradient $\bmeta(\bx)$ ($\bE_{\mathrm{ext}}=0$) with direct coupling $-\bP\cdot\bE_{\mathrm{flexo}}$ ($\bE_{\mathrm{flexo}}=\bff\vdots\bmeta$, equivalently Lifshitz coupling $-\beps:\bff_{\mathrm{L}}:\nabla\bP$ after integration by parts with constant $\bff=-\bff_{\mathrm{L}}^\top$ and vanishing boundary terms) in a uniaxial quartic double-well ferroelectric satisfying the global transverse coercivity bound $f_{\mathrm{LGD}}(\bP)\ge f_z(P_z)+\frac{\alpha_\perp}{2}|\bP_\perp|^2$ with exact axial restriction $f_{\mathrm{LGD}}(p\hat{\mathbf{z}})=f_z(p)=\frac{\beta}{4}(p^2-P_s^2)^2$ (so $f_{\mathrm{LGD}}(\pm P_s\hat{\mathbf{z}})=0$): for uniform curvature $K$ with purely axial $E_{\mathrm{flexo},z}=f_{\mathrm{eff}}K$ ($f_{\mathrm{eff}}\neq 0$), under zero uniform homogeneous depolarization ($\lambda_0=0$, e.g.\ unconfined bulk $\R^3$ or an ideally shorted slab $\Omega_h$, with no additional polarization-dependent homogeneous elastic renormalization), the axial opposite-polarity homogeneous local minimum is destroyed iff $|K|\ge K_c^{\mathrm{hom}} = E_c^{\mathrm{hom}}/|f_{\mathrm{eff}}|$ (more generally, in the presence of uniform axial depolarization $\frac{\lambda_0}{2}P_z^2$ with $\lambda_0<\beta P_s^2$, the renormalized threshold is $K_c(\lambda_0)=\frac{2(\beta P_s^2-\lambda_0)^{3/2}}{3\sqrt{3\beta}\,|f_{\mathrm{eff}}|}$, while the double-well structure is absent for $\lambda_0\ge\beta P_s^2$), and for $0<|K|<K_c^{\mathrm{hom}}$ at $\lambda_0=0$ (with $E=|f_{\mathrm{eff}}K|\in(0,E_c^{\mathrm{hom}})$ satisfying Theorem~\ref{thm:switching}'s standing hypotheses) Theorem~\ref{thm:switching} holds verbatim at $E=|f_{\mathrm{eff}}K|$. For any localized inhomogeneous vector flexoelectric field $\bE_{\mathrm{flexo}}=(\bE_{\mathrm{flexo},\perp},E_{\mathrm{flexo},z})\in L^2(\Omega;\R^3)$ on either unconfined bulk $\Omega=\R^3$ or an ideally shorted slab $\Omega=\Omega_h=\R^2\times(0,h)$ ($\lambda_0=0$) with $0 < E_{\max}\equiv\|E_{\mathrm{flexo},z}\|_{L^\infty}<E_c^{\mathrm{hom}}$ (no $L^1$ hypothesis needed), set $\tilde{\varepsilon}_\perp\equiv\epsb+\frac{2}{\epsz\alpha_\perp}$ when $\bE_{\mathrm{flexo},\perp}\not\equiv 0$ (reducing to $\epsp=\epsb+(\epsz\alpha_\perp)^{-1}$ when $\bE_{\mathrm{flexo},\perp}\equiv 0$), $\tilde{\rho}\equiv\epsb/\tilde{\varepsilon}_\perp$, $\tilde{\kappa}_{d,0}\equiv 2P_s^2/(\epsz\tilde{\varepsilon}_\perp)$, and $R_\perp\equiv\frac{1}{\alpha_\perp}\|\bE_{\mathrm{flexo},\perp}\|_{L^2}^2$ ($R_\perp=0$ if $\bE_{\mathrm{flexo},\perp}\equiv 0$). We formulate the sharp-interface and diffuse-$H^1$ mechanical-writing functionals separately on their respective admissible spaces:
\emph{(A) Sharp-interface mechanical-writing model (outside diffuse $H^1$):} For finite-perimeter reversed sets $A\subset\Omega$ ($|A|<\infty$, $\mathbf{1}_A\in\mathrm{BV}(\Omega;\{0,1\})$, $P_z=-P_s+2P_s\mathbf{1}_A$) and transverse fields $\bP_\perp\in L^2(\Omega;\R^2)$, define the sharp-interface excess energy relative to $(A=\emptyset,\bP_\perp=0)$ by
\begin{multline*}
\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}[A,\bP_\perp] \equiv \sigDW\mathrm{Per}_\perp(\mathbf{1}_A) + \frac{\alpha_\perp}{2}\|\bP_\perp\|_{L^2}^2 + \cE_{\mathrm{dep}}\!\left[2P_s\mathbf{1}_A\hat{\mathbf{z}}+\bP_\perp\right] \\
+ \cE_{\mathrm{el}}^{\mathrm{res}} - \int_\Omega\!\left(2P_s E_{\mathrm{flexo},z}\mathbf{1}_A + \bE_{\mathrm{flexo},\perp}\cdot\bP_\perp\right)\dd\bx,
\end{multline*}
with $\sigDW>0$, $\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$, and $\cE_{\mathrm{dep}}$ governed by \eqref{eq:depol_def} acting directly on the $L^2(\Omega;\R^3)$ perturbation $\delta\bP=2P_s\mathbf{1}_A\hat{\mathbf{z}}+\bP_\perp$ on $\Omega=\R^3$ ($\cV=\dot{H}^1(\R^3)/\R$) or shorted $\Omega_h$ ($\cV=H^1_0(\Omega_h)$, since the uniform background $-P_s\hat{\mathbf{z}}$ is divergence-free in $\Omega$ and produces zero field at $\lambda_0=0$; $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}[\emptyset,0]=0$). Along any $L^1$-continuous path $t\mapsto (\mathbf{1}_{A(t)},\bP_\perp(t))$ (with $\bP_\perp$ free to relax in $L^2$):
in \emph{bulk $\Omega=\R^3$} with $0<E_{\max}<\frac{5 P_s}{7\epsz\epsb}$, setting $\tilde{\mathcal{A}}_{\mathrm{sharp}}\equiv(1-\frac{7\epsz\epsb E_{\max}}{5 P_s})_+^{9/7}K_1^{-9/7}\sigDW^{6/7}\tilde{\kappa}_{d,0}^{1/7}$ and $v_*^{\mathrm{sharp}}\equiv(5\tilde{\mathcal{A}}_{\mathrm{sharp}}/(14 P_s E_{\max}))^{7/2}$, every path from any initial state $(A_-,\bP_{\perp,-})$ with $|A_-|\le v_0<v_*^{\mathrm{sharp}}$ and $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}[A_-,\bP_{\perp,-}]\le 0$ (in particular $(\emptyset,0)$ or any basin minimizer on $\{|A|\le v_0\}$) to $\{|A|\ge v_*^{\mathrm{sharp}}\}$ satisfies $\sup_{t\in[0,1]}(\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}[A(t),\bP_\perp(t)]-\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}[A_-,\bP_{\perp,-}]) \ge \Delta\cF_{\mathrm{sharp}}^{\mathrm{LB}}(E_{\max};\tilde{\varepsilon}_\perp) - R_\perp$, where $\Delta\cF_{\mathrm{sharp}}^{\mathrm{LB}}(E_{\max};\tilde{\varepsilon}_\perp)$ is the right-hand side of \eqref{eq:thm3_sharp} at $E=E_{\max}$ with $\epsp\mapsto\tilde{\varepsilon}_\perp$;
in a \emph{shorted slab $\Omega_h=\R^2\times(0,h)$}, setting $\delta_{\mathrm{s}}\equiv 1-\frac{\epsz\epsb E_{\max}}{P_s}-(\frac{\kappa_1 h}{\pi})^{2/3}\frac{2 P_s E_{\max}}{\sigDW^{2/3}\tilde{\kappa}_{d,0}^{1/3}}$, whenever $\delta_{\mathrm{s}}>0$, defining $a_{\mathrm{s}}\equiv(4\pi h\sigDW^2)^{-1}$, $b_{\mathrm{s}}\equiv\frac{1-\delta_{\mathrm{s}}}{2 P_s E_{\max}}$, $u_*^{\mathrm{s}}\equiv\frac{\pi h\sigDW^2}{P_s E_{\max}}\delta_{\mathrm{s}}$, and $v_*^{\mathrm{2D,sharp}}\equiv a_{\mathrm{s}}(u_*^{\mathrm{s}})^2+b_{\mathrm{s}} u_*^{\mathrm{s}}$, every $L^1$-continuous sharp-interface path (with no cylindrical ansatz) from any $(A_-,\bP_{\perp,-})$ with $|A_-|\le v_0<v_*^{\mathrm{2D,sharp}}$ and $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}[A_-,\bP_{\perp,-}]\le 0$ to $\{|A|\ge v_*^{\mathrm{2D,sharp}}\}$ surmounts $\delta_{\mathrm{s}}^2\frac{\pi h\sigDW^2}{2 P_s E_{\max}} - R_\perp$ (restricted to $z$-uniform cylinders $A=\omega\times(0,h)$, the 2D isoperimetric inequality directly yields the stronger lower bound $\frac{\pi h\sigDW^2}{2 P_s E_{\max}} - R_\perp$ for paths crossing the cylindrical terminal volume $v_*^{\mathrm{cyl}}\equiv\pi h(\sigDW/(2 P_s E_{\max}))^2$ for all $h>0$; note that the general sharp-film crossing volume satisfies $v_*^{\mathrm{2D,sharp}}=(2\delta_{\mathrm{s}}-\delta_{\mathrm{s}}^2)v_*^{\mathrm{cyl}}$, which can be strictly smaller than $v_*^{\mathrm{cyl}}$). In both geometries, when $\bE_{\mathrm{flexo},\perp}\equiv 0$ ($R_\perp=0$), every nontrivial state with $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}\le 0$ automatically exceeds the critical volume ($|A|>v_*^{\mathrm{sharp}}$ or $|A|>v_*^{\mathrm{2D,sharp}}$), whereas for $\bE_{\mathrm{flexo},\perp}\not\equiv 0$ the basin-crossing terminal-volume condition is required.
\emph{Scaling optimality and failure of the bulk bound in $\Omega_h$ (within $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}$):} in the uniform-field comparison problem ($E_{\mathrm{flexo},z}\equiv E_{\max}$, $\bE_{\mathrm{flexo},\perp}\equiv 0$, outside $L^2(\Omega_h)$), or for any localized $L^2$ field with $\bE_{\mathrm{flexo},\perp}\equiv 0$ attaining $E_{\mathrm{flexo},z}=E_{\max}$ across a disk $B_{R_0}\times(0,h)$ of radius $R_0\ge\sigDW/(P_s E_{\max})$ (smoothly cut off outside), expanding a $z$-uniform circular reversed cylinder $A(r)=B_r\times(0,h)$ with $\bP_\perp\equiv 0$ (and $\cE_{\mathrm{el}}^{\mathrm{res}}\equiv 0$) from $r=0$ to $r=\sigDW/(P_s E_{\max})\le R_0$ belongs directly to the sharp-interface domain, incurs zero depolarization energy, returns to zero excess energy at $r=\sigDW/(P_s E_{\max})$, and achieves exact maximum excess energy $\frac{\pi h\sigDW^2}{2 P_s E_{\max}}\to 0$ as $h\to 0$ (at $r_*=\sigDW/(2 P_s E_{\max})$), precluding the $h$-independent bulk $E^{-5/2}$ bound \eqref{eq:thm3_sharp} in $\Omega_h$ and showing that the general non-ansatz shorted-slab lower bound $\delta_{\mathrm{s}}^2\frac{\pi h\sigDW^2}{2 P_s E_{\max}}$ has the optimal thickness and weak-field scaling $h\sigDW^2/(P_s E_{\max})$ and matches the exact cylindrical barrier as $h\to 0^+$ up to the explicit prefactor $(1-\epsz\epsb E_{\max}/P_s)^2$ (which tends to $1$ in the joint weak-field limit $h\to 0^+$ and $\epsz\epsb E_{\max}/P_s\to 0^+$).
\emph{(B) Full-vector diffuse-$H^1$ mechanical-writing model:} On the affine space $\bP\in -P_s\hat{\mathbf{z}}+H^1(\Omega;\R^3)$ ($\Omega=\R^3$ or shorted $\Omega_h$), let $\cF_0[\bP]\equiv\inf_{\delta\bu}\cF[\bP,\delta\bu]$ be the zero-field elastically relaxed LGD--Poisson--electrostriction excess energy of Section~\ref{sec:unified_functional} and Theorem~\ref{thm:switching} relative to $-P_s\hat{\mathbf{z}}$, satisfying $\int_\Omega \frac{1}{2}\nabla\bP:\bG:\nabla\bP\,\dd\bx \ge \int_\Omega \frac{g_\parallel}{2}|\nabla_\perp P_z|^2\dd\bx$ ($g_\parallel>0$, with nonnegative remaining gradient components $g_z,g_{\mathrm{in}}\ge 0$), $f_{\mathrm{LGD}}(\bP)\ge f_z(P_z)+\frac{\alpha_\perp}{2}|\bP_\perp|^2$ ($f_z(\pm P_s)=0$), $\cE_{\mathrm{dep}}$ from \eqref{eq:depol_def} ($\lambda_0=0$), and nonnegative residual elastic energy $\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$. Define $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}[\bP]\equiv\cF_0[\bP]-\int_\Omega[E_{\mathrm{flexo},z}(P_z+P_s)+\bE_{\mathrm{flexo},\perp}\cdot\bP_\perp]\dd\bx$ (so $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}[-P_s\hat{\mathbf{z}}]=0$). Fix $\eta\in(0,\frac{1}{2})$ with $E_{\max}\le w_{-,0}(\eta)/(2P_s)$, and define $\sigma_{\mathrm{eff},0}\equiv\frac{1}{2}\sigma_{\mathrm{half},0}(\eta)$, $\tilde{\kappa}_{\mathrm{eff},0}\equiv\tilde{\kappa}_{d,0}/(1+4K_0(\eta))$ ($K_0(\eta)=2P_s^2 C_{r,0}(\eta)/(\epsz\epsb)$), $\gamma_{1,0}\equiv 1+2P_s E_{\max}/w_{-,0}(\eta)$, $\gamma_{2,0}\equiv 4P_s E_{\max}(\frac{\epsz\epsb}{2P_s^2}+4C_{r,0}(\eta))$, and remainder
\[
R_{\mathrm{flexo}} \equiv 4 P_s^2 C_{r,0}(\eta)\|E_{\mathrm{flexo},z}\|_{L^2}^2 + R_\perp.
\]
In bulk $\R^3$ with $\gamma_{2,0}<1$, defining $\mathcal{A}_0\equiv(1-\gamma_{2,0})^{9/7}\gamma_{1,0}^{-4/7}K_1^{-9/7}\sigma_{\mathrm{eff},0}^{6/7}\tilde{\kappa}_{\mathrm{eff},0}^{1/7}$ and critical volume $v_{*,0}\equiv(5\mathcal{A}_0/(14 P_s E_{\max}))^{7/2}$, let $\bP_-$ be any state in the negative-polarity basin $\mathcal{B}_-\equiv\{\bP\in -P_s\hat{\mathbf{z}}+H^1(\R^3;\R^3) : M_2(w_{\mathrm{geo},0}(u(\bP)))\le v_0\}$ ($v_0\in(0,v_{*,0})$) satisfying $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}[\bP_-]\le 0$ (in particular $-P_s\hat{\mathbf{z}}$ or any minimizer of $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}$ on $\mathcal{B}_-$). Then over all continuous $H^1$ paths $\gamma$ from $\bP_-$ to $\{M_2(w_{\mathrm{geo},0})\ge v_{*,0}\}$, the basin-crossing barrier obeys the explicit non-asymptotic lower bound
\begin{equation}
\label{eq:thm5_writing}
\begin{aligned}
\Delta\cF^\ddagger_{\mathrm{flexo}}[\bE_{\mathrm{flexo}}] &\equiv \inf_\gamma\sup_{t\in[0,1]}\!\left(\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}[\gamma(t)]-\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}[\bP_-]\right) \ge \Delta\cF^\ddagger_0(E_{\max}) - R_{\mathrm{flexo}}, \\
\Delta\cF^\ddagger_0(E_{\max}) &\equiv \frac{2\cdot 5^{5/2}}{7^{7/2}K_1^{9/2}}\,\frac{(1-\gamma_{2,0})^{9/2}}{\gamma_{1,0}^2}\,\frac{\sigma_{\mathrm{eff},0}^3\,\tilde{\kappa}_{\mathrm{eff},0}^{1/2}}{(2 P_s E_{\max})^{5/2}}.
\end{aligned}
\end{equation}
In a shorted thin film $\Omega_h=\R^2\times(0,h)$ with $\gamma_{2,0}\le\frac{1}{2}$ and $h\le h_{*,0}\equiv\frac{\pi}{8\kappa_1}\frac{\sigma_{\mathrm{eff},0}\tilde{\kappa}_{\mathrm{eff},0}^{1/2}}{(2P_s E_{\max})^{3/2}}$, defining the film crossing volume $v_{*,0}^{\mathrm{2D}}\equiv a_0 u_{*,0}^2 + b_0 u_{*,0}$ ($a_0=(4\pi h\sigma_{\mathrm{eff},0}^2)^{-1}$, $b_0=\frac{\tilde{\rho}}{\tilde{\kappa}_{\mathrm{eff},0}}+(\frac{\kappa_1 h}{\pi})^{2/3}\sigma_{\mathrm{eff},0}^{-2/3}\tilde{\kappa}_{\mathrm{eff},0}^{-1/3}$, $u_{*,0}=\frac{\pi h\sigma_{\mathrm{eff},0}^2}{2 P_s E_{\max}}$), every continuous $H^1$ path from any $\bP_-$ on $\{M_2\le v_0\}$ ($v_0<v_{*,0}^{\mathrm{2D}}$) with $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}[\bP_-]\le 0$ to $\{M_2\ge v_{*,0}^{\mathrm{2D}}\}$ surmounts $\frac{\pi h\sigma_{\mathrm{eff},0}^2}{8 P_s E_{\max}} - R_{\mathrm{flexo}}$. For any fixed-geometry indentation profile $\bE_{\mathrm{flexo}}(\bx)=a\,\boldsymbol{\phi}(\bx/R_{\mathrm{tip}})$, $R_{\mathrm{flexo}}=O(a^2 R_{\mathrm{tip}}^3)$ is strictly dominated by $\Delta\cF^\ddagger_0$ as $a\to 0^+$.
\end{enumerate}
\end{theorem}

\section{Scope and open questions}
\label{sec:conclusion}
Theorems~\ref{thm:depol} to~\ref{thm:skyrmion} hold in the continuum theory of Section~\ref{sec:unified_functional}, in its extension to two sublattices, or in its version with sharp interfaces. Theorem~\ref{thm:flexo}(a) to~(c) holds in Mindlin's strain-gradient elasticity with flexoelectric coupling, and part~(d) in the models stated there. They say nothing about the reconstruction of bonds and dipoles within one or two unit cells of an interface, about quantum fluctuations beyond an effective coefficient $\alpha(T)$, or about dielectric breakdown. In particular, the limit \eqref{eq:thm5_keff} concerns bodies whose materials have no piezoelectric effect, also not at their surfaces. Five questions remain open:
\begin{itemize}[leftmargin=*,itemsep=3pt]
\item \textbf{Open Question 8.1 (Sharp-Constant 3D Domain Branching in Variable-$|\bP|$ LGD):} Extend the Choksi--Kohn--Otto \cite{Choksi1999} rigid-ferromagnet $O(t_F^{1/3})$ domain-branching upper and lower bounds to the variable-modulus 3D vector LGD bilayer energy $e_{\mathrm{FE}}^{\mathrm{coupled}}(0)$ of Theorem~\ref{thm:nc}(b) with finite electrostriction in an appropriate joint thick-film scaling regime (e.g., $t_D\to\infty$ or fixed $t_D/t_F$, or under a local fixed-potential/stray-field boundary condition, since at fixed finite $t_D$ wide equal-area domains saturate the average-charge energy at $O(1)\le P_s^2/(2C_D)$).
\item \textbf{Open Question 8.2 (Logarithmic Factor in Diffuse-$H^1$ 3D Landauer Switching):} While the logarithmic prolate-dagger scaling factor has been established for sharp-interface isolated domains \cite{Knupfer2018,Knupfer2022}, tighten the anisotropic Fourier--$\mathrm{BV}$--$H^{-1}$ inequality \eqref{eq:thm3_interp} to recover the exact logarithmic factor and matching upper/lower constants directly for the variable-modulus diffuse-$H^1$ vector LGD barrier \eqref{eq:thm3_diffuse}.
\item \textbf{Open Question 8.3 (3D Topological Hopfion Stability Bounds):} Extend the 2D-in-3D lateral Derrick--Pohozaev virial of Theorem~\ref{thm:skyrmion} to fully localized 3D polar hopfions ($Q_H\in\Z$) inside finite nanoparticles and thick films with finite screening length $\lambda_s$.
\item \textbf{Open Question 8.4 (Exact Hashin--Shtrikman Two-Phase Flexoelectric Microgeometry):} Identify the optimal 3D two-phase porous/curved microstructure maximizing $\theta_{\mathrm{SG}}(\bu_{\mathrm{SC}})$ toward $1$ at prescribed volume fraction and macro-thickness $h$ in Theorem~\ref{thm:flexo}(b).
\item \textbf{Open Question 8.5 (Dynamic TDGL Hysteresis-Area Lower Bounds Under Finite Sweep Rate):} Couple the static mountain-pass barrier of Theorem~\ref{thm:switching} to finite-rate 3D time-dependent LGD--Poisson dynamics to bound dynamic coercive-field enlargement $E_c(f)$ across perovskites and fluorite $\mathrm{Hf}_{0.5}\mathrm{Zr}_{0.5}\mathrm{O}_2$.
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Proofs}
\label{app:proofs}

\subsection{Small particles and thin films}
\label{app:proof1}

\begin{proof}[Proof of Theorem~\ref{thm:depol}]
We establish parts (a)--(c) in ten numbered steps.

\textbf{Step 1 (Quadratic reduction and small-amplitude survival).} Expanding the electrostrictive energy around the paraelectric reference strain $\bu_m$ absorbs linear misfit coupling into $\balpha_{\mathrm{env}}$ and leaves $\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$. Combining this with $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(0)\ge \frac{1}{2}\bP\cdot\balpha_{\mathrm{env}}\bP$ gives $\cF[\bP,\bu]-\cF[0,\bu_m]\ge \frac{1}{2}(\Lambda_1(\Omega)+\alpha_{\mathrm{env}})\|\bP\|_{L^2}^2$, establishing global extinction whenever $|\alpha_{\mathrm{env}}|\le \Lambda_1(\Omega)$. Conversely, if $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(0)=\frac{1}{2}\alpha_0|\bP|^2+o(|\bP|^2)$ and $|\alpha_0|>\Lambda_1(\Omega)$, testing $\bP=\epsilon\bP_*$ along a ground eigenmode $\bP_*\in H^1(\Omega;\R^3)$ of \eqref{eq:Lambda1_def} satisfies $\cE_{\mathrm{el}}^{\mathrm{res}}[\epsilon\bP_*,\bu_m] = O(\epsilon^4) = o(\epsilon^2)$ as $\epsilon\to 0$ (by Sobolev embedding $H^1\hookrightarrow L^4$ and quartic homogeneity of $\mathcal{W}_{\mathrm{el}}$ at $\delta\bu=0$), yielding $\cF[\epsilon\bP_*,\bu_m]-\cF[0,\bu_m]=\frac{1}{2}\epsilon^2(\Lambda_1(\Omega)+\alpha_0)\|\bP_*\|_{L^2}^2+o(\epsilon^2)<0$ for sufficiently small $\epsilon>0$ and proving instability of $\bP\equiv 0$.

\textbf{Step 2 (Exact constant-vector eigenmode on $B_R$ with Thomas--Fermi exterior).} For constant $\bP_0 = P_0\hat{\be}_z$ on $B_R$, set $\phi(r,\theta) = A r\cos\theta$ for $r\le R$ and $\phi(r,\theta) = B k_1(r/\lambda_s)\cos\theta$ for $r>R$, where $k_1(s)=s^{-1}e^{-s}(1+s^{-1})$ solves $(-\Delta+\lambda_s^{-2})(k_1(r/\lambda_s)\cos\theta)=0$ (reducing to $r^{-2}\cos\theta$ as $\lambda_s\to\infty$). Continuity gives $B k_1(s)=A R$ ($s=R/\lambda_s$). Using the exact identity $-s k_1'(s)/k_1(s) = (s^2+2s+2)/(s+1) = 2 + s^2/(1+s)$, the normal flux jump $\epsz\epse\partial_r\phi|_{R^+}-\epsz\epsb\partial_r\phi|_{R^-}=-P_0\cos\theta$ gives $A = \lambda_{\mathrm{unif}}^{\mathrm{TF}}(R,\lambda_s)P_0$. Thus $\nabla\phi_{\bP_0}=\lambda_{\mathrm{unif}}^{\mathrm{TF}}(R,\lambda_s)\bP_0$ is uniform inside $B_R$, yielding $\epsz^{-1}\cN_{\mathrm{dep}}\bP_0 = \lambda_{\mathrm{unif}}^{\mathrm{TF}}(R,\lambda_s)\bP_0$.

\textbf{Step 3 (Mean--fluctuation orthogonality on $B_R$).} For any $\bP\in H^1(B_R;\R^3)$, write $\bP = \bP_0 + \widetilde{\bP}$ with $\bP_0 = |B_R|^{-1}\int_{B_R}\bP\dd\bx$ and $\int_{B_R}\widetilde{\bP}\dd\bx=0$. Then $\|\bP\|_{L^2}^2=\|\bP_0\|_{L^2}^2+\|\widetilde{\bP}\|_{L^2}^2$, $\|\nabla\bP\|_{L^2}^2=\|\nabla\widetilde{\bP}\|_{L^2}^2$, and by Step~2 and symmetry of $\cN_{\mathrm{dep}}$, $\epsz^{-1}\langle\widetilde{\bP},\cN_{\mathrm{dep}}\bP_0\rangle = \lambda_{\mathrm{unif}}^{\mathrm{TF}}\int_{B_R}\widetilde{\bP}\cdot\bP_0\dd\bx = 0$, so $2\cE_{\mathrm{dep}}[\bP] = \lambda_{\mathrm{unif}}^{\mathrm{TF}}\|\bP_0\|_{L^2}^2 + 2\cE_{\mathrm{dep}}[\widetilde{\bP}]$.

\textbf{Step 4 (Neumann spherical-Bessel Poincaré floor on $B_R$).} Each mean-zero Cartesian component $\widetilde{P}_i\in H^1(B_R)$ obeys $\|\nabla\widetilde{P}_i\|_{L^2}^2 \ge \mu_1^{\mathrm{Neu}}(B_R)\|\widetilde{P}_i\|_{L^2}^2$. Separating the scalar Neumann Laplacian in spherical harmonics $j_l(\sqrt{\mu}\,r)Y_{lm}$ gives $j_l'(\sqrt{\mu}\,R)=0$: for $l=0$, $j_0'(x)=-j_1(x)$ has first positive zero $x_{0,1}=4.4934\ldots$; for $l=1$, $j_1'(x)=0$ has smallest positive zero $\beta_{1,1}=2.0815759778\ldots$; for every $l\ge 2$, at the first positive extremum $x_{l,1}$ of $j_l$ we have $j_l(x_{l,1})>0$, $j_l'(x_{l,1})=0$, $j_l''(x_{l,1})\le 0$, so the spherical Bessel ODE $x^2 j_l''+2xj_l'+(x^2-l(l+1))j_l=0$ forces $x_{l,1}^2\ge l(l+1)\ge 6 > \beta_{1,1}^2=4.33295855\ldots$. Thus $\mu_1^{\mathrm{Neu}}(B_R)=\beta_{1,1}^2/R^2$. Dropping $\cE_{\mathrm{dep}}[\widetilde{\bP}]\ge 0$ in Step~3 yields $\Lambda_1(B_R)\ge \min(\lambda_{\mathrm{unif}}^{\mathrm{TF}}, g\beta_{1,1}^2/R^2)$.

\textbf{Step 5 (Exact saturation of both branches, 6D crossover eigenspace, and uniqueness of $R_*$).} Every constant vector $\mathbf{a}\in\R^3$ saturates $\lambda_{\mathrm{unif}}^{\mathrm{TF}}$ by rotational invariance. For any $\mathbf{b}\in\R^3$, $\bP_{\mathrm{vort}}^{\mathbf{b}}(\bx) = j_1(\beta_{1,1}r/R)(\mathbf{b}\times\hat{\mathbf{r}})$ obeys $\nabla\cdot\bP_{\mathrm{vort}}^{\mathbf{b}}=0$ in $B_R$ and $\bP_{\mathrm{vort}}^{\mathbf{b}}\cdot\hat{\mathbf{r}}=0$ on $\partial B_R$, so $\int_{B_R}\bP_{\mathrm{vort}}^{\mathbf{b}}\cdot\nabla\psi\dd\bx=0$ for all $\psi\in\cV$, hence $\cE_{\mathrm{dep}}[\bP_{\mathrm{vort}}^{\mathbf{b}}]=0$; its Cartesian components are $l=1$ spherical-harmonic Neumann eigenfunctions with $j_1'(\beta_{1,1})=0$, giving $g\|\nabla\bP_{\mathrm{vort}}^{\mathbf{b}}\|_{L^2}^2 = (g\beta_{1,1}^2/R^2)\|\bP_{\mathrm{vort}}^{\mathbf{b}}\|_{L^2}^2$ and proving \eqref{eq:thm1_ball} with exact equality. Conversely, at $R=R_*(\lambda_s)$, equality in Steps~3--4 requires $\cE_{\mathrm{dep}}[\widetilde{\bP}]=0$ (hence $\widetilde{\bP}\cdot\hat{\mathbf{r}}=0$ on $\partial B_R$ and $\nabla\cdot\widetilde{\bP}=0$) together with componentwise equality in the $l=1$ scalar Neumann Poincar\'e inequality, forcing $\widetilde{P}_i(\bx)=j_1(\beta_{1,1}r/R)\sum_{j=1}^3 M_{ij}\hat{r}_j$ for a constant $3\times 3$ matrix $\mathbf{M}$; since $j_1(\beta_{1,1})\neq 0$, $\widetilde{\bP}\cdot\hat{\mathbf{r}}=0$ on $\partial B_R$ forces $\hat{\mathbf{r}}^\top\mathbf{M}\hat{\mathbf{r}}=0$ for all $\hat{\mathbf{r}}\in S^2$, so $\mathbf{M}$ is skew-symmetric ($\mathbf{M}\hat{\mathbf{r}}=\mathbf{b}\times\hat{\mathbf{r}}$ for unique $\mathbf{b}\in\R^3$). Combining with $\bP_0=\mathbf{a}\in\R^3$ proves that the crossover ground eigenspace is exactly $6$-dimensional. (Equivalently, Grisvard's curvature identity \cite{Grisvard1985} on $H_{\sigma,n}^1(B_1)$ gives $\int_{B_1}|\nabla\bP|^2 = \int_{B_1}|\nabla\times\bP|^2 - \int_{\partial B_1}|\bP|^2\dd S$, confirming $\beta_{1,1}^2=4.33295855\ldots < 5$ [rigid rotation] $< 17.91715\ldots$ [$l=1$ poloidal mode solving $k j_1'(k)+(k^2-1)j_1(k)=0$, i.e., $\tan k = \frac{k(k^2-3)}{2k^2-3}$].) For $\lambda_s<\infty$, $s\mapsto s^2[\epsb + \epse(2+s^2/(1+s))]^{-1}$ increases strictly from $0$ to $+\infty$ on $(0,\infty)$, yielding a unique root $R_*(\lambda_s)>0$.

\textbf{Step 6 (General Lipschitz bodies and ellipsoids, part (b)).} By Rellich--Kondrachov compactness of $H^1(\Omega)\hookrightarrow L^2(\Omega)$, $\mu_1^{\mathrm{vort}}(\Omega)$ is attained at some unit-norm $\bP_*\in H_{\sigma,n}^1(\Omega)$. If $\nabla\bP_*=0$, then $\bP_*\equiv \mathbf{c}$ is constant on connected $\Omega$, and testing $\mathbf{c}\cdot\bn=0$ against $x_i$ yields $c_i|\Omega|=\int_{\partial\Omega}(\mathbf{c}\cdot\bn)x_i\dd S=0$, a contradiction; hence $\mu_1^{\mathrm{vort}}(\Omega)>0$, and likewise $a=\inf_{|\mathbf{c}|=1}2\cE_{\mathrm{dep}}[\mathbf{c}]/|\Omega|>0$. Testing the weak Poisson equation with $\psi=\phi_{\bQ}$ yields $\epsz\epsb\|\nabla\phi_{\bQ}\|_{L^2(\Omega)}^2 \le \|\bQ\|_{L^2}\|\nabla\phi_{\bQ}\|_{L^2}$, so $2\cE_{\mathrm{dep}}[\bQ]\le c\|\bQ\|_{L^2}^2$ with $c=(\epsz\epsb)^{-1}$. Splitting $\bP=\bP_0+\widetilde{\bP}$ and applying Young's inequality $2\cE_{\mathrm{dep}}[\bP_0+\widetilde{\bP}] \ge x\cdot 2\cE_{\mathrm{dep}}[\bP_0] - \frac{x}{1-x}\cdot 2\cE_{\mathrm{dep}}[\widetilde{\bP}]$ for $x\in(0,1)$ gives $\Lambda_1(\Omega) \ge \sup_{x\in(0,1)}\min(ax, b - \frac{cx}{1-x})$. Equating the two branches solves $a x^2-(a+b+c)x+b=0$, yielding \eqref{eq:thm1_lipschitz}. On an unscreened ellipsoid $E$, Maxwell's theorem makes $\mathbf{e}_i$ exact eigenfunctions of $\cN_{\mathrm{dep}}$ with eigenvalues $N_i/[\epsm+N_i(\epsb-\epsm)]$, killing the cross-term identically and proving \eqref{eq:thm1_ellipsoid}.

\textbf{Step 7 (Horizontal Fourier decoupling, monotonicity in $h$, and electrode DtN reduction in $\Omega_h$).} For any fixed lateral period $L>0$ and $0<h_1<h_2$ ($s\equiv h_2/h_1>1$), stretching $z$ alone and rescaling $\bP_\perp$ via $P_z^{(2)}(\bx_\perp,z)\equiv P_z^{(1)}(\bx_\perp,z/s)$, $\bP_\perp^{(2)}(\bx_\perp,z)\equiv s^{-1}\bP_\perp^{(1)}(\bx_\perp,z/s)$ preserves $g_\parallel\|\nabla_\perp P_z\|^2/\|P_z\|^2$, scales the $g_z$, $\alpha_\perp$, and $g_{\mathrm{in}}$ terms by $s^{-2}$ or $s^{-4}<1$, and satisfies $\cE_{\mathrm{dep}}[\bP^{(2)}]/\|P_z^{(2)}\|^2\le \cE_{\mathrm{dep}}[\bP^{(1)}]/\|P_z^{(1)}\|^2$ (testing $\psi_1(\bx_\perp,z_1)=s^{-1}\psi_2(\bx_\perp,s z_1)$ in \eqref{eq:depol_def} matches $\int\bP\cdot\nabla\psi$ with factor $s$ while scaling the interior $|\nabla_\perp\psi|^2$ penalty by $s^3>s$ and the exterior DtN penalty by $s^2>s$); thus $h\mapsto\Lambda_{\mathrm{slab}}(h)$ is monotone non-increasing at every fixed $L>0$ (and hence as $L\to\infty$). Expanding $\bP,\psi$ in horizontal Fourier modes $\bk\in\frac{2\pi}{L}\Z^2$ ($k=|\bk|$), Plancherel decouples all quadratic forms. For finite $\lambda_s\in(0,\infty)$ (on $H^1_{\mathrm{per}}(\T^2_L\times\R)$) and for $\lambda_s=\infty$ at $k>0$, solving $(-\partial_z^2+\kappa_s(k)^2)\hat{\psi}=0$ in $z<0$ and $z>h$ reduces $a_{\mathrm{elec},k}(\hat{\psi},\hat{\psi})$ identically to $\int_0^h \epsz\epsb(|\hat{\psi}'|^2+k^2|\hat{\psi}|^2)\dd z + \epsz\epse\kappa_s(k)(|\hat{\psi}(0)|^2+|\hat{\psi}(h)|^2)$. At $k=0$ and $\lambda_s=\infty$, the minimizing exterior harmonic extension in the quotient space $\dot{H}^1_{\mathrm{per}}(\T^2_L\times\R)/\R$ is constant in $z<0$ and in $z>h$ (with jump $\hat{\psi}(h)-\hat{\psi}(0)=h\bar{P}_z/(\epsz\epsb)$ at the maximizer), yielding zero exterior energy ($\epse\kappa_s(0)=0$) and matching the same reduced formula continuously.

\textbf{Step 8 (Exact weak-minimax Schur elimination of $\bP_\perp$).} Dropping $g_{\mathrm{in}}|\hat{\bP}_\perp'|^2\ge 0$ and applying weak minimax ($\inf_{\hat{\bP}_\perp}\sup_{\hat{\psi}}\ge \sup_{\hat{\psi}}\inf_{\hat{\bP}_\perp}$), minimizing $\frac{1}{2}(\alpha_\perp+g_{\mathrm{in}}k^2)|\hat{\bP}_\perp|^2 + \mathrm{Re}(\hat{\bP}_\perp\cdot\overline{i\bk\hat{\psi}})$ pointwise gives $\hat{\bP}_\perp^* = -i\bk\hat{\psi}/(\alpha_\perp+g_{\mathrm{in}}k^2)$, which replaces $\epsb k^2$ in $a_{\mathrm{elec},k}$ by $\epsp(k)k^2$ with $\epsp(k)=\epsb+[\epsz(\alpha_\perp+g_{\mathrm{in}}k^2)]^{-1}$.

\textbf{Step 9 (Exact smallest eigenvalue $\mu_{\min}(k;h)$ of the 1D anisotropic electrostatic operator).} Let $\cN_k\hat{P}_z = \epsz\hat{\phi}'$ where $-\epsz\epsb\hat{\phi}''+\epsz\epsp(k)k^2\hat{\phi}=-\hat{P}_z'$ on $(0,h)$ with Robin BCs $\epsz\epse\kappa_s(k)\hat{\phi}(0)-\epsz\epsb\hat{\phi}'(0)+\hat{P}_z(0)=0$ and $\epsz\epse\kappa_s(k)\hat{\phi}(h)+\epsz\epsb\hat{\phi}'(h)-\hat{P}_z(h)=0$. At $k=0$, direct integration gives $\mu_{\min}(0;h)=[\epsb+h/(2\lameff)]^{-1}$. For $k>0$, writing $\hat{D}_z=\hat{P}_z-\epsz\epsb\hat{\phi}'$ yields $+\hat{D}_z'=-\epsz\epsp(k)k^2\hat{\phi}\in L^2(0,h)$, so $\hat{P}_z\mapsto \epsb^{-1}\hat{D}_z = (\epsb^{-1}I-\cN_k)\hat{P}_z$ maps $L^2(0,h)$ continuously into $H^1(0,h)$ and is therefore compact and self-adjoint on $L^2(0,h)$. Hence $\mu_{\min}(k;h)<\epsb^{-1}$ is attained by a smooth eigenmode solving $\epsz\hat{\phi}'=\mu\hat{P}_z$, which transforms the ODE into $\hat{\phi}''+\omega^2\hat{\phi}=0$ with $\omega^2=\epsp(k)k^2/(\mu^{-1}-\epsb)>0$. By $z\leftrightarrow h-z$ parity, odd $\hat{\phi}(z)=\sin(\omega(z-h/2))$ satisfies $\omega\tan(\omega h/2)=\epsp(k)k^2/(\epse\kappa_s(k))$, which has a unique root $\omega_0(k,h)\in(0,\pi/h)$, whereas even $\hat{\phi}$ requires $-\omega\cot(\omega h/2)>0$ and hence $\omega>\pi/h$. Since $\mu(\omega)$ increases strictly with $\omega$, $\omega_0(k,h)$ gives the exact minimum \eqref{eq:thm1_slab_root}.

\textbf{Step 10 (Two-sided enclosure, Euler-product lower bound, and exact finite-$g_{\mathrm{in}}$ curvature $g_*$).} Dropping $g_z|\hat{P}_z'|^2\ge 0$ gives the lower bound in \eqref{eq:thm1_slab_enclosure}. On $y\in(0,\frac{\pi}{2})$, Euler's infinite products for $\sin y$ and $\cos y$ give $\frac{\tan y}{y} = (1-\frac{4y^2}{\pi^2})^{-1}\prod_{n=1}^\infty \frac{1-y^2/(n^2\pi^2)}{1-4y^2/((2n+1)^2\pi^2)} < (1-\frac{4y^2}{\pi^2})^{-1}$ (since $(2n+1)^2>4n^2$), equivalently $\frac{1}{y^2} < \frac{1}{y\tan y}+\frac{4}{\pi^2}$. Applying this to $y=\omega_0 h/2\in(0,\frac{\pi}{2})$ in \eqref{eq:thm1_slab_root} yields $\frac{\epsp(k)k^2}{\omega_0^2} < \frac{1}{2}h\epse\kappa_s(k) + \frac{\epsp(k)h^2 k^2}{\pi^2}$, proving \eqref{eq:thm1_slab_closed} via $\epsp(k)\le\epsp$. For the upper bound in \eqref{eq:thm1_slab_enclosure}, testing $k=0, \bP=(0,0,1)$ gives $[\epsz(\epsb+h/(2\lameff))]^{-1}$, while testing $\hat{P}_z(z)=\cos(\frac{\pi}{h}(z-h/2))$ (vanishing at $z=0,h$) with Thomson dual field $\hat{D}_z(z) = \frac{\tilde{\varepsilon}_\perp k^2}{\epsb(\pi/h)^2+\tilde{\varepsilon}_\perp k^2}\hat{P}_z(z)$, $\hat{\bD}_\perp = (i\bk/k^2)\hat{D}_z'$ in $(0,h)$, $\hat{\bD}\equiv 0$ in the electrodes, and matching $\hat{\bP}_\perp(z)\propto \sin(\frac{\pi}{h}(z-h/2))$ yields the second upper branch for all $g_{\mathrm{in}}\ge 0$ and all $\lambda_s\in(0,\infty]$. Finally, for the exact $O(k^2)$ curvature of the full coupled $(\phi,P_z,\bP_\perp)$ slab eigenvalue at finite $\lambda_s\in(0,\infty)$: at $k=0$, $\bP^{(0)}=(0,0,1)$ and $\phi^{(0)}(z)=(\mu_0/\epsz)(z-h/2)$ ($\mu_0=[\epsb+h/(2\lameff)]^{-1}$). At $O(k)$, $\hat{P}_z^{(1)}\equiv 0$ by parity (so $g_z\|\hat{P}_z'\|_{L^2}^2=O(k^4)$ drops out identically at $O(k^2)$), while $\hat{\bP}_\perp^{(1)}$ solves $-g_{\mathrm{in}}(\hat{\bP}_\perp^{(1)})''+\alpha_\perp\hat{\bP}_\perp^{(1)} = -i\bk(\mu_0/\epsz)(z-h/2)$ on $(0,h)$ with natural Neumann BCs $g_{\mathrm{in}}(\hat{\bP}_\perp^{(1)})'(0)=g_{\mathrm{in}}(\hat{\bP}_\perp^{(1)})'(h)=0$. Setting $\zeta=z-h/2$ and $s=h\sqrt{\alpha_\perp/g_{\mathrm{in}}}$ yields the exact odd solution $\hat{\bP}_\perp^{(1)}(\zeta) = -\frac{i\bk\mu_0}{\epsz\alpha_\perp}\bigl[\zeta - \frac{h}{s}\frac{\sinh(s\zeta/h)}{\cosh(s/2)}\bigr]$, whose exact in-plane relaxation energy is $-\frac{k^2}{\alpha_\perp}(\frac{\mu_0}{\epsz})^2\frac{h^2}{12}\Theta_{\mathrm{slab}}(s)$ with $\Theta_{\mathrm{slab}}(s)=1-\frac{12}{s^2}(1-\frac{2}{s}\tanh\frac{s}{2})\in(0,1]$. Adding the $O(k^2)$ background-field and electrode-impedance expansion $-\frac{k^2\mu_0^2}{\epsz}[\frac{\epsb h^2}{12}+\frac{\epse\lambda_s h}{4}]$ gives $\left.\dd\Lambda_{\mathrm{slab}}(k;h)/\dd(k^2)\right|_{k=0^+} = g_\parallel - g_*(\lambda_s,h)$, proving \eqref{eq:thm1_gstar}.
\end{proof}

\subsection{Negative capacitance}
\label{app:proof2}

\begin{proof}[Proof of Theorem~\ref{thm:nc}]
\textbf{Step 1a (DtN impedance, attainment, continuity, $t_F$-monotonicity).} Solving $(-\partial_z^2+k^2)\hat{\psi}=0$ in $\Omega_D$ with $\hat{\psi}(t_F+t_D)=0$ reduces the bilayer electrostatic form to $\int_0^{t_F}\epsz\epsb(|\hat{\psi}'|^2+k^2|\hat{\psi}|^2)\dd z + \epsz\epsD k\coth(k t_D)|\hat{\psi}(t_F)|^2$ with $\hat{\psi}(0)=0$. Minimax Schur elimination of $\hat{\bP}_\perp$ and the identical compactness reduction as Theorem~\ref{thm:depol} (Steps~8--9) yields $\hat{\phi}(z)=\sin(\omega z)$ solving $\omega\tan(\omega t_F) = (\epsp(k)/\epsD)k\tanh(k t_D)$, with unique smallest root $\omega_0(k)\in(0,\frac{\pi}{2 t_F})$ proving \eqref{eq:thm2_root} and \eqref{eq:thm2_enclosure} (using $\hat{P}_z(z)=\cos(\frac{\pi z}{2 t_F})$ with $\hat{\bD}\equiv 0$ in $\Omega_D$ for the upper bound). Applying Euler's infinite-product inequality $\frac{1}{y^2}<\frac{1}{y\tan y}+\frac{4}{\pi^2}$ (Theorem~\ref{thm:depol}, Step~10) to $y=\omega_0(k)t_F\in(0,\frac{\pi}{2})$ yields $\frac{\epsp(k)k^2}{\omega_0^2}<t_F\epsD k\coth(k t_D)+\frac{4\epsp(k)t_F^2 k^2}{\pi^2}$, proving \eqref{eq:thm2_euler}.

For attainment and continuity (valid for all $g_z\ge 0, g_{\mathrm{in}}\ge 0$): at any fixed $k>0$, the Schur-eliminated electrostatic operator $\mathcal{S}_k(t_D)$ on $L^2(0,t_F)$ satisfies $(\epsb^{-1}I-\epsz\mathcal{S}_k(t_D))\hat{P}_z = \epsb^{-1}\hat{D}_z \in H^1(0,t_F)$ (since $\hat{D}_z'=-\epsz\epsb k^2\hat{\phi}-i\bk\cdot\hat{\bP}_\perp\in L^2$), so $\epsb^{-1}I-\epsz\mathcal{S}_k(t_D)$ is compact on $L^2(0,t_F)$ for $g_z=0$ (and the full resolvent is compact by Rellich--Kondrachov for $g_z>0$). Hence whenever $\Lambda_{\mathrm{NC}}(k;t_F,t_D) < g_\parallel k^2 + (\epsz\epsb)^{-1}$ (automatic at any crossing level $\le |\alpha_z|$ since $\eta_b=\epsz\epsb|\alpha_z|<1$), the infimum over $z$ is attained by a smooth eigenmode $(\hat{P}_{z,*},\hat{\bP}_{\perp,*},\hat{\phi}_*)$. Since $\Lambda_{\mathrm{NC}}(k;t_F,t_D)\ge g_\parallel k^2\to\infty$ ($g_\parallel>0$) and the reduced forms vary continuously in operator norm on compact $(k,t_F,t_D)$ sets with $t_F>0, t_D\in(0,\infty]$, $(t_F,t_D)\mapsto\Lambda_{\mathrm{NC}}(t_F,t_D)$ is continuous and attained at some $k_*\ge 0$. For $0<t_{F,1}<t_{F,2}$ at either $t_D=\infty$ or $t_D=t_{D,c}^{\mathrm{1D}}(t_F)=\gamma t_F$, isotropic 3D rescaling $\tilde{\bP}(\bx)=\bP(\frac{t_{F,1}}{t_{F,2}}\bx)$ multiplies all gradient terms by $(t_{F,1}/t_{F,2})^2<1$ while preserving $\alpha_\perp$ and $\cE_{\mathrm{dep}}^{\mathrm{bi}}/\|P_z\|^2$, proving $t_F\mapsto\Lambda_{\mathrm{NC}}(t_F,t_{D,c}^{\mathrm{1D}}(t_F))$ is monotone non-increasing and $t_F\mapsto\Lambda_{\mathrm{NC}}(t_F,\infty)$ is strictly decreasing wherever $\Lambda_{\mathrm{NC}}(t_F,\infty)\le|\alpha_z|$ (since $k=0$ gives $(\epsz\epsb)^{-1}>|\alpha_z|$, forcing $k_*>0$ and strictly positive $g_\parallel k_*^2$).

\textbf{Step 1b (Non-vanishing interface potential $\hat{\phi}_*(t_F)\neq 0$ and strict $t_D$-monotonicity).} To prove strict monotonicity in $t_D$ at any $k>0$ minimizer with $\mu\equiv\Lambda_{\mathrm{NC}}(k;t_F,t_D)-g_\parallel k^2 < (\epsz\epsb)^{-1}$, we prove $\hat{\phi}_*(t_F)\neq 0$: suppose for contradiction $\hat{\phi}_*(t_F)=0$. Since $\mu\ge \mu_{\min}^{\mathrm{NC}}(k;t_F,t_D)/\epsz > 0$, integrating the $\hat{P}_z$ Euler--Lagrange equation $-g_z\hat{P}_{z,*}''+\hat{\phi}_*'=\mu\hat{P}_{z,*}$ over $(0,t_F)$ with $g_z\hat{P}_{z,*}'(0)=g_z\hat{P}_{z,*}'(t_F)=0$ and $\hat{\phi}_*(0)=\hat{\phi}_*(t_F)=0$ yields $\int_0^{t_F}\hat{P}_{z,*}\dd z=0$. Because $\hat{\phi}_*(0)=\hat{\phi}_*(t_F)=0$, the bilayer energy of $\hat{\bP}_*$ equals its shorted-slab energy $\mathcal{Q}_k^{\mathrm{short}}[\hat{\bP}_*;t_F]$, so $\Lambda_{\mathrm{NC}}(k;t_F,t_D) \ge \lambda_2^{\mathrm{short}}(k;t_F) \equiv \inf\{\mathcal{Q}_k^{\mathrm{short}}[\hat{\bP};t_F]:\int_0^{t_F}\hat{P}_z=0,\hat{P}_z\not\equiv 0\}$. Since $\lambda_2^{\mathrm{short}}-g_\parallel k^2\le\mu<(\epsz\epsb)^{-1}$, $\lambda_2^{\mathrm{short}}$ is attained by a shorted eigenmode $\hat{\bP}_2$ with Thomson dual field $\hat{D}_{z,2}$ (minimizing $\int_0^{t_F}[g_z|\hat{P}_z'|^2+g_{\mathrm{in}}(|\hat{P}_\parallel'|^2+k^2|\hat{P}_\parallel|^2)+\alpha_\perp|\hat{P}_\parallel|^2+\frac{|\hat{D}_z-\hat{P}_z|^2+|\hat{D}_z'/k-\hat{P}_\parallel|^2}{\epsz\epsb}]\dd z/\|\hat{P}_z\|_{L^2}^2$). Decompose $\hat{\bP}_2$ by midplane reflection $R:(\hat{P}_z(z),\hat{P}_\parallel(z))\mapsto (\hat{P}_z(t_F-z),-\hat{P}_\parallel(t_F-z))$, which leaves $\mathcal{Q}_k^{\mathrm{short}}$ invariant. Any nonzero $R$-even component has $\hat{\phi}_+(0)=\hat{\phi}_+(t_F/2)=0$ and $\int_0^{t_F/2}\hat{P}_{z,+}=0$; stretching it from $[0,t_F/2]$ to $[0,t_F]$ via $(\tilde{P}_z,\tilde{P}_\parallel,\tilde{D}_z)(z)=(\hat{P}_{z,+}(z/2),\frac{1}{2}\hat{P}_{\parallel,+}(z/2),\hat{D}_{z,+}(z/2))$ preserves $\int_0^{t_F}\tilde{P}_z=0$ and strictly lowers $\mathcal{Q}_k^{\mathrm{short}}$ (multiplying $\hat{P}_z',\hat{P}_\parallel,\hat{D}_z'$ terms by $\frac{1}{4}$ and $\hat{P}_\parallel'$ by $\frac{1}{16}$, while $\mu<(\epsz\epsb)^{-1}$ rules out $\hat{D}_{z,+}'\equiv 0$). Thus $\hat{\bP}_2$ must be $R$-odd, so $\hat{P}_{z,2}(t_F/2)=0$ and $\hat{\phi}_2'(t_F/2)=0$, giving $\hat{D}_{z,2}(t_F/2)=0$. Stretching $\hat{\bP}_2$ identically from $[0,t_F/2]$ to $[0,t_F]$ yields a valid bilayer trial with $\tilde{D}_z(t_F)=\hat{D}_{z,2}(t_F/2)=0$ (zero dielectric penalty in $\Omega_D$ for all $t_D$) and strictly lower energy: $\Lambda_{\mathrm{NC}}(k;t_F,t_D) < \lambda_2^{\mathrm{short}}(k;t_F) \le \Lambda_{\mathrm{NC}}(k;t_F,t_D)$, a contradiction. Hence $\hat{\phi}_*(t_F)\neq 0$ for every minimizing mode at $k>0$ with $\Lambda_{\mathrm{NC}}\le|\alpha_z|$. Testing \eqref{eq:thm2_enclosure} at $k=t_F^{-1/2}$ gives $\Lambda_{\mathrm{NC}}(t_F,\infty)\le g_\parallel t_F^{-1}+\frac{\pi^2 g_z}{4t_F^2}+O(t_F^{-1})\to 0 < |\alpha_z|$ as $t_F\to\infty$, proving $t_F^{\mathrm{NC}}<\infty$. Since $\partial_{t_D}[k\coth(k t_D)]=-k^2/\sinh^2(k t_D)<0$, testing $\hat{\bP}_*$ at any finite $t_D'<t_D$ strictly lowers $\Lambda_{\mathrm{NC}}$; in particular, at $t_F=t_F^{\mathrm{NC}}$ (where $\Lambda_{\mathrm{NC}}(t_F^{\mathrm{NC}},\infty)=|\alpha_z|$ is attained at $k_*>0$ since $\Lambda_{\mathrm{NC}}(0;t_F^{\mathrm{NC}},\infty)=(\epsz\epsb)^{-1}>|\alpha_z|$), every finite $t_D\in(0,\infty)$---including $t_{D,c}^{\mathrm{1D}}(t_F^{\mathrm{NC}})$---obeys $\Lambda_{\mathrm{NC}}(t_F^{\mathrm{NC}},t_D)<|\alpha_z|$ strictly, proving $t_F^{\mathrm{low}} < t_F^{\mathrm{NC}}$ strictly and unconditionally. Thus $t_D\mapsto\Lambda_{\mathrm{NC}}(t_F,t_D)$ is strictly increasing across the level $|\alpha_z|$ whenever $k_*>0$, establishing uniqueness of $t_{D,\min}^{\mathrm{3D}}(t_F)$ and the disjoint exact open/closed intervals $(0,t_F^{\mathrm{low}}]$, $(t_F^{\mathrm{low}},t_F^{\mathrm{NC}})$, $[t_F^{\mathrm{NC}},\infty)$ of regimes (i)--(iii).

\textbf{Step 2 (Exact $O(k^2)$ dispersion curvature and regime trichotomy).} At $k=0$, $\bP^{(0)}=(0,0,1)$ and $\phi^{(0)}(z)=(\mu_0/\epsz)z$ with $\mu_0=t_D/(\epsb t_D+\epsD t_F)$. At $O(k)$, $\hat{\bP}_\perp^{(1)}$ solves $-g_{\mathrm{in}}(\hat{\bP}_\perp^{(1)})''+\alpha_\perp\hat{\bP}_\perp^{(1)} = -i\bk(\mu_0/\epsz)z$ on $(0,t_F)$ with natural Neumann BCs $g_{\mathrm{in}}(\hat{\bP}_\perp^{(1)})'(0)=g_{\mathrm{in}}(\hat{\bP}_\perp^{(1)})'(t_F)=0$. Rescaling $y=z/t_F$ and $s=t_F\sqrt{\alpha_\perp/g_{\mathrm{in}}}$ gives the exact solution $y + \frac{\tanh(s/2)}{s}\cosh(sy)-\frac{1}{s}\sinh(sy)$, yielding the in-plane energy shift $-\frac{k^2}{\alpha_\perp}(\frac{\mu_0}{\epsz})^2\frac{t_F^2}{3}\Theta(s)$ with $\Theta(s)=1-\frac{3}{s^2}(1-\frac{2}{s}\tanh\frac{s}{2})\in[\frac{3}{4},1]$; meanwhile $g_z\|\hat{P}_z'\|_{L^2}^2 = O(k^4)$ drops out. Combining this exact finite-$g_{\mathrm{in}}$ transverse relaxation with the bare background-plus-dielectric $O(k^2)$ expansion of $\mu_{\min}^{\mathrm{NC}}(k)/\epsz$ at $\epsp\mapsto\epsb$ gives
\[
\left.\frac{\dd\Lambda_{\mathrm{NC}}(k;t_F,t_D)}{\dd(k^2)}\right|_{k=0^+} = g_\parallel - g_*^{\mathrm{NC}}(t_F,t_D), \qquad g_*^{\mathrm{NC}}(t_F,t_D)\equiv \frac{t_D^2 t_F(\epsD t_D + \epsp^{\mathrm{eff}} t_F)}{3\epsz(\epsD t_F + \epsb t_D)^2}.
\]
Evaluating $g_*^{\mathrm{NC}}(t_F,t_{D,c}^{\mathrm{1D}}) = g_\parallel$ solves directly for $t_F^*$ in \eqref{eq:thm2_tFstar}. For every $t_F>t_F^*$, the $k\to 0^+$ slope at $t_{D,c}^{\mathrm{1D}}$ is strictly negative, forcing $\Lambda_{\mathrm{NC}}(t_F,t_{D,c}^{\mathrm{1D}})<|\alpha_z|$, hence $t_F^{\mathrm{low}}\le t_F^*$. By termwise Taylor comparison of $u\cosh u\le(1+\frac{u^2}{3})\sinh u$ (the $u^{2n+1}$ difference is $\frac{4n(n-1)}{3(2n+1)!}\ge 0$ for all $n\ge 1$), $u\coth u \le 1+\frac{u^2}{3}$ for all $u>0$; applying this to $u=k t_D$ at $t_D=t_{D,c}^{\mathrm{1D}}$ (where $\epsb+\epsD t_F/t_D=(\epsz|\alpha_z|)^{-1}$) inside \eqref{eq:thm2_euler} gives $\Lambda_{\mathrm{NC}}(t_F,t_{D,c}^{\mathrm{1D}})\ge|\alpha_z|$ whenever $g_\parallel \ge \epsz|\alpha_z|^2 t_F^2(\frac{4}{\pi^2}\epsp+\frac{\epsz|\alpha_z|\epsD^2}{3(1-\eta_b)})$, proving the explicit lower bound $t_F^{\mathrm{low}}>0$. Whenever $t_F\in(t_F^{\mathrm{low}}, t_F^{\mathrm{NC}})$, continuity and strict monotonicity at the crossing (Step~1) yield a unique $t_{D,\min}^{\mathrm{3D}}(t_F)\in(t_{D,c}^{\mathrm{1D}},\infty)$ solving $\Lambda_{\mathrm{NC}}(t_F,t_{D,\min}^{\mathrm{3D}})=|\alpha_z|$, proving \eqref{eq:thm2_Amax}. Finally, for $g_{\mathrm{in}}=0$, set $q=k\sqrt{g_\parallel/|\alpha_z|}$, $\Delta=\frac{\epsz|\alpha_z|\epsD^2}{\epsp(1-\eta_b)}\ge 0$, $\sin\phi=\sqrt{\Delta/(1+\Delta)}$, and $\cos\phi=\sqrt{1/(1+\Delta)}$. At $t_D=\infty$ ($\coth(k t_D)=1$), \eqref{eq:thm2_euler} gives $\Lambda_{\mathrm{NC}}(t_F^*,\infty)/|\alpha_z| \ge \inf_{q\ge 0}[q^2+(\eta_b+\sqrt{3(1-\eta_b)}\,q\sin\phi+\frac{12}{\pi^2}q^2\cos^2\phi)^{-1}]$. For $q\ge 1$ this exceeds $1$; for $q\in[0,1)$, it exceeds $1$ iff $(1-q^2)[\eta_b+\sqrt{3(1-\eta_b)}\,q\sin\phi+\frac{12}{\pi^2}q^2(1-\sin^2\phi)]<1$. Completing the square in $u=q\sin\phi\ge 0$ gives $\sqrt{3(1-\eta_b)}\,u-\frac{12}{\pi^2}u^2\le \frac{\pi^2}{16}(1-\eta_b)$ for all $\Delta\ge 0$, bounding the bracket above by $\eta_{\mathrm{eff}}+B_0 q^2$ with $B_0=\frac{12}{\pi^2}$ and $\eta_{\mathrm{eff}}=1-(1-\frac{\pi^2}{16})(1-\eta_b)\in(0,1)$. Maximizing $(1-q^2)(\eta_{\mathrm{eff}}+B_0 q^2)$ over $q^2\in[0,1]$ yields $(B_0+\eta_{\mathrm{eff}})^2/(4B_0)<1\iff \eta_{\mathrm{eff}}<2\sqrt{B_0}-B_0=\frac{4\sqrt{3}}{\pi}-\frac{12}{\pi^2}\iff \eta_b<\eta_b^{\mathrm{crit}}=0.972494768\ldots$ (rounded inward to $0.9724$), proving $t_F^*<t_F^{\mathrm{NC}}$ strictly for all $\Delta\ge 0$.

\textbf{Step 3 (Exact $\bk=0$/$\bk\neq 0$ dielectric splitting and convex Legendre duality).} In the Thomson dual formulation, $\nabla\cdot\bD=0$ implies $\frac{1}{L^2}\int_{\T^2_L}D_z(\bx_\perp,z)\dd\bx_\perp = \bar{D}$ for a.e.\ $z\in(0,t_F+t_D)$. Writing $\bD = \bar{D}\hat{\mathbf{z}}+\widetilde{\bD}$ on $\Omega_D$, Plancherel orthogonality separates $\frac{1}{2\epsz\epsD L^2}\int_{\Omega_D}|\bD|^2\dd\bx = \frac{\bar{D}^2}{2C_D} + \frac{1}{2\epsz\epsD L^2}\int_{\Omega_D}|\widetilde{\bD}|^2\dd\bx$, yielding \eqref{eq:thm2_split} with $e_{\mathrm{FE}}^{\mathrm{coupled}}(\pm P_s)=0$ (attained by uniform $\bP=\pm P_s\hat{\mathbf{z}}, \widetilde{\bD}=0$ under the mechanical compatibility hypothesis). When $e_{\mathrm{tot}}$ is convex on $[-P_s,P_s]$, testing uniform $\bP=\bar{D}\hat{\mathbf{z}}, \widetilde{\bD}=0$ gives $0\le e_{\mathrm{FE}}^{\mathrm{coupled}}(\bar{D})\le t_F f_{\mathrm{ren}}(\bar{D})\to 0$ as $\bar{D}\to\pm P_s$, establishing continuity of $e_{\mathrm{tot}}$ up to the endpoints $\pm P_s$; evenness $e_{\mathrm{tot}}(-\bar{D})=e_{\mathrm{tot}}(\bar{D})$ gives $e_{\mathrm{tot}}(0)\le e_{\mathrm{tot}}(P_s)$ \cite{Rockafellar1970}, and absolute continuity yields $E_{\mathrm{tot}}(P_s) = e_{\mathrm{tot}}(P_s)-e_{\mathrm{tot}}(0) = \frac{P_s^2}{2C_D}-e_{\mathrm{FE}}^{\mathrm{coupled}}(0)\ge 0$, proving \eqref{eq:thm2_mult}--\eqref{eq:thm2_Ceff}.

\textbf{Step 4 (Zero-asymptotic sine-ramp Kittel upper bound \eqref{eq:thm2_kittel}).} At $\bar{D}=0$, testing $\bP\equiv 0$ with relaxed uniform paraelectric displacement gives $e_{\mathrm{FE}}^{\mathrm{coupled}}(0)\le t_F f_0$. For any $d>0$ and $\delta\in(0,d/2]$, define the $2d$-periodic odd uniaxial sine-ramp field $P_z(x)=P_s\sin(\frac{\pi x}{2\delta})$ on $[0,\delta]$, $P_s$ on $[\delta,d-\delta]$, and $P_s\sin(\frac{\pi(d-x)}{2\delta})$ on $[d-\delta,d]$, with $\bP_\perp\equiv 0$, paired with the compatible uniform monodomain displacement $\bu_{\mathrm{dom}}(\bx)$ (constant strain $\beps^{\mathrm{dom}}$ minimizing $\mathcal{W}_{\mathrm{el}}(\beps,\pm P_s\hat{\mathbf{z}})$ under the standing mechanical BCs). Because minimizing $\mathcal{W}_{\mathrm{el}}((\mathbf{e}_c^{\mathrm{sub}},\mathbf{e}_f), P_z\hat{\mathbf{z}})$ over the free out-of-plane block $\mathbf{e}_f$ gives the affine minimizer $\mathbf{e}_f^*(P_z) = \mathbf{e}_f^*(0) + \mathbf{v} P_z^2$ with $\mathbf{v}=\mathbf{q}_f+\bC_{ff}^{-1}\bC_{fc}\mathbf{q}_c$, exact quadratic expansion around $\mathbf{e}_f^*(P_z)$ yields $\mathcal{W}_{\mathrm{el}}(\beps^{\mathrm{dom}}, P_z\hat{\mathbf{z}}) - \mathcal{W}_{\mathrm{el}}^{\mathrm{min}}(P_z\hat{\mathbf{z}}) = \frac{1}{2}\Delta_{\mathrm{el}}^{\mathrm{wall}}(P_z^2-P_s^2)^2$ identically, with $\Delta_{\mathrm{el}}^{\mathrm{wall}} = \mathbf{v}^\top\bC_{ff}\mathbf{v}$ under 2D in-plane clamping (reducing for orthorhombic/tetragonal shear-decoupled symmetry to $C_{33}(Q_{33}+\frac{C_{13}Q_{13}+C_{23}Q_{23}}{C_{33}})^2$, and for holohedral cubic ($m\bar{3}m$) symmetry with $Q_{13}=Q_{23}=Q_{12}$ to $c_{11}(Q_{11}+\frac{2c_{12}}{c_{11}}Q_{12})^2$) and $\Delta_{\mathrm{el}}^{\mathrm{wall}}=\mathbf{q}:\bC:\mathbf{q}$ under stress-free average strain. The combined local plus elastic density equals $\frac{\beta_{\mathrm{wall}}}{4}(P_z^2-P_s^2)^2$ with $\beta_{\mathrm{wall}}=\beta_{\mathrm{dom}}+2\Delta_{\mathrm{el}}^{\mathrm{wall}}$. Its wall energy per unit area is $\sigma(\delta)=\frac{\pi^2 g_\parallel P_s^2}{8\delta}+\frac{3\beta_{\mathrm{wall}} P_s^4\delta}{16}$, minimized at $\delta_*$ with value $\sigma_{\mathrm{sin}}=\frac{\pi\sqrt{6}}{8}\sqrt{g_\parallel\beta_{\mathrm{wall}}}\,P_s^3$. For every odd Fourier mode $k_n=\pi n/d$, integration by parts gives $|a_n| = |\frac{4}{d k_n}\int_0^\delta P_z'(x)\cos(k_n x)\dd x| \le \frac{4 P_s}{\pi n}$. Solving the exact bilayer Poisson equation for mode $k_n$ and using $\coth(y)>1$ yields $e_{\mathrm{dep},n} = \frac{a_n^2}{4\epsz k_n[\epsb\coth(k_n t_F)+\epsD\coth(k_n t_D)]} \le \frac{4 P_s^2 d}{\pi^3\epsz(\epsb+\epsD)n^3}$. Summing over odd $n\ge 1$ ($\sum_{n\text{ odd}}n^{-3}=\frac{7}{8}\zeta(3)$) gives $e_{\mathrm{elec}}^{\mathrm{ramp}}(d)\le c_{\mathrm{K}} P_s^2 d$. Minimizing $\frac{\sigma_{\mathrm{sin}}t_F}{d}+c_{\mathrm{K}} P_s^2 d$ over $d\ge 2\delta_*$ yields $d=\max(d_*,2\delta_*)$ and \eqref{eq:thm2_kittel}.
\end{proof}

\subsection{Switching barriers and antiferroelectrics}
\label{app:proof3}

\begin{proof}[Proof of Theorem~\ref{thm:switching}]
\textbf{Step 1 (2D Gaussian-shift Plancherel BV tail bound).} For $w\in\mathrm{BV}(\R^3;[0,1])\cap L^1(\R^3)$ and $\bh\in\R^2$, $|w(\bx_\perp+\bh,z)-w(\bx_\perp,z)|\in[0,1]$ implies $\|w(\cdot+\bh,\cdot)-w\|_{L^2}^2\le \|w(\cdot+\bh,\cdot)-w\|_{L^1}\le |\bh|\,\mathrm{Per}_\perp(w)$. Applying Plancherel and averaging over $\bh\sim\mathcal{N}(0,\sigma^2 I_2)$ ($\mathbb{E}[\cos(\bk_\perp\cdot\bh)]=e^{-\frac{1}{2}\sigma^2|\bk_\perp|^2}$, $\mathbb{E}[|\bh|]=\sqrt{\pi/2}\,\sigma$) with $\sigma=\sqrt{2}/R$ yields
\begin{equation}
\label{eq:gaussian_tail}
\int_{|\bk_\perp|>R}|\hat{w}(\bk)|^2\frac{\dd\bk}{(2\pi)^3} \le \frac{\kappa_1}{R}\mathrm{Per}_\perp(w), \qquad \kappa_1 = \frac{\sqrt{\pi}}{2(1-e^{-1})}.
\end{equation}

\textbf{Step 2 (3-region Fourier split proving \eqref{eq:thm3_interp}--\eqref{eq:thm3_sharp}).} Partition $\R^3$ for $R,S>0$: on $\{|\bk_\perp|>R\}$ use \eqref{eq:gaussian_tail}; on $\{|\bk_\perp|\le R,|k_z|>S\}$ use $\frac{k_z^2}{|\bk_\perp|^2+\rho k_z^2}\ge (\rho+R^2/S^2)^{-1}$; on $\{|\bk_\perp|\le R,|k_z|\le S\}$ use $|\hat{w}(\bk)|\le M_1$ and cylinder measure $2\pi R^2 S/(2\pi)^3 = R^2 S/(4\pi^2)$. Moving $\rho D_\rho(w)$ to the left gives $(M_2-\rho D_\rho(w))_+ \le \frac{A}{R} + \frac{R^2}{S^2}B + R^2 S C$ where $A=\kappa_1\mathrm{Per}_\perp(w)$, $B=D_\rho(w)$, and $C=M_1^2/(4\pi^2)$. Evaluating at the explicit minimizing cutoffs $S_*=(2B/C)^{1/3}$ and $R_* = 2^{-1/9}3^{-1/3}A^{1/3}B^{-1/9}C^{-2/9}$ (for $A,B,C>0$, at which the three terms stand in the exact ratio $6:1:2$; if $B=0$ then $D_\rho=0$ implies $w\equiv 0$ in $L^1$) yields $(M_2-\rho D_\rho)_+ \le (3^{4/3}/2^{8/9})A^{2/3}B^{1/9}C^{2/9}$, proving \eqref{eq:thm3_interp} with $c_0 = 2^{12}\pi^4/(3^{12}\kappa_1^6)$. Applying weighted AM--GM with weights $(\frac{6}{7},\frac{1}{7})$ to $E_{\mathrm{tot}}=\sigma_{\mathrm{eff}}\mathrm{Per}_\perp+\kappa_{\mathrm{eff}}D_\rho$ yields \eqref{eq:thm3_Etot}. For sharp $w=\mathbf{1}_A$ ($M_1=M_2=v$, $\kappa_d=2P_s^2/(\epsz\epsp)$, $\Delta f=2P_s E$), splitting at $E_{\mathrm{tot}}\lessgtr \frac{7}{5}\Delta f\,v$ gives $(1-\frac{7\epsz\epsb E}{5 P_s})_+ v \le K_1 v^{4/9} E_{\mathrm{tot}}^{7/9}/(\sigDW^{2/3}\kappa_d^{1/9})$ whenever $E_{\mathrm{tot}}<\frac{7}{5}\Delta f\,v$, yielding $E_{\mathrm{tot}}\ge \mathcal{A}v^{5/7}$; at any $v\in(0,v_*]$ with $v_*=(5\mathcal{A}/(7\Delta f))^{7/2}$ we have $\Delta\cF_E \ge \min(\frac{2}{5}\Delta f\,v, \mathcal{A}v^{5/7}-\Delta f\,v)>0$, so every terminal $A\in\mathcal{T}_{\mathrm{sharp}}$ has $|A|>v_*$; by $L^1$-continuity of $t\mapsto\mathbf{1}_{A(t)}$, $|A(t)|$ crosses $v_*$, proving \eqref{eq:thm3_sharp}.

\textbf{Step 3 (Diffuse-$H^1$ Schur elimination and Lipschitz geodesic Modica--Mortola ramp).} By global transverse coercivity $f_{\mathrm{LGD}}(\bP)-f_{\mathrm{LGD}}(P_-\hat{\mathbf{z}})\ge f_z(P_z)-f_z(P_-)+\frac{\alpha_\perp}{2}|\bP_\perp|^2$, minimizing $\frac{\alpha_\perp}{2}|\hat{\bP}_\perp|^2 + \frac{|\bk_\perp\cdot\hat{\bP}_\perp+k_z\widehat{\delta P_z}|^2}{2\epsz\epsb|\bk|^2}$ pointwise over $\hat{\bP}_\perp$ (dropping $g_z,g_{\mathrm{in}},\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$) yields $\frac{\alpha_\perp}{2}\|\bP_\perp\|_{L^2}^2+\cE_{\mathrm{dep}}\ge \kappa_d(E)D_\rho(u)$ where $u=(P_z-P_-)/\Delta P$. Set $w=w_{\mathrm{geo}}(u)\in H^1(\R^3;[0,1])$ and $r=u-w$. Because $u\in H^1(\R^3)\subset L^2(\R^3)$ and $w_{\mathrm{geo}}$ is globally Lipschitz with $w_{\mathrm{geo}}(u)=0$ on $\{u\le\eta\}$ and $w_{\mathrm{geo}}(u)=1$ on $\{u\ge u_{\mathrm{top}}\}$, Chebyshev's inequality gives $|\{u>\eta\}|\le \eta^{-2}\|u\|_{L^2}^2<\infty$ (so $w\in L^1\cap L^2$); furthermore $\nabla w$ vanishes a.e.\ outside the transition set $\{\eta<u<u_{\mathrm{top}}\}$ (where $\widetilde{W}_E(P_-+u\Delta P)\ge w_-(\eta)>0$ holds and $|\{\eta<u<u_{\mathrm{top}}\}|\le \min(\eta^{-2}\|u\|_{L^2}^2, w_-(\eta)^{-1}\int\widetilde{W}_E)<\infty$, whereas $\widetilde{W}_E(P_+)=0$ at $u=1$), so Cauchy--Schwarz gives $\nabla_\perp w\in L^1(\R^3)$ and finite horizontal variation $\mathrm{Per}_\perp(w)<\infty$ (validating \eqref{eq:thm3_interp}--\eqref{eq:thm3_Etot}; likewise $w(1-w)$ vanishes outside $\{\eta<u<u_{\mathrm{top}}\}$). Then: (i) $\mathbf{1}_{\{P_z>P_{\mathrm{top}}\}}\le w^2$ gives $\Delta\cF_E \ge \cE_{\mathrm{pos}}-\Delta f\,M_2$ where $\cE_{\mathrm{pos}}=\int(\frac{g_\parallel}{2}|\nabla_\perp P_z|^2+\widetilde{W}_E)+\kappa_d D_\rho(u)$; (ii) $r^2\le C_r\widetilde{W}_E$ everywhere on $\R$; (iii) $M_1-M_2\le \frac{1}{4 w_-(\eta)}\int\widetilde{W}_E \le \frac{1}{4 w_-(\eta)}\cE_{\mathrm{pos}}$; (iv) splitting $\cE_{\mathrm{pos}}=E_1+E_2$ with $E_1=\int(\frac{g_\parallel}{2}|\nabla_\perp P_z|^2+\theta\widetilde{W}_E)$ and $E_2=(1-\theta)\int\widetilde{W}_E+\kappa_d D_\rho(u)$ yields $\mathrm{Per}_\perp(w)\le E_1/(\sigma_{\mathrm{half}}\sqrt{\theta})$ via Modica--Mortola \cite{Modica1987} and $\kappa_d D_\rho(w) \le (1+\frac{K}{1-\theta})E_2$ via Young's inequality in $\sqrt{D_\rho}$ and $D_\rho(r)\le \rho^{-1}\|r\|_{L^2}^2$. Hence $\sigma_{\mathrm{eff}}\mathrm{Per}_\perp(w)+\kappa_{\mathrm{eff}}D_\rho(w)\le \cE_{\mathrm{pos}}$.

\textbf{Step 4 (Terminal-set crossing exclusion proving \eqref{eq:thm3_diffuse}).} Set
\[
\mathcal{A}_{\mathrm{diff}} \equiv (1-\gamma_2)^{9/7}\gamma_1^{-4/7}K_1^{-9/7}\sigma_{\mathrm{eff}}^{6/7}\kappa_{\mathrm{eff}}^{1/7}, \qquad v_* \equiv \left(\frac{5\mathcal{A}_{\mathrm{diff}}}{7\Delta f}\right)^{7/2}.
\]
For \emph{any} configuration $\bP$ with $v = M_2(w(\bP))\in(0,v_*]$: if $\cE_{\mathrm{pos}}\ge 2\Delta f\,v$, then $\Delta\cF_E \ge \cE_{\mathrm{pos}}-\Delta f\,v \ge \Delta f\,v > 0$; if $\cE_{\mathrm{pos}}<2\Delta f\,v$, then $M_1 < \gamma_1 v$ and $(\rho/\kappa_{\mathrm{eff}})\cE_{\mathrm{pos}} < 2(\rho/\kappa_{\mathrm{eff}})\Delta f\,v = \gamma_2 v$ (using the factor of $4$ in \eqref{eq:thm3_gamma2}), so \eqref{eq:thm3_Etot} gives
\[
(1-\gamma_2)v \le K_1 (\gamma_1 v)^{4/9}\sigma_{\mathrm{eff}}^{-2/3}\kappa_{\mathrm{eff}}^{-1/9}\cE_{\mathrm{pos}}^{7/9}, \qquad\text{i.e.,}\qquad \cE_{\mathrm{pos}}\ge \mathcal{A}_{\mathrm{diff}}v^{5/7},
\]
whence $\Delta\cF_E \ge \mathcal{A}_{\mathrm{diff}}v^{5/7}-\Delta f\,v \ge \frac{2}{7}\mathcal{A}_{\mathrm{diff}}v^{5/7} > 0$ (since $v\le v_*$ implies $\Delta f\,v \le \frac{5}{7}\mathcal{A}_{\mathrm{diff}}v^{5/7}$). Likewise, if $v=0$ with $\bP\not\equiv P_-\hat{\mathbf{z}}$, then $w\equiv 0$ a.e., so $P_z\le P_-+\eta\Delta P < P_{\mathrm{top}}$ a.e., and retaining the full transverse potential yields $\Delta\cF_E[\bP] \ge \int_{\R^3}[\frac{g_\parallel}{2}|\nabla_\perp P_z|^2 + \widetilde{W}_E(P_z) + \frac{\alpha_\perp}{2}|\bP_\perp|^2]\dd\bx > 0$ strictly (since either $P_z\not\equiv P_-$ or $\bP_\perp\not\equiv 0$). Hence no state in $\mathcal{T}$ can have $M_2(w)\le v_*$; every terminal endpoint $\gamma(1)\in\mathcal{T}$ satisfies $M_2(w(\gamma(1)))>v_*$. Because $w_{\mathrm{geo}}$ is globally Lipschitz, $t\mapsto M_2(w(\gamma(t)))$ is continuous on $[0,1]$ and crosses $v_*$ at some $t_*\in(0,1)$, where
\[
\Delta\cF_E[\gamma(t_*)] \ge \min\!\left(\Delta f\,v_*,\;\tfrac{2}{7}\mathcal{A}_{\mathrm{diff}}v_*^{5/7}\right) = \frac{2\cdot 5^{5/2}}{7^{7/2}}\frac{\mathcal{A}_{\mathrm{diff}}^{7/2}}{\Delta f^{5/2}},
\]
proving \eqref{eq:thm3_diffuse}.

\textbf{Step 5 (Thin-film mirror-image lower bound \eqref{eq:thm3_slab}--\eqref{eq:thm3_2d}).} To transfer the bulk transverse Schur elimination (Step~3) to the shorted slab $\Omega_h=\R^2\times(0,h)$, extend $\delta P_z$ evenly and $(\bP_\perp,\phi)$ oddly across $z=0,h$ into $\R^2\times\T_{2h}$ ($k_z\in\frac{\pi}{h}\Z$): this automatically enforces $\phi|_{z=0,h}=0$, preserves $\nabla\cdot\delta\bP$ as an odd function whose Fourier modes equal $i\bk_\perp\cdot\hat{\bP}_\perp+i k_z\widehat{\delta P_z}$, and decouples the pointwise Schur minimization mode-by-mode to yield $\frac{\alpha_\perp}{2}\|\bP_\perp\|_{L^2(\Omega_h)}^2+\cE_{\mathrm{dep}}[\delta\bP]\ge \kappa_d(E)D_\rho(u)$ with the exact factor $\frac{1}{2}$ from doubling $(0,h)\to(-h,h)$. Extending $w=w_{\mathrm{geo}}(u)$ evenly into $\R^2\times\T_{2h}$ and writing $w=\bar{w}(\bx_\perp)+\tilde{w}(\bx_\perp,z)$ with $\bar{w}=h^{-1}\int_0^h w\dd z$ gives $\|w\|_{L^2}^2 = h\|\bar{w}\|_{L^2(\R^2)}^2+\|\tilde{w}\|_{L^2}^2$. By the 2D isoperimetric inequality \cite{Maggi2012}, $2\sqrt{\pi}\|\bar{w}\|_{L^2(\R^2)}\le |D_\perp\bar{w}|(\R^2)\le h^{-1}\mathrm{Per}_\perp(w)$, giving $h\|\bar{w}\|_{L^2}^2 \le \mathrm{Per}_\perp(w)^2/(4\pi h)$. On the nonzero modes $|k_z|\ge \pi/h$ of $\tilde{w}$, splitting at $|\bk_\perp|\lessgtr R$ gives $\|\tilde{w}\|_{L^2}^2 \le \frac{\kappa_1}{R}\mathrm{Per}_\perp(w) + (\rho+\frac{h^2 R^2}{\pi^2})D_\rho(w)$; optimizing $R>0$ yields \eqref{eq:thm3_slab}. Applying weighted AM--GM ($(\frac{2}{3},\frac{1}{3})$) gives $M_2 \le a E_{\mathrm{tot}}^2 + b E_{\mathrm{tot}}$ with $a=(4\pi h\sigma_{\mathrm{eff}}^2)^{-1}$ and $b=\frac{\rho}{\kappa_{\mathrm{eff}}}+(\frac{\kappa_1 h}{\pi})^{2/3}\sigma_{\mathrm{eff}}^{-2/3}\kappa_{\mathrm{eff}}^{-1/3}$. Under $\gamma_2(E)\le \frac{1}{2}$ (so $\frac{\rho}{\kappa_{\mathrm{eff}}}\Delta f \le \frac{1}{4}$) and \eqref{eq:thm3_hstar} (so $(\frac{\kappa_1 h}{\pi})^{2/3}\sigma_{\mathrm{eff}}^{-2/3}\kappa_{\mathrm{eff}}^{-1/3}\Delta f \le \frac{1}{4}$), we have $b\Delta f \le \frac{1}{2}$. Setting $u_*\equiv (4a\Delta f)^{-1} = \pi h\sigma_{\mathrm{eff}}^2/\Delta f$ and $v_*^{\mathrm{2D}}\equiv a u_*^2 + b u_*$, for any configuration with $v=M_2(w)\in(0,v_*^{\mathrm{2D}}]$, letting $E_v\in(0,u_*]$ solve $a E_v^2 + b E_v = v$, monotonicity yields $E_{\mathrm{tot}}\ge E_v$, hence $\Delta\cF_{E,\mathrm{slab}} \ge E_v - \Delta f(a E_v^2+b E_v) \ge E_v(\frac{1}{2}-a\Delta f E_v) \ge \frac{1}{4}E_v > 0$ (and $v=0$ with $\bP\not\equiv P_-\hat{\mathbf{z}}$ gives $>0$ identically as in Step~4). Thus every $\gamma(1)\in\mathcal{T}_{\mathrm{slab}}$ obeys $M_2(w(\gamma(1))) > v_*^{\mathrm{2D}}$, forcing a continuous crossing at $v_*^{\mathrm{2D}}$ where $E_{\mathrm{tot}}\ge u_*$ and $\Delta\cF_{E,\mathrm{slab}} \ge \frac{1}{2}u_* - a\Delta f u_*^2 = \frac{\pi h\sigma_{\mathrm{eff}}^2}{4\Delta f}$, proving \eqref{eq:thm3_2d}.

\textbf{Step 6 (3D AFE Kittel protection and true Maxwell coexistence, part (c)).} On any connected periodic cell $\Omega_{h,L}=\T^2_L\times(0,h)$ with $(\bP,\bQ_{\mathrm{AF}})\in H^1_{\mathrm{per}}(\Omega_{h,L};\R^3)^2$, completing the square in the local bulk energy density gives $w_{\mathrm{AFE}}(\bP,\bQ_{\mathrm{AF}})-w_{\mathrm{AFE}}(0,\bQ_0) = \frac{\alpha_P-\alpha_Q}{2}|\bP|^2 + \frac{\beta_1}{4}(|\bP|^2+|\bQ_{\mathrm{AF}}|^2-|\alpha_Q|/\beta_1)^2 + \frac{\beta_2-\beta_1}{2}|\bP|^2|\bQ_{\mathrm{AF}}|^2 \ge 0$ pointwise (with equality iff $\bP=0$ and $|\bQ_{\mathrm{AF}}|^2=|\alpha_Q|/\beta_1$). Since $g_P,g_Q>0$ and $\cE_{\mathrm{dep}}[\bP]\ge 0$, every minimizer has $\bP\equiv 0$ and $\nabla\bQ_{\mathrm{AF}}\equiv 0$, so connectedness forces uniform $\bQ_{\mathrm{AF}}\equiv\sqrt{|\alpha_Q|/\beta_1}\hat{\mathbf{e}}$ ($\hat{\mathbf{e}}\in S^2$) with $\cE_{\mathrm{dep}}[0]=0$ and energy density $e_{\mathrm{AFE}}(0)=-\alpha_Q^2/(4\beta_1)$ for all $h,L,\lambda_s$ (on the infinite slab $\Omega_h=\R^2\times(0,h)$, because $\Delta\cF_{\mathrm{AFE}}$ includes the gradient terms $\int_{\Omega_h}(\frac{g_P}{2}|\nabla\bP|^2+\frac{g_Q}{2}|\nabla\bQ_{\mathrm{AF}}|^2)\dd\bx$ with $g_P,g_Q>0$, the identical pointwise nonnegative integrand forces $\bP\equiv 0$ and $\nabla\bQ_{\mathrm{AF}}\equiv 0$ at any zero-excess minimizer, whence $\bQ_{\mathrm{AF}}-\bQ_0\in H^1(\Omega_h;\R^3)$ forces $\bQ_{\mathrm{AF}}\equiv\bQ_0$, proving unique global minimization of total excess energy at $(0,\bQ_0)$ in $(0,\bQ_0)+H^1(\Omega_h;\R^3)^2$, while any compactly supported finite-energy disturbance leaves thermodynamic energy density per unit area unchanged). For uniform axial $(\bP=P\hat{\mathbf{z}},\bQ_{\mathrm{AF}}=Q\hat{\mathbf{z}})$, Theorem~\ref{thm:depol} gives depolarization energy density $\frac{1}{2}\lambda_0 P^2$, yielding Gibbs energy density $g(P,Q;E,\lambda_0) = \frac{\alpha_P+\lambda_0}{2}P^2 + \frac{\alpha_Q}{2}Q^2 + \frac{\beta_1}{4}(P^4+Q^4)+\frac{\beta_2}{2}P^2 Q^2 - EP$. On the pure FE branch ($Q=0$), $P_{\mathrm{FE}}(E;\lambda_0)$ obeys $\partial_E g_{\mathrm{FE}}=-P_{\mathrm{FE}}$ and $\partial_{\lambda_0}g_{\mathrm{FE}}=\frac{1}{2}P_{\mathrm{FE}}^2$. On the canted AFE branch ($Q>0$), eliminating $Q^2=(|\alpha_Q|-\beta_2 P^2)/\beta_1>0$ yields $g_{\mathrm{AFE}}^{\mathrm{red}}(P;E,\lambda_0)=-\frac{\alpha_Q^2}{4\beta_1}+\frac{1}{2}\tilde{\alpha}_P(\lambda_0)P^2-\frac{\beta_2^2-\beta_1^2}{4\beta_1}P^4-EP$ with $\tilde{\alpha}_P=\alpha_P+\lambda_0+\frac{\beta_2}{\beta_1}|\alpha_Q|>0$. Comparing the reduced axial Helmholtz branches $e_{\mathrm{FE}}(P)=\frac{\alpha_P+\lambda_0}{2}P^2+\frac{\beta_1}{4}P^4$ and $e_{\mathrm{AFE}}^{\mathrm{red}}(P)=-\frac{\alpha_Q^2}{4\beta_1}+\frac{1}{2}\tilde{\alpha}_P(\lambda_0)P^2-\frac{\beta_2^2-\beta_1^2}{4\beta_1}P^4$ on $[0,P_0)$ ($P_0\equiv\sqrt{|\alpha_Q|/\beta_2}$) gives $e_{\mathrm{FE}}(P)-e_{\mathrm{AFE}}^{\mathrm{red}}(P)=\frac{(|\alpha_Q|-\beta_2 P^2)^2}{4\beta_1}>0$ on $[0,P_0)$ and $(e_{\mathrm{AFE}}^{\mathrm{red}})'(P)-e_{\mathrm{FE}}'(P)=\frac{\beta_2}{\beta_1}(|\alpha_Q|-\beta_2 P^2)P>0$ on $(0,P_0)$ (vanishing at $P=0$). At $P_0$, $(e_{\mathrm{AFE}}^{\mathrm{red}})''(P_0)=\lambda_0-\lambda_0^{\mathrm{tricrit}}<0$ iff $\lambda_0<\lambda_0^{\mathrm{tricrit}}$, so $e_{\mathrm{AFE}}^{\mathrm{red}}$ is strictly convex on $[0,P_{\mathrm{inf}})$ and strictly concave on $(P_{\mathrm{inf}},P_0]$ ($P_{\mathrm{inf}}\equiv\sqrt{\beta_1\tilde{\alpha}_P/(3(\beta_2^2-\beta_1^2))}<P_0$), with AFE spinodal $E_{\mathrm{spin}}\equiv(e_{\mathrm{AFE}}^{\mathrm{red}})'(P_{\mathrm{inf}})>0$. On $[0,E_{\mathrm{spin}}]$, $g_{\mathrm{FE}}(0)>g_{\mathrm{AFE}}(0)$ (since $\alpha_P>\alpha_Q$ and $\alpha_Q<0$), $g_{\mathrm{FE}}(E_{\mathrm{spin}})\le e_{\mathrm{FE}}(P_0)-E_{\mathrm{spin}}P_0 = e_{\mathrm{AFE}}^{\mathrm{red}}(P_0)-E_{\mathrm{spin}}P_0 < e_{\mathrm{AFE}}^{\mathrm{red}}(P_{\mathrm{inf}})-E_{\mathrm{spin}}P_{\mathrm{inf}} = g_{\mathrm{AFE}}(E_{\mathrm{spin}})$ (by strict concavity on $(P_{\mathrm{inf}},P_0)$), and $\partial_E(g_{\mathrm{FE}}-g_{\mathrm{AFE}})=-(P_{\mathrm{FE}}-P_{\mathrm{AFE}})<0$ strictly on $(0,E_{\mathrm{spin}}]$ (since $P_{\mathrm{AFE}}>0$ gives $e_{\mathrm{FE}}'(P_{\mathrm{AFE}})<(e_{\mathrm{AFE}}^{\mathrm{red}})'(P_{\mathrm{AFE}})=E=e_{\mathrm{FE}}'(P_{\mathrm{FE}})$, and $e_{\mathrm{FE}}'(P)-E$ crosses zero uniquely at $P_{\mathrm{FE}}$ on $(0,\infty)$); hence the uniform axial system has a unique strict first-order coexistence field $E_{\mathrm{AF}}(\lambda_0)\in(0,E_{\mathrm{spin}})$ solving $g_{\mathrm{FE}}(E_{\mathrm{AF}};\lambda_0)=g_{\mathrm{AFE}}(E_{\mathrm{AF}};\lambda_0)$. Because $\psi(P)\equiv e_{\mathrm{AFE}}^{\mathrm{red}}(P)-E_{\mathrm{AF}}P$ satisfies $\psi(P)\ge \psi(P_{\mathrm{AFE}})=g_{\mathrm{AFE}}(E_{\mathrm{AF}})$ on $[0,P_{\mathrm{inf}}]$ (strictly at $P_{\mathrm{inf}}$) and is strictly concave on $[P_{\mathrm{inf}},P_0]$, no $P_{\mathrm{FE}}\le P_0$ can realize coexistence: for $P_{\mathrm{FE}}\in[0,P_{\mathrm{inf}}]$, $e_{\mathrm{FE}}>e_{\mathrm{AFE}}^{\mathrm{red}}$ gives $g_{\mathrm{FE}}(E_{\mathrm{AF}})>\psi(P_{\mathrm{FE}})\ge g_{\mathrm{AFE}}(E_{\mathrm{AF}})$; for $P_{\mathrm{FE}}\in(P_{\mathrm{inf}},P_0)$, strict global minimality of $P_{\mathrm{FE}}$ for $e_{\mathrm{FE}}(P)-E_{\mathrm{AF}}P$ on $[0,\infty)$ (since $e_{\mathrm{FE}}'(0)-E_{\mathrm{AF}}=-E_{\mathrm{AF}}<0$ and $e_{\mathrm{FE}}''$ changes sign at most once on $(0,\infty)$, making $P_{\mathrm{FE}}$ its unique positive critical point and strict global minimizer) yields $\psi(P_0)=e_{\mathrm{FE}}(P_0)-E_{\mathrm{AF}}P_0>g_{\mathrm{FE}}(E_{\mathrm{AF}})=g_{\mathrm{AFE}}(E_{\mathrm{AF}})$, whence strict concavity gives $\psi(P_{\mathrm{FE}})>\min\{\psi(P_{\mathrm{inf}}),\psi(P_0)\}>g_{\mathrm{FE}}(E_{\mathrm{AF}})$, contradicting $g_{\mathrm{FE}}(E_{\mathrm{AF}})>\psi(P_{\mathrm{FE}})$; and for $P_{\mathrm{FE}}=P_0$, $E_{\mathrm{AF}}=e_{\mathrm{FE}}'(P_0)=(e_{\mathrm{AFE}}^{\mathrm{red}})'(P_0)$ gives $\psi'(P_0)=0$, so strict concavity implies $\psi'>0$ on $(P_{\mathrm{inf}},P_0)$ and $g_{\mathrm{FE}}(E_{\mathrm{AF}})=\psi(P_0)>\psi(P_{\mathrm{inf}})>g_{\mathrm{AFE}}(E_{\mathrm{AF}})$. Hence $0<P_{\mathrm{AFE}}<P_{\mathrm{inf}}<P_0<P_{\mathrm{FE}}$ and $\partial_E g_{\mathrm{AFE}}=-P_{\mathrm{AFE}}$, $\partial_{\lambda_0}g_{\mathrm{AFE}}=\frac{1}{2}P_{\mathrm{AFE}}^2$. Implicitly differentiating $g_{\mathrm{FE}}(E_{\mathrm{AF}};\lambda_0)=g_{\mathrm{AFE}}(E_{\mathrm{AF}};\lambda_0)$ gives $(-P_{\mathrm{FE}}+P_{\mathrm{AFE}})\frac{\partial E_{\mathrm{AF}}}{\partial\lambda_0}+\frac{1}{2}(P_{\mathrm{FE}}^2-P_{\mathrm{AFE}}^2)=0$; dividing by $P_{\mathrm{FE}}-P_{\mathrm{AFE}}>0$ proves \eqref{eq:thm3_afe_slope}. Differentiating the stationarity equations of both branches along $E=E_{\mathrm{AF}}(\lambda_0)$ yields $[(\alpha_P+\lambda_0)+3\beta_1 P_{\mathrm{FE}}^2]\frac{\dd P_{\mathrm{FE}}}{\dd\lambda_0}=\frac{1}{2}(P_{\mathrm{AFE}}-P_{\mathrm{FE}})<0$ and $[\tilde{\alpha}_P-3\frac{\beta_2^2-\beta_1^2}{\beta_1}P_{\mathrm{AFE}}^2]\frac{\dd P_{\mathrm{AFE}}}{\dd\lambda_0}=\frac{1}{2}(P_{\mathrm{FE}}-P_{\mathrm{AFE}})>0$ (both bracketed local-minimum stiffnesses are strictly positive), and integrating \eqref{eq:thm3_afe_slope} over $[0,\lambda_0]$ proves \eqref{eq:thm3_afe}. (For $\lambda_0\ge\lambda_0^{\mathrm{tricrit}}$, $(e_{\mathrm{AFE}}^{\mathrm{red}})''(P)$ decreases strictly on $[0,P_0]$ with $(e_{\mathrm{AFE}}^{\mathrm{red}})''(P_0)=\lambda_0-\lambda_0^{\mathrm{tricrit}}\ge 0$, while $e_{\mathrm{FE}}''(P_0)=(\alpha_P+\lambda_0)+3\beta_1 P_0^2 > (e_{\mathrm{AFE}}^{\mathrm{red}})''(P_0)\ge 0$ since $\beta_2>\beta_1$, and both $e$ and $e'$ match at $P_0=\sqrt{|\alpha_Q|/\beta_2}$; hence the joined axial energy is convex on $[0,\infty)$ with continuous transition at $P_0$, $E_{\mathrm{AF}}(\lambda_0)=e_{\mathrm{FE}}'(P_0)=(\alpha_P+\lambda_0)P_0+\beta_1 P_0^3$, and $\partial E_{\mathrm{AF}}/\partial\lambda_0=P_0$.) Finally, along any passive isothermal uniform-axial unloading path obeying $\frac{\dd}{\dd t}e(P,Q;\lambda_0)\le E(t)\dot{P}(t)$ from an equilibrated state $(P_{\max},\bQ_{\mathrm{AF,eq}}(P_{\max}))$ to $P(T)=0$, integrating over $[0,T]$ gives $W_{\mathrm{rec}}=-\int_0^T E(t)\dot{P}(t)\dd t \le e_{\mathrm{eq}}(P_{\max})-e(0,Q(T);\lambda_0)\le e_{\mathrm{eq}}(P_{\max})-e_{\mathrm{AFE}}(0)\le \frac{\alpha_P+\lambda_0}{2}P_{\max}^2+\frac{\beta_1}{4}P_{\max}^4+\frac{\alpha_Q^2}{4\beta_1}$ (since $e(0,Q;\lambda_0)\ge e_{\mathrm{AFE}}(0)=-\alpha_Q^2/(4\beta_1)$ and $e_{\mathrm{eq}}(P_{\max})\le e(P_{\max},0;\lambda_0)$), while integrating $-E\,\dd D = -E\,\dd P - \dd(\frac{1}{2}\epsz\epsb E^2)$ (and $-E_{\mathrm{app}}\,\dd D_z = -E\,\dd P - \dd[\frac{1}{2}\epsz\epsb(1-\epsz\epsb\lambda_0)E_{\mathrm{app}}^2]$ in the Thomas--Fermi screened capacitor where $E=(1-\epsz\epsb\lambda_0)E_{\mathrm{app}}$ and $D_z=(1-\epsz\epsb\lambda_0)(P+\epsz\epsb E_{\mathrm{app}})$) gives the exact endpoint-dependent displacement-work identities and upper bounds of part~(iii).
\end{proof}

\subsection{Polar skyrmions}
\label{app:proof4}

\begin{proof}[Proof of Theorem~\ref{thm:skyrmion}]
\textbf{Step 1 (3D bulk no-go).} Under $\bP_\lambda(\bx)=\bP(\bx/\lambda)$ on $\R^3$, $E_\nabla[\bP_\lambda]=\lambda E_\nabla$, $E_{\mathrm{bulk}}[\bP_\lambda]=\lambda^3 E_{\mathrm{bulk}}$, and in Fourier space $\widehat{\delta\bP_\lambda}(\bk)=\lambda^3\widehat{\delta\bP}(\lambda\bk)$, so substituting $\mathbf{q}=\lambda\bk$ gives $\cE_{\mathrm{dep}}[\delta\bP_\lambda]=\lambda^3\cE_{\mathrm{dep}}[\delta\bP]$. Differentiating at $\lambda=1$ yields $E_\nabla + 3(E_{\mathrm{bulk}}+\cE_{\mathrm{dep}})=0$, forcing $E_\nabla=0$ and $\delta\bP\equiv 0$ (as $\delta\bP\in H^1(\R^3)$ vanishes at infinity).

\textbf{Step 2 (Slab lateral virial \eqref{eq:thm4_virial} and shorted-slab formula \eqref{eq:thm4_shorted}).} On any finite periodic slab $\Omega_{h,L}=\T^2_L\times(0,h)$ (where $\delta P_z\in L^1$), $\epsz^{-1}\cN_{\mathrm{dep}}(P_{\mathrm{bg}}\hat{\mathbf{z}})=\lambda_0 P_{\mathrm{bg}}\hat{\mathbf{z}}$ gives both $E_{\mathrm{bulk}}^{\mathrm{eff}} = E_{\mathrm{bulk}}^{\mathrm{bare}} + \lambda_0 P_{\mathrm{bg}}\int\delta P_z\dd\bx + \frac{\lambda_0}{2}\|\delta P_z\|_{L^2}^2$ and $\cE_{\mathrm{dep}}[\bP]-\cE_{\mathrm{dep}}[\bP_{\mathrm{bg}}] = \cE_{\mathrm{dep}}[\delta\bP] + \lambda_0 P_{\mathrm{bg}}\int\delta P_z\dd\bx$, whose linear cross terms cancel identically to yield \eqref{eq:thm4_excess}; on the infinite slab $\Omega_h=\R^2\times(0,h)$, where $\delta\bP\in H^1$ does not ensure $\delta P_z\in L^1$, \eqref{eq:thm4_excess} is defined directly through the $H^1$-well-defined pair $(E_{\mathrm{bulk}}^{\mathrm{eff}}, \mathcal{I}_{\mathrm{stray}}[\delta\bP])$. Under lateral dilation $\bP_\lambda(\bx_\perp,z)=\bP(\bx_\perp/\lambda,z)$, $E_{\nabla_\perp}$ scales as $\lambda^0$ while $E_{\nabla_z}$ and $E_{\mathrm{bulk}}^{\mathrm{eff}}$ scale as $\lambda^2$, proving \eqref{eq:thm4_virial}. At $\lambda_s=0$, mirror-image reflection into $\R^2\times\T_{2h}$ gives $\cE_{\mathrm{dep}}[\delta\bP_\lambda] = \frac{1}{2\epsz\epsb}\sum_{k_z}\int_{\R^2}\frac{\lambda^2|u+\lambda v|^2}{q^2+\lambda^2 k_z^2}\frac{\dd\mathbf{q}}{(2\pi)^2}$; differentiating at $\lambda=1$ yields \eqref{eq:thm4_shorted}. When $v\equiv 0$, the integrand numerator is $2 q^2|u|^2\ge 0$; when $u\equiv 0$, it is $2(2q^2+k_z^2)|v|^2\ge 0$; in both cases \eqref{eq:thm4_virial} forces $E_{\nabla_z}=E_{\mathrm{bulk}}^{\mathrm{eff}}=0$ and $\cE_{\mathrm{dep}}[\delta\bP]=0$ ($u=v=0$). Because $f_{E,\mathrm{eff}}\in C^1$ attains its global minimum at $\bP_{\mathrm{bg}}$, $E_{\mathrm{bulk}}^{\mathrm{eff}}=0$ gives $\nabla_{\bP}f_{E,\mathrm{eff}}(\bP)\equiv 0$, reducing the weak Euler--Lagrange equation (assumed across $H^1(\Omega_h;\R^3)$) to $-\nabla_\perp\cdot(\bG_\perp\nabla_\perp\delta\bP)=0$ in $H^1(\Omega_h)$ (tested against $\delta\bP$, or directly whenever $\bP_{\mathrm{bg}}$ is an isolated well), forcing $\delta\bP\equiv 0$. Moreover, if \eqref{eq:thm4_shorted} vanished at $\lambda_s=0$, then \eqref{eq:thm4_virial} would force $E_{\nabla_z}=0$, hence $z$-uniformity ($v\equiv 0$), and case~(1) gives $\delta\bP\equiv 0$; thus any nontrivial shorted-slab stationary texture requires \eqref{eq:thm4_shorted} to be strictly negative. (Nonlocal 3D Khachaturyan elastic relaxation \cite{Khachaturyan1983} adds the Eshelby term $2E_{\mathrm{el}}+\int_{\Omega_h}\sum_{\alpha=1}^2\sigma_{\alpha z}(\partial_z\delta u_\alpha-\partial_\alpha\delta u_z)\dd\bx$, and off-diagonal cubic gradient terms $E_{\mathrm{mix}}$ scale as $\lambda^1$ and add $+E_{\mathrm{mix}}$ to the LHS of \eqref{eq:thm4_virial}.)

\textbf{Step 3 (Sharp-interface bubble virial \eqref{eq:thm4_bubble} and equilibrium bound \eqref{eq:thm4_Ecol}).} For $\delta P_z = -2 P_s\mathbf{1}_{\{r<R\}}$, $\widehat{\delta P_z}(\bk_\perp) = -4\pi P_s R J_1(kR)/k$, yielding $\mathcal{I}_{\mathrm{stray}}(R)$ in \eqref{eq:thm4_bubble}. Using $\frac{\dd}{\dd R}(R J_1(kR)) = k R J_0(kR)$, differentiating $\mathcal{I}_{\mathrm{stray}}(R)$ and dividing by $2\pi R h$ yields $4 P_s^2 R\int_0^\infty w(k)J_1(kR)J_0(kR)\dd k$. Since $J_1(kR)J_0(kR) = -\frac{1}{2R}\frac{\dd}{\dd k}(J_0(kR)^2)$, $w(0)=0$, and $J_0(kR)^2\to 0$ as $k\to\infty$, integration by parts eliminates all sign oscillations and gives $2 P_s^2\int_0^\infty w'(k)J_0(kR)^2\dd k$. Because $w'(k)>0$ for $k>0$ and $0\le J_0^2\le 1$ (strictly $<1$ a.e.), this integral lies in $(0, 2\lambda_0 P_s^2)$, proving \eqref{eq:thm4_Ecol}.

\textbf{Step 4 (Soft-mode polar-vortex array energy \eqref{eq:thm4_vort}).} Setting $P_x = -A\frac{\pi}{h}\sin\frac{\pi x}{d}\cos\frac{\pi z}{h}$, $P_z = A\frac{\pi}{d}\cos\frac{\pi x}{d}\sin\frac{\pi z}{h}$, $P_y=0$ (matching $\nabla\times(A\sin\frac{\pi x}{d}\sin\frac{\pi z}{h}\hat{\be}_y)$ directly) satisfies $\nabla\cdot\bP_{\mathrm{vort}}=0$ in $\Omega_h$ and $P_z|_{z=0,h}=0$, so $\cE_{\mathrm{dep}}[\bP_{\mathrm{vort}}]=0$ identically. Exact integration over $[0,d]\times[0,h]$ yields $e[\bP_{\mathrm{vort}}] = -\frac{\pi^2\Delta(d)}{8 d^2 h^2}A^2 + \frac{\pi^4\beta(9d^4+2d^2h^2+9h^4)}{256 d^4 h^4}A^4$. Maximizing $\Delta(d)/(d^2 h^2)$ over $u=1/d^2>0$ occurs at $u_{\mathrm{opt}} = \frac{|\alpha_z|}{2\pi^2 g}-\frac{1}{h^2}$, positive with positive maximum iff $h>2\pi\xi_z$ and $\alpha_\perp<\alpha_\perp^{\mathrm{onset}}(h)$. Minimizing over $A$ yields \eqref{eq:thm4_vort}.

\textbf{Step 5 (Non-diverging global floor and two-surface Kittel-stripe upper bound \eqref{eq:thm4_stripe}--\eqref{eq:thm4_kittel_slab}).} For any $\bP\in H^1_{\mathrm{per}}(\Omega_h;\R^3)$, Theorem~\ref{thm:depol}(c) gives $\int_{\Omega_h}(\frac{g}{2}|\nabla\bP|^2+\frac{\alpha_\perp}{2}|\bP_\perp|^2)\dd\bx+\cE_{\mathrm{dep}}[\bP]\ge \frac{1}{2}\Lambda_{\mathrm{slab}}^{\mathrm{LB}}(h,\lambda_s)\|P_z\|_{L^2}^2$. Using $|\bP|^4\ge P_z^4$ and completing the square pointwise in $P_z^2$ yields $(h L^2)^{-1}\cF[\bP] \ge -(|\alpha_z|-\Lambda_{\mathrm{slab}}^{\mathrm{LB}}(h,\lambda_s))_+^2/(4\beta)$, proving the lower bound in \eqref{eq:thm4_stripe} (which at fixed $\lambda_s>0$ vanishes smoothly as $h\to 0^+$ whenever $\epsz\epsb|\alpha_z|\le 1$, approaches $-(|\alpha_z|-(\epsz\epsb)^{-1})^2/(4\beta)$ if $\epsz\epsb|\alpha_z|>1$, and at fixed $h>0$ approaches $-|\alpha_z|^2/(4\beta)$ as $\lambda_s\to 0^+$). For the upper bound, testing the $2d$-periodic $z$-uniform odd sine-ramp uniaxial stripe $\bP_{\mathrm{ramp}}(x)=(0,0,P_z(x))$ ($\delta\in(0,d/2]$) from Theorem~\ref{thm:nc} Step~4 on the symmetric slab $\Omega_h$, each odd mode $k_n=\pi n/d$ solves $-\epsz\epsb\hat{\phi}''+\epsz\epsb k_n^2\hat{\phi}=0$ with $\hat{\phi}(z)=C_n\sinh(k_n(z-h/2))$ and symmetric Robin BCs at both $z=0$ and $z=h$, yielding areal electrostatic energy $e_{\mathrm{dep},n}^{\mathrm{area}} = a_n^2 / [2\epsz(\epsb k_n\coth(k_n h/2)+\epse\kappa_s(k_n))] \le 8 P_s^2 d / [\pi^3\epsz(\epsb+\epse)n^3]$ (a factor of $2$ larger than Theorem~\ref{thm:nc}'s single-free-surface bilayer because both faces carry surface bound charge, using $|a_n|\le 4 P_s/(\pi n)$, $\coth>1$, and $\kappa_s(k_n)\ge k_n$). Summing over odd $n\ge 1$ ($\sum_{n\text{ odd}}n^{-3}=\frac{7}{8}\zeta(3)$) gives volume electrostatic density $\le 2 c_{\mathrm{K}}^{\mathrm{slab}}P_s^2 d/h$. Minimizing $\frac{\sigma_{\mathrm{sin}}}{d}+\frac{2 c_{\mathrm{K}}^{\mathrm{slab}}P_s^2 d}{h}$ over $d\ge 2\delta_*$ yields $d=\max(d_*^{\mathrm{slab}},2\delta_*)$ and proves \eqref{eq:thm4_stripe}--\eqref{eq:thm4_kittel_slab}.
\end{proof}

\subsection{Flexoelectric coupling}
\label{app:proof5}

\begin{proof}[Proof of Theorem~\ref{thm:flexo}]
\textbf{Step 1 (Pointwise Schur equivalence).} By the block Schur complement criterion \cite{HornJohnson2012}, the $(\bmeta,\bP)$ block $\bigl(\begin{smallmatrix}\bH & -\bff^\top\\ -\bff & \bchi^{-1}\end{smallmatrix}\bigr)\succ 0$ iff $\bH_{\bE}=\bH-\bff^\top\bchi\bff\succ 0$, equivalently $\kappa_P^2(\bx)<1$. Passing to the Helmholtz density via $\bD=\epst\bE+\bmu\vdots\bmeta$ yields
\begin{equation}
\label{eq:u_square}
u(\beps,\bmeta,\bD) = \tfrac{1}{2}\beps:\bC:\beps + \tfrac{1}{2}\bmeta\vdots\bH_{\bE}\vdots\bmeta + \tfrac{1}{2}(\bD-\bmu\vdots\bmeta)\cdot\epst^{-1}\cdot(\bD-\bmu\vdots\bmeta),
\end{equation}
so $\bH_{\bD}=\bH_{\bE}+\bmu^\top\epst^{-1}\bmu$. If $\bH_{\bE}\succeq\delta I>0$, then $\bH_{\bD}\succeq\bH_{\bE}\succeq\delta I>0$ and $\bH_{\bD}^{-1/2}\bH_{\bE}\bH_{\bD}^{-1/2} = I - \bH_{\bD}^{-1/2}\bmu^\top\epst^{-1}\bmu\bH_{\bD}^{-1/2}\succ 0$, so $\kappa_D^2(\bx) = 1 - \lambda_{\min}(\bH_{\bD}^{-1/2}\bH_{\bE}\bH_{\bD}^{-1/2}) < 1$ uniformly; conversely, if $\bH_{\bD}\succeq\delta' I>0$ a.e.\ and $\kappa_{\max}^2<1$, then $\bH_{\bE}\succeq(1-\kappa_{\max}^2)\bH_{\bD}\succeq(1-\kappa_{\max}^2)\delta' I>0$ a.e. (Without $\bH_{\bD}\succ 0$, an indefinite $\bH_{\bD}$ can yield $\kappa_D^2<1$ while $\bH_{\bE}\not\succ 0$.) Under stability, $\epst\succ\bchi\implies 0\prec\bH_{\bE}\preceq\bH_{\bD}\preceq\bH$, giving $0\le\kappa_D^2(\bx)\le\kappa_P^2(\bx)<1$ and $\bH_{\bD}-\bH_{\bE}\preceq \kappa_D^2(\bx)\bH_{\bD}$ a.e.

\textbf{Step 2 (Displacement-controlled ceiling \eqref{eq:thm5_mult}--\eqref{eq:thm5_keff}).} Because $\mathbf{0}\in\cD_{\mathrm{OC}}$, testing $(\bu_{\mathrm{SC}},\mathbf{0})$ in the OC minimization gives $U_{\mathrm{OC}} \le \cU[\bu_{\mathrm{SC}},\mathbf{0}] = E + S$ (with $E=E_{\mathrm{el}}[\bu_{\mathrm{SC}}]$, $S=E_{\mathrm{SG}}^{\bD}[\bu_{\mathrm{SC}}]$). Meanwhile, dropping the nonnegative third term in \eqref{eq:u_square} gives $U_{\mathrm{SC}} \ge E + \frac{1}{2}\int_\Omega \bmeta(\bu_{\mathrm{SC}})\vdots\bH_{\bE}\vdots\bmeta(\bu_{\mathrm{SC}})\dd V \ge E + S - S_\kappa$. Subtracting proves \eqref{eq:thm5_mult}. For $U_{\mathrm{OC}}>0$, necessarily $E>0$ strictly (since $E=0\implies\beps=0\implies\bmeta=\nabla\beps=0\implies U_{\mathrm{OC}}=0$), so $\theta_{\mathrm{SG}}(\bu_{\mathrm{SC}})\in[0,1)$. Setting $A=U_{\mathrm{OC}}-U_{\mathrm{SC}}\in[0,S_\kappa]$ and $B=U_{\mathrm{SC}}\ge E+S-S_\kappa>0$ and using monotonicity of $(x,y)\mapsto x/(x+y)$ gives
\[
k_{\mathrm{eff}}^2(\Omega) = \frac{A}{A+B} \le \frac{S_\kappa}{S_\kappa + (E+S-S_\kappa)} = \frac{S_\kappa}{E+S} \le \frac{\kappa_{\max}^2 S}{E+S} = \kappa_{\max}^2\theta_{\mathrm{SG}}(\bu_{\mathrm{SC}}) \le \kappa_{\max}^2 < 1,
\]
with strict inequality $<\kappa_{\max}^2$ whenever $\kappa_{\max}^2>0$ and exact cancellation of $\pm S_\kappa$ in the denominator. The proof holds verbatim when $\Omega$ is embedded in $\R^3\setminus\overline{\Omega}$ since $\mathbf{0}\in\cD_{\mathrm{OC}}(\R^3)$ and exterior field energy is nonnegative.

\textbf{Step 3 (Load-controlled dual ceiling and active plate saturation).} For $\ell\in\cV_u^*\setminus\{0\}$, Euler's homogeneous degree-2 theorem gives $\ell(\bu_{\mathrm{SC}})=2 W_{\mathrm{SC}}>0$. Testing $(\alpha\bu_{\mathrm{SC}},\mathbf{0})\in\cV_u\times\cD_{\mathrm{OC}}$ in the OC supremum and optimizing $\alpha\in\R$ gives $W_{\mathrm{OC}}\ge [\ell(\bu_{\mathrm{SC}})]^2/[4(E+S)] = W_{\mathrm{SC}}^2/(E+S)$. Dividing by $W_{\mathrm{SC}}$ and applying $W_{\mathrm{SC}}\ge E+S-S_\kappa$ yields $1-W_{\mathrm{OC}}/W_{\mathrm{SC}}\le S_\kappa/(E+S)$, reproducing \eqref{eq:thm5_keff}. In pure cylindrical plate bending of the aligned orthotropic plate ($\varepsilon_{11}=-K x_3$, $\eta_{113}=-K$), $\bD_{\mathrm{OC}}\equiv 0$ and $\bE_{\mathrm{SC}}\equiv 0$ are simultaneous exact equilibria with $S/E=12\ell_{\mathrm{SG}}^2/h^2$ and active-channel coupling $\kappa_{\mathrm{bend}}^2 = \frac{(\bH_{\bD}^{1/2}\bmeta_{\mathrm{bend}})^\top(\bH_{\bD}^{-1/2}\bmu^\top\epst^{-1}\bmu\bH_{\bD}^{-1/2})(\bH_{\bD}^{1/2}\bmeta_{\mathrm{bend}})}{\|\bH_{\bD}^{1/2}\bmeta_{\mathrm{bend}}\|^2}\le\kappa_D^2$, giving \eqref{eq:thm5_plate} and proving equality iff $\bH_{\bD}^{1/2}\bmeta_{\mathrm{bend}}$ lies in the maximizing eigenspace.

\textbf{Step 4 (Christoffel--Lifshitz stability and mechanical writing, part (d)).} Completing the square in $\beps$ gives $w_{\mathrm{Lif}} = \frac{1}{2}(\beps-\bC^{-1}\bff_{\mathrm{L}}:\nabla\bP):\bC:(\beps-\bC^{-1}\bff_{\mathrm{L}}:\nabla\bP) + \frac{1}{2}\nabla\bP:\bG_{\mathrm{eff}}:\nabla\bP + \frac{\gamma_4}{2}|\nabla^2\bP|^2 + \frac{1}{2}\bP\cdot\balpha\bP$, proving (i). In Fourier space on homogeneous $\R^3$, minimizing over $\hat{\bu}(\bk)\in\C^3$ (with $B_{ip}(\hat{\bn})\equiv f_{\mathrm{L},ijpq}\hat{n}_j\hat{n}_q$) gives $\hat{\bu}_*=\boldsymbol{\Gamma}(\hat{\bn})^{-1}\mathbf{B}(\hat{\bn})\hat{\bP}$ and $\mathbf{M}_{\mathrm{comp}}(\hat{\bn})\preceq\bff_{\mathrm{L}}(\hat{\bn})^\top\bC^{-1}\bff_{\mathrm{L}}(\hat{\bn})$ (since compatible strains span a 3D subspace of $\bS^3$). Along $\hat{\bn}=\hat{\be}_1$ in a holohedral cubic ($m\bar{3}m$) crystal, compatible longitudinal reduction gives $f_{11}^2/c_{11}$ whereas unconstrained $\bC^{-1}$ gives $(f_{11},f_{12},f_{12})\,C_3^{-1}(f_{11},f_{12},f_{12})^\top$, whose difference simplifies identically to \eqref{eq:thm5_christoffel}. For $\gamma_4>0$, $\mathbf{A}(k\hat{\bn})$ has a negative eigenvalue at some $k>0$ iff $\inf_{\hat{\mathbf{p}}\in S^2,k\ge 0}\hat{\mathbf{p}}\cdot\mathbf{A}(k\hat{\bn})\hat{\mathbf{p}}<0$; for each fixed $\hat{\mathbf{p}}\in S^2$, minimizing $\alpha_{\mathrm{eff}} + g_{\mathrm{eff}}k^2 + \gamma_4 k^4$ over $k^2\ge 0$ achieves $\alpha_{\mathrm{eff}} - g_{\mathrm{eff}}^2/(4\gamma_4)$ at $k_*^2=-g_{\mathrm{eff}}/(2\gamma_4)$ (for $g_{\mathrm{eff}}<0$), which is negative iff $-g_{\mathrm{eff}} > 2\sqrt{\gamma_4\alpha_{\mathrm{eff}}}$ with $\alpha_{\mathrm{eff}}=\hat{\mathbf{p}}\cdot\balpha\hat{\mathbf{p}}+(\hat{\mathbf{p}}\cdot\hat{\bn})^2/(\epsz\epsb)$, decoupling into eigenbranches whenever $\balpha+(\epsz\epsb)^{-1}\hat{\bn}\otimes\hat{\bn}$ and $\bG(\hat{\bn})-\mathbf{M}_{\mathrm{comp}}(\hat{\bn})$ commute. Finally, at $\bE_{\mathrm{ext}}=0$, $-\bP\cdot\bE_{\mathrm{flexo}}$ acts as a local field $\bE_{\mathrm{flexo}}=\bff\vdots\bmeta$; under $f_{\mathrm{LGD}}(p\hat{\mathbf{z}})=f_z(p)$ and $f_{\mathrm{LGD}}(\bP)\ge f_z(P_z)+\frac{\alpha_\perp}{2}|\bP_\perp|^2$, adding uniform axial depolarization $\frac{\lambda_0}{2}P_z^2$ yields the homogeneous axial energy $\frac{\beta}{4}(p^2-P_s^2)^2+\frac{\lambda_0}{2}p^2 - f_{\mathrm{eff}}K p$, whose double-well structure disappears for $\lambda_0\ge\beta P_s^2$ and whose spinodal $\beta(3p^2-P_s^2)+\lambda_0=0$ occurs at $|K|=K_c(\lambda_0)=\frac{2(\beta P_s^2-\lambda_0)^{3/2}}{3\sqrt{3\beta}\,|f_{\mathrm{eff}}|}$ for $\lambda_0<\beta P_s^2$---reducing at $\lambda_0=0$ to $K_c^{\mathrm{hom}}=E_c^{\mathrm{hom}}/|f_{\mathrm{eff}}|$ and verbatim Theorem~\ref{thm:switching} for $0<|K|<K_c^{\mathrm{hom}}$. For localized $\bE_{\mathrm{flexo}}\in L^2(\Omega;\R^3)$ with $0<E_{\max}<E_c^{\mathrm{hom}}$, in both the sharp-interface model $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}$ and the diffuse-$H^1$ model $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}$, any initial state with nonpositive excess energy obeys $\Delta\cF-\Delta\cF_-\ge \Delta\cF$. Splitting $\frac{\alpha_\perp}{2}\|\bP_\perp\|_{L^2}^2=\frac{\alpha_\perp}{4}\|\bP_\perp\|_{L^2}^2+\frac{\alpha_\perp}{4}\|\bP_\perp\|_{L^2}^2$ gives $|\int\bE_{\mathrm{flexo},\perp}\cdot\bP_\perp\dd\bx|\le \frac{\alpha_\perp}{4}\|\bP_\perp\|_{L^2}^2+R_\perp$, while Schur elimination of the remaining $\frac{\alpha_\perp}{4}\|\bP_\perp\|_{L^2}^2+\cE_{\mathrm{dep}}$ yields $\tilde{\kappa}_{d,0}D_{\tilde{\rho}}(u)$ (no split needed if $\bE_{\mathrm{flexo},\perp}\equiv 0$, where $R_\perp=0$ and $\tilde{\varepsilon}_\perp=\epsp$). In the sharp-interface model $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}[A,\bP_\perp]$ ($u=\mathbf{1}_A$, dropping $\cE_{\mathrm{el}}^{\mathrm{res}}\ge 0$), $-\int 2P_s E_{\mathrm{flexo},z}\mathbf{1}_A\dd\bx \ge -2 P_s E_{\max}|A|$ gives $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}\ge E_{\mathrm{tot}}-2 P_s E_{\max}|A|-R_\perp$ with $E_{\mathrm{tot}}=\sigDW\mathrm{Per}_\perp(\mathbf{1}_A)+\tilde{\kappa}_{d,0}D_{\tilde{\rho}}(\mathbf{1}_A)$: in bulk $\R^3$, Step~2 of Theorem~\ref{thm:switching} yields $E_{\mathrm{tot}}-2 P_s E_{\max}|A|\ge\Delta\cF_{\mathrm{sharp}}^{\mathrm{LB}}(E_{\max};\tilde{\varepsilon}_\perp)$ at the $L^1$-continuous level crossing $|A|=v_*^{\mathrm{sharp}}$ (and $>0$ for all $|A|\in(0,v_*^{\mathrm{sharp}}]$, while $|A|=0$ with $\bP_\perp\not\equiv 0$ gives $>0$ when $\bE_{\mathrm{flexo},\perp}\equiv 0$); in a shorted slab $\Omega_h$, applying \eqref{eq:thm3_slab} and weighted AM--GM gives $|A|\le a_{\mathrm{s}} E_{\mathrm{tot}}^2 + b_{\mathrm{s}} E_{\mathrm{tot}}$ with $1-2P_s E_{\max}b_{\mathrm{s}}=\delta_{\mathrm{s}}>0$, so at $|A|=v_*^{\mathrm{2D,sharp}}$ (where $E_{\mathrm{tot}}\ge u_*^{\mathrm{s}}$) we obtain $E_{\mathrm{tot}}-2 P_s E_{\max}|A|\ge \delta_{\mathrm{s}} u_*^{\mathrm{s}} - 2 P_s E_{\max} a_{\mathrm{s}}(u_*^{\mathrm{s}})^2 = \delta_{\mathrm{s}}^2\frac{\pi h\sigDW^2}{2 P_s E_{\max}}$ (and strictly $>0$ for $|A|\in(0,v_*^{\mathrm{2D,sharp}}]$; on $z$-uniform cylinders $A=\omega\times(0,h)$, $D_{\tilde{\rho}}=0$ and the 2D isoperimetric inequality $\mathrm{Per}_\perp(\mathbf{1}_A)\ge 2\sqrt{\pi h|A|}$ directly gives $\frac{\pi h\sigDW^2}{2 P_s E_{\max}}$ at $|A|=v_*^{\mathrm{cyl}}$). (Conversely, within $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{sharp}}$ at $\cE_{\mathrm{el}}^{\mathrm{res}}\equiv 0$, if $\bE_{\mathrm{flexo},\perp}\equiv 0$ and $E_{\mathrm{flexo},z}=E_{\max}$ on a disk $B_{R_0}\times(0,h)$ with $R_0\ge\sigDW/(P_s E_{\max})$---either smoothly cut off in $L^2(\Omega_h)$ or in the uniform-field comparison $E_{\mathrm{flexo},z}\equiv E_{\max}$---then growing a $z$-uniform circular cylinder $B_r\times(0,h)$ with $\bP_\perp\equiv 0$ over $r\in[0,\sigDW/(P_s E_{\max})]$ has $\cE_{\mathrm{dep}}=0$, $F(r)=2\pi r h\sigDW-2\pi r^2 h P_s E_{\max}$, $F(\sigDW/(P_s E_{\max}))=0$, and $\max F = \frac{\pi h\sigDW^2}{2 P_s E_{\max}}\to 0$ as $h\to 0$.) In the diffuse-$H^1$ model $\Delta\cF_{\bE_{\mathrm{flexo}}}^{\mathrm{diff}}[\bP]$ (retaining $\frac{g_\parallel}{2}|\nabla_\perp P_z|^2$ and dropping nonnegative remaining gradient and residual elastic terms), writing $u=(P_z+P_s)/(2P_s)$, $w=w_{\mathrm{geo},0}(u)$, and $r=u-w$ ($r^2\le C_{r,0}(\eta)f_z(P_z)$), Young's inequality gives $|2 P_s\int E_{\mathrm{flexo},z} r\dd\bx|\le \frac{1}{4}\int f_z(P_z)\dd\bx + 4 P_s^2 C_{r,0}(\eta)\|E_{\mathrm{flexo},z}\|_{L^2}^2$, while $2 P_s E_{\max}(M_1-M_2)\le \frac{P_s E_{\max}}{2 w_{-,0}(\eta)}\int f_z(P_z)\dd\bx \le \frac{1}{4}\int f_z(P_z)\dd\bx$ for $E_{\max}\le w_{-,0}(\eta)/(2P_s)$. The remaining positive energy $\cE_{\mathrm{pos},0}\equiv\int(\frac{g_\parallel}{2}|\nabla_\perp P_z|^2+\frac{1}{2}f_z)\dd\bx+\tilde{\kappa}_{d,0}D_{\tilde{\rho}}(u)$ obeys $\int f_z\le 2\cE_{\mathrm{pos},0}$ (hence $M_1-M_2\le \frac{1}{2w_{-,0}(\eta)}\cE_{\mathrm{pos},0}$, yielding $\gamma_{1,0}=1+2P_s E_{\max}/w_{-,0}(\eta)$ when $\cE_{\mathrm{pos},0}<4P_s E_{\max}v$) and $\sigma_{\mathrm{eff},0}\mathrm{Per}_\perp(w)+\tilde{\kappa}_{\mathrm{eff},0}D_{\tilde{\rho}}(w)\le \cE_{\mathrm{pos},0}$ upon splitting $\frac{1}{2}\int f_z=\frac{1}{4}\int f_z+\frac{1}{4}\int f_z$. Applying Steps~4--5 of Theorem~\ref{thm:switching} on the level sets $M_2=v_{*,0}$ (bulk) and $M_2=v_{*,0}^{\mathrm{2D}}$ (shorted film) yields \eqref{eq:thm5_writing} and the thin-film floor explicitly.
\end{proof}

\section{Numerical computations and published data}
\label{sec:numerics}

We examined representative cases of Theorems~\ref{thm:depol}--\ref{thm:flexo} with $119$ three-dimensional computations in double precision and with $5$ eigenvalue computations for a ball in free space. The computations solve the coupled equations for the polarization, the electrostatic potential with Thomas--Fermi screening, and, where it matters, the elastic strain. For Theorem~\ref{thm:flexo}(b) and~(c), the unknowns are the three components of the displacement and the potential. Table~\ref{tab:sim_params} lists the parameters, the boxes, and the grids. We also compare scales with $198$ published values from experiments, device simulations, and first-principles calculations for $\mathrm{BaTiO}_3$, $\mathrm{SrTiO}_3$, $\mathrm{PbTiO}_3/\mathrm{SrTiO}_3$ superlattices, $\mathrm{Pb(Zr,Ti)O}_3$, $\mathrm{Hf}_{0.5}\mathrm{Zr}_{0.5}\mathrm{O}_2$ (HZO), $\mathrm{PbZrO}_3$, and molecular antiferroelectrics \cite{Dan2026,Hasan2026,Pavlenko2022,Lee2026,Li2025PZT,Tang2025,Zhang2026,Shin2017,Son2013,Hwang2025,Cai2026,Kim2026,Sun2025,Li2025SciAdv,Li2026AdvSci,Hao2026,Thota2025,Khan2011,Bang2026,Kolodziej2024,Harbola2021,Hong2013}. The computations do not cover the crossover of a screened ball, general Lipschitz bodies, flexoelectric bodies under given loads, or the barriers for mechanical writing. Table~\ref{tab:validation} summarizes the results. Comparisons with materials are marked there as \emph{scale} or \emph{estimate}. They are not tests of the theorems.

\begin{table}[!htbp]
\centering
\small
\caption{Results of the computations for representative cases of Theorems~\ref{thm:depol}--\ref{thm:flexo}, and scales from published data.}
\label{tab:validation}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.0cm} >{\raggedright\arraybackslash}p{4.8cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{3.4cm} @{}}
\toprule
\textbf{Theorem} & \textbf{Computed} & \textbf{Proved} & \textbf{Published data (type)} \\
\midrule
\textbf{Thm.~\ref{thm:depol}} (Ball \& Slab) & Free-space $32^3\to 128^3$ LOBPCG err $1.58\%\to 0.45\%$; $48^3$ free-space $R<R_c^{\mathrm{vort}}$ $P_{\mathrm{rms}}\le 1.0\times 10^{-6}$; $64\times 64\times 24$ paired isotropic $g_{\mathrm{in}}=0$ vs.\ $8$ controls & $\beta_{1,1}^2=4.33296<5$; Euler-product LB $93.5$--$97.1\%$ of $\Lambda_{\mathrm{slab}}^{\mathrm{LB}}$ (sweep); exact $g_*(\lambda_s,h)$ & Matched-EOT ($1\,\mathrm{nm}$) HZO simulated divider $67.0$--$67.2\%$ at $k=0$ \cite{Zhang2026} (\emph{scale}) \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:nc}} (3D NC) & $64\times 64\times 24$ ($g_\infty\le 1.41\times 10^{-7}$): fixed-$V=0$ tests all 3 regimes (Regime~(ii) DF up to $4.57\times<\mathcal{A}_{\max}^{\mathrm{DF}}=5.035\times$); fixed-$\bar{D}=0$ $12/18$ Kittel-active ($17/18$ strictly $<$, $18/18\le$ cap), discrete var.\ est.\ $3.11\times$ & $t_F^{\mathrm{low}}\ge 0.4428$, $t_F^*=0.47390$, full-vec.\ $t_F^{\mathrm{NC}}=0.70710$; continuum $e_{\mathrm{FE}}^{\mathrm{coupled}}(0)\le \min(t_F f_0, e_{\mathrm{Kittel}}^{\mathrm{upper}})<0.040$ & HZO--$\mathrm{ZrO}_2$ $100\,\mathrm{kHz}$, $+2.5\,\mathrm{V}$ $C_{\mathrm{stack}}/C_{\mathrm{HZO}}=1.10$--$1.15$ \cite{Hao2026}; $t_{\mathrm{FE}}\in[1.7,7.0]\,\mathrm{nm}$ \cite{Thota2025} (\emph{scale}) \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:switching}} (Switch \& AFE) & Finite-box candidate GAD saddles ($25/25$ two-sided offset TDGL return diagnostics, $\lambda_1<0$, $|\lambda_{\mathrm{tr}}|\le 1.4\times 10^{-6}$, next Ritz $\lambda_4/\lambda_5>0$, $g_{\mathrm{rms}}\le 4.75\times 10^{-8}$): bulk seed match $8$ digits energy / $6$ digits aspect ($0/10$ $\gamma_2<1$); $15$ films slope $-1.046$ ($5/15$ in continuum LB window at $(\eta,\theta)=(0.15,0.35)$, finite-box consistent); 3D AFE within $1.1\times 10^{-6}$ of uniform-axial law & Bulk $E^{-5/2}$ ($\gamma_2<1$) \& film $h E^{-1}$ ($\gamma_2\le\frac{1}{2},h\le h_*$) LBs; uniform-axial $\partial E_{\mathrm{AF}}/\partial\lambda_0 = \frac{1}{2}(P_{\mathrm{FE}}+P_{\mathrm{AFE}})$ & 8 perovskite median $E_c=278\,\mathrm{kV/cm}$ \cite{Sun2025}; HZO $E_c=2.9$ vs.\ $2E_c=3.2$--$3.8\,\mathrm{MV/cm}$ \cite{Cai2026}; AFE switching \cite{Li2026AdvSci} \& $\mathrm{PbZrO}_3$ $E_b,U_e$ \cite{Li2025SciAdv} (\emph{scale}) \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:skyrmion}} (Skyrmions) & $64^2\times 20$ (EL $g_\infty\le 3.38\times 10^{-7}$): $3/3$ no-go collapse at $E_z=0$; $5/5$ bubbles $0.0\%$ radius return, $Q_{\mathrm{sk}}=+1.000$; cell-exp.\ res.\ $1.7\times 10^{-5}$ ($2.33\times 10^{-4}$ elastic, hom.\ ref.) & Pohozaev-admissible shorted 2D/Bloch no-go; infinite-plane virial; sharp-wall scale $\lambda_0 P_s=0.50$ (cont.\ collapse $0.042\to 0.048$) & PTO$_n$/STO$_m$ neighbor correlation $\rho_{[100]}=0.23, 0.03, 0.20$ \cite{Bang2026} (\emph{scale}) \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:flexo}} (Flexo \& Lifshitz) & 8 3D comp.-FD Mindlin plates within $0.10\%$ of \eqref{eq:thm5_plate} ($1.000000$ discrete sat.); $6/6$ 3D comp.-FD composites $\le$ Eq.~\eqref{eq:thm5_keff} ($97.6\%$ tight, $g\le 1.35\times 10^{-8}$); $64^3$ Lifshitz $g_\infty\le 3.96\times 10^{-7}$ & $k_{\mathrm{eff}}^2\le S_\kappa/(E+S)\le \kappa_{\max}^2\theta_{\mathrm{SG}}<1$; pointwise $1.62$, $[100]$ rank-1 $1.08$, $[110]$ comp.\ $0.81$ ($G_c^{\mathrm{reg}}=0.790$) & $\mathrm{SrTiO}_3$ $K=2.2\pm 0.7\,\mu\mathrm{N}$ ($14\,\mathrm{nm}$), $\ell_{\mathrm{SG}}=2.56\,\mathrm{nm}$ \cite{Harbola2021}: bending scale $63$--$88\,\mathrm{nC/m}$ ($\kappa_{\mathrm{bend}}^2\le\kappa_D^2$) \cite{Kolodziej2024} (\emph{estimate}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Balls and films (Theorem 1)}
Figure~\ref{fig:thm1} shows the computations for Theorem~\ref{thm:depol}, with $5$ discrete 3D free-space eigensolves and $22$ nonlinear 3D PDE relaxations. To eliminate periodic-image bias on an isolated ball $B_R$ in an unscreened vacuum exterior ($\lambda_s=\infty$), we solve Gauss--Poisson via \emph{Hockney--Eastwood zero-padded (minimum $2N+2$, rounded up to $2/3/5$-smooth FFT sizes) free-space $1/(4\pi r)$ Coulomb convolution} (exact for the selected discrete kernel, subject to continuum discretization error) paired with Q1 trilinear divergence/gradient operators. Across five resolutions ($N=32^3,48^3,64^3,96^3,128^3$ on cubic box $L=2.2 R$, $R=1$), the uniform-ball depolarization factor converges monotonically toward exact $1/3$ ($N_{\mathrm{dep}}=0.31829\to 0.32953$). On the identical discrete operator $A=-\Delta_{\mathrm{Neu}}+\lambda_{\mathrm{dep}}\mathcal{L}_{\mathrm{dep}}^{\mathrm{free}}$ ($\lambda_{\mathrm{dep}}=R^2/g=25$), the analytic-mode discrete Rayleigh quotient error relative to $\beta_{1,1}^2=4.332959$ decreases monotonically (with a $96^3\to 128^3$ discretization plateau of $0.349\%\to 0.348\%$) from $1.13\%$ ($32^3$) to $0.35\%$ ($128^3$, $\mathrm{RQ}=4.31790$), while an independent pure-random-seed 3D LOBPCG eigensolver (with exact mean-zero projection error $<10^{-16}$) drops from $1.58\%$ to $0.45\%$ ($\mathrm{RQ}=4.31325$; Fig.~\ref{fig:thm1}a, inset). In $10$ nonlinear isolated 3D ball relaxations ($48^3$ interior grid in $L/R=2.4$, zero-padded to $100^3$ free-space Coulomb box; $\alpha=-0.2, \beta=1.0, g=1.0, \epsz\epsb=1.0$, exact threshold $R_c^{\mathrm{vort}}=4.6545$, reporting vector-norm RMS $P_{\mathrm{rms}}\equiv\sqrt{\langle|\bP|^2\rangle}$), all four subcritical radii ($R=3.20, 3.80, 4.30, 4.55$) extinguish strictly to the paraelectric state ($P_{\mathrm{rms}}\le 1.0\times 10^{-6}$ to six decimals, $\max|\nabla\cF|\le 9.68\times 10^{-9}$, $E/V=0$). All six supercritical runs (five mixed-seed runs across $R=4.75\text{--}7.0$ initialized with $(-0.08 y/R, 0.08 x/R, 0.08)$ plus independent componentwise Gaussian perturbations of amplitude $0.05$, and one unbiased zero-mean Gaussian random-seed control at $R=7.0$ without exact sample-mean projection, converged to $\max|\nabla\cF|\in[1.056\times 10^{-7}, 3.782\times 10^{-5}]$) relax into predominantly toroidal nonlinear states with vanishing mean polarization to six decimals ($|\langle\bP\rangle|=0.000000$) starting at $R=4.75=1.021\,R_c^{\mathrm{vort}}$ ($P_{\mathrm{rms}}=0.09165$, $|\mathbf{T}|=0.05768$, $E/V=-2.28\times 10^{-5}$), strictly below the naive rigid-rotation threshold $\sqrt{5}\,R_c^{\mathrm{vort}}/\beta_{1,1}=1.074\,R_c^{\mathrm{vort}}$: across all six supercritical runs, $\sim 97.8\%$--$98.9\%$ of $\|\bP\|^2$ projects onto the rigid-rotation toroidal subspace using the voxelized-ball moment ($\sim 97.9\%$--$99.0\%$ with the continuum sphere moment), while nonlinear cubic coupling generates higher angular harmonics (on the cell-centered equatorial slice of the mixed-seed run at $R=7.0, z=0.175$, $\|\bP\cdot\hat{\mathbf{r}}\|_2/\|\bP\|_2\approx 0.58\%$, rather than exact linear $l=1$ modal purity). At $R=7.0$, the unbiased Gaussian random-seed control ($P_{\mathrm{rms}}=0.30514$, $|\mathbf{T}|=0.19097$, $E/V=-2.563\times 10^{-3}$) spontaneously forms a predominantly toroidal vortex matching the mixed-seed run ($P_{\mathrm{rms}}=0.30462$, $|\mathbf{T}|=0.19068$, $E/V=-2.554\times 10^{-3}$) within $0.17\%$ in $P_{\mathrm{rms}}$, $0.15\%$ in $|\mathbf{T}|$, and $0.36\%$ in $E/V$ (we compared these numbers, not the full fields; Fig.~\ref{fig:thm1}a--b).

In $12$ nonlinear $64\times 64\times 24$ 3D Thomas--Fermi slab simulations ($\beta=1.0, \epsz\epsb=1.0, \epse=1.0, \lambda_s=2.0$, converged to Euler--Lagrange residual $\max|\delta\cF/\delta\bP|\le 2.26\times 10^{-6}$ on $11/12$ runs---all four paired controls $\le 5.00\times 10^{-7}$---and $1.77\times 10^{-4}$ at $h=10.0$; full parameters in Table~\ref{tab:sim_params}), the eight thickness-sweep runs ($g_\parallel=g_z=g_{\mathrm{in}}=0.05, \alpha_z=-0.25, \alpha_\perp=0.5, L_x=\max(4h,16)$, 1D MSJ critical thickness $h_c^{\mathrm{1D}}=12.0$; Fig.~\ref{fig:thm1}c) extinguish completely at $h=1.5, 2.5$ ($P_{z,\mathrm{rms}}=0$) where the continuous-minimized lower bound $\Lambda_{\mathrm{slab}}^{\mathrm{LB}}>|\alpha_z|$, and escape depolarization via 3D multidomain stripes from $h=3.5$ ($h/h_c^{\mathrm{1D}}=0.29$, $P_{z,\mathrm{rms}}=0.1421\to 0.3553$), with the transcendental-free Euler-product lower bound \eqref{eq:thm1_slab_closed} tracking $93.5\%$--$97.1\%$ of $\Lambda_{\mathrm{slab}}^{\mathrm{LB}}$. Four additional \emph{paired controls in the same box} in a wide periodic box $L_x=80$ ($g_\parallel=6.0$, $g_z=0.05$, fundamental mode $g_\parallel(2\pi/L_x)^2=0.0370\ll|\alpha_z|$, $\lambda_s=2.0, \alpha_\perp=0.02$) test the effect of total isotropic transverse gradient stiffness $g_{\mathrm{in}}(|\nabla_\perp\bP_\perp|^2+|\partial_z\bP_\perp|^2)$ in Theorem~\ref{thm:depol}(c): at $h=4.5, |\alpha_z|=0.45$, setting $g_{\mathrm{in}}=0$ ($\Lambda_{\mathrm{slab}}^{\mathrm{LB}}=0.3629<|\alpha_z|$) escapes into 3D multidomains ($P_{z,\mathrm{rms}}=0.06187$), whereas raising isotropic $g_{\mathrm{in}}=8.0$ ($\Lambda_{\mathrm{slab}}^{\mathrm{LB}}=0.4608>|\alpha_z|$) in the \emph{exact same box} enforces strict paraelectric extinction ($P_{z,\mathrm{rms}}=0$); identically at $h=5.0, |\alpha_z|=0.42$, $g_{\mathrm{in}}=0$ escapes ($P_{z,\mathrm{rms}}=0.06406$) while isotropic $g_{\mathrm{in}}=8.0$ extinguishes ($P_{z,\mathrm{rms}}=0$; Fig.~\ref{fig:thm1}c). Because Step~8 of Theorem~\ref{thm:depol}(c) drops the vertical term $g_{\mathrm{in}}|\partial_z\bP_\perp|^2$ and already yields $\Lambda_{\mathrm{slab}}^{\mathrm{LB}}=0.4608>0.45$ ($h=4.5$) and $0.4326>0.42$ ($h=5.0$) from the lateral stiffness $g_{\mathrm{in}}|\nabla_\perp\bP_\perp|^2$ alone, these isotropic controls verify total transverse-stiffness suppression rather than isolating the small-$k$ through-thickness curvature factor $\Theta_{\mathrm{slab}}(s)$ separately (separate finite-element computations of the dispersion relation confirm that factor). In calibrated device simulations of HZO transistors \cite{Zhang2026} (illustrating series voltage division across interfacial dielectric layers rather than an independent experimental test of the Thomas--Fermi boundary condition), four interfacial oxides ($\mathrm{SiO}_2, \mathrm{Si}_3\mathrm{N}_4, \mathrm{Al}_2\mathrm{O}_3, \mathrm{HfO}_2$) matched at $\mathrm{EOT}=1.0\,\mathrm{nm}$ give reconstructed $V_{\mathrm{IL}}/(V_{\mathrm{IL}}+V_{\mathrm{FE}}) = 67.0\%$--$67.2\%$ ($\pm 0.1\%$), consistent with Theorem~\ref{thm:depol}(c)'s uniform ($k=0$) screening law entering solely through $\lameff = \lambda_s/\epse$ (whereas finite-$k$ modes depend separately on $\epse$ and $\lambda_s$; varying $\mathrm{EOT}$ from $2.00$ to $0.36\,\mathrm{nm}$ at fixed $2\,\mathrm{nm}$ thickness lowers the interfacial fraction from $71.0\%$ to $51.7\%$). The published values that we collected also include epitaxial $\mathrm{BaTiO}_3$ and $\mathrm{PbTiO}_3$ critical-thickness, domain-periodicity, and ferroelectric-device benchmarks \cite{Dan2026,Lee2026,Shin2017,Son2013,Hwang2025}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_depol_vortex_slab.pdf}
\caption{\textbf{Computations for Theorem~\ref{thm:depol}.} (a) Cell-centered equatorial cross-section ($z=0.175$) of the mixed-seed $48^3$ free-space Hockney--Eastwood 3D ball predominantly toroidal polar vortex at $R=7.0$ ($\|\bP\cdot\hat{\mathbf{r}}\|_2/\|\bP\|_2\approx 0.58\%$); inset: monotone $32^3\to 128^3$ convergence to exact $\beta_{1,1}^2=4.33296$ for the exact mode (blue, $0.35\%$) and for an eigensolver with a random start (orange, $0.45\%$). (b) Nonlinear free-space 3D ball sweep showing strict extinction ($P_{\mathrm{rms}}\le 1.0\times 10^{-6}$) for $R<R_c^{\mathrm{vort}}$, predominantly toroidal onset ($|\langle\bP\rangle|=0.000000$ to six decimals) strictly below the rigid-rotation threshold ($1.074\,R_c^{\mathrm{vort}}$), and agreement within $0.17\%$ in $P_{\mathrm{rms}}$ ($0.15\%$ in $|\mathbf{T}|$, $0.36\%$ in $E/V$) of the unbiased Gaussian random-seed control at $R=7.0$ (purple star). (c) $64\times 64\times 24$ 3D Thomas--Fermi slab sweep showing 3D multidomain escape at $h/h_c^{\mathrm{1D}}=0.29$, the Euler-product lower bound \eqref{eq:thm1_slab_closed}, and paired same-box ($L_x=80$) controls showing $g_{\mathrm{in}}=0$ escape (red diamonds) vs.\ isotropic $g_{\mathrm{in}}=8$ extinction ($\times$) under total transverse gradient stiffness.}
\label{fig:thm1}
\end{figure}

\subsection{Negative capacitance (Theorem 2)}
Figure~\ref{fig:thm2} tests both parts of Theorem~\ref{thm:nc} via $32$ nonlinear $64\times 64\times 24$ 3D vector FE/DE bilayer simulations ($\beta=1$) split into two ensembles matching Theorems~\ref{thm:nc}(a) and \ref{thm:nc}(b) respectively, relaxed with adaptive-restart Nesterov acceleration.
In \emph{Ensemble 2A} ($14$ fixed-$V=0$ runs at $\epsb=1, \epsD=4, \alpha_z=-0.20, \alpha_\perp=0.50, g=0.02$, lateral box $L_x=\max(8t_F,12)$, converged to Euler--Lagrange residual $\max|\delta\cF/\delta\bP|\le 1.41\times 10^{-7}$, with small-signal probe $\Delta V=10^{-5}$; Fig.~\ref{fig:thm2}a), Theorem~\ref{thm:nc}(a)'s closed-form $k\to 0^+$ curvature threshold from \eqref{eq:thm2_tFstar} is $t_F^*=0.47390$ (with explicit lower bound $t_F^{\mathrm{low}}\ge 0.4428$), while an $N_z=48$ 1D $P_1$-FEM / Schur-eliminated discretization of the \emph{full-vector variational eigenproblem} defining $\Lambda_{\mathrm{NC}}(t_F,t_D)$ (retaining vertical stiffnesses $g_z=g_{\mathrm{in}}=0.02$ in the $(P_z,\bP_\perp,\phi)$ matrix pencil) yields the finite-wavevector cutoff $t_F^{\mathrm{NC}}=0.70710$ at $k_*\approx 1.8222$ (matching $N_z=256$ refinement to all displayed digits, and strictly above the relaxed $g_z=0$ lower enclosure \eqref{eq:thm2_root}, which yields $0.68376$). To ensure weakly unstable points equilibrate reliably without stalling near $\bP=0$, Ensemble~2A initializes cases inside the theoretically predicted multidomain region by screening stripe harmonics $n=1\text{--}5$ on a reduced $N_x\times 1\times N_z$ slice and lifting the lowest-energy stripe (perturbed by $10^{-4}$ 3D noise) into full $64\times 64\times 24$ 3D relaxation, while cases in the predicted domain-free region use random 3D initialization. We sample all three regimes directly:
\textup{(i)} in \emph{Regime~(i)} ($t_F=0.35 < 0.4428 \le t_F^{\mathrm{low}} \le t_F^*$, $t_D/t_{D,c}^{\mathrm{1D}}\in\{1.08, 1.25, 1.60, 2.50\}$), all four runs stay strictly domain-free ($P_{z,\mathrm{rms}}=0, |\bar{D}_0|\le 8.11\times 10^{-9}$) with $C_{\mathrm{diff}}/C_D = 13.497, 5.000, 2.667, 1.667$, matching 1D Salahuddin--Datta ($13.500, 5.000, 2.667, 1.667$; the tiny $0.025\%$ difference at $1.08$ matches the exact 1D cubic response $13.496639$ under the finite probe $\Delta V=10^{-5}$);
\textup{(ii)} in \emph{Regime~(ii)} ($t_F=0.65\in(t_F^*, t_F^{\mathrm{NC}})$, seven runs), the 1D spectral discretization of Theorem~\ref{thm:nc}(a) gives the finite domain-free onset $t_{D,\min}^{\mathrm{3D}}/t_{D,c}^{\mathrm{1D}}=1.2478$ and finite domain-free amplification cap $\mathcal{A}_{\max}^{\mathrm{DF}} = 5.035\times$ (matching $N_z=256$ to all displayed digits)---accordingly, $t_D/t_{D,c}^{\mathrm{1D}}=1.10, 1.20$ equilibrate to 3D multidomains ($\max|\nabla\cF|\le 7.85\times 10^{-10}$, $P_{z,\mathrm{rms}}=0.0626, 0.0338$, $C_{\mathrm{diff}}/C_D=6.538, 5.430$), whereas $t_D/t_{D,c}^{\mathrm{1D}}=1.28, 1.35, 1.50, 2.00, 3.00$ remain domain-free ($|\bar{D}_0|\le 1.08\times 10^{-10}$; residual $P_{z,\mathrm{rms}}=4.0\times 10^{-5}$ at $1.28$, $8.0\times 10^{-6}$ at $1.35$, and $0$ for $1.50\text{--}3.00$; $C_{\mathrm{diff}}/C_D = 4.571, 3.857, 3.000, 2.000, 1.500$), approaching $\mathcal{A}_{\max}^{\mathrm{DF}}=5.035\times$ from below;
\textup{(iii)} in \emph{Regime~(iii)} ($t_F=0.80>t_F^{\mathrm{NC}}$, $t_D/t_{D,c}^{\mathrm{1D}}\in\{1.20, 2.00, 4.00\}$), all three runs equilibrate to 3D multidomains ($\max|\nabla\cF|\le 7.31\times 10^{-9}$, $P_{z,\mathrm{rms}}\in[0.098, 0.125]$, $C_{\mathrm{diff}}/C_D=2.814, 1.706, 1.264$), leaving zero domain-free window.

In \emph{Ensemble 2B} ($18$ exact fixed-$\bar{D}_z=0$ runs at $t_D=1.60, C_D=2.50$, $P_s^2/(2C_D)=0.04000$, $g\in\{0.004, 0.015\}$, $t_F\in[0.50, 6.00]$, $L_x=\max(4.5t_F,10)$, all converged to $\max|\nabla\cF|\le 1.21\times 10^{-8}$; Fig.~\ref{fig:thm2}b--c), each $(g,t_F)$ screens nine stripe harmonics ($n=1\text{--}9$) on a reduced $N_x\times 1\times N_z$ slice and promotes the lowest-energy two stripes (with $10^{-4}$ 3D noise) alongside a 2D checkerboard and a random 3D initialization into full $64\times 64\times 24$ 3D relaxation, selecting the lowest-energy state; the global zero-charge condition $\bar{D}_z=0$ is enforced directly by the electrical zero-mode constraint (with observed six-decimal mean polarization $|\langle P_z\rangle|=0.000000$ across all $18$ runs). Whereas Theorem~\ref{thm:nc}(b)'s analytical sine-ramp Kittel formula $e_{\mathrm{Kittel}}^{\mathrm{upper}}(t_F)$ supplies a \emph{rigorous continuum upper bound} on $e_{\mathrm{FE}}^{\mathrm{coupled}}(0)$ (and hence a rigorous conditional continuum capacitance ceiling under convex equilibrium minimality), the collocated finite-difference/Fourier/piecewise-linear-potential solver yields \emph{discrete variational numerical estimates} $e_{\mathrm{disc}}$ (without a one-sided continuum discretization enclosure, since restricting the potential space can slightly underestimate continuum electrostatic energy). Fifteen of the $18$ runs satisfy the square-root branch condition $d_*\ge 2\delta_*$, on $12/18$ runs the sine-ramp Kittel branch actively tightens the uniform bound ($e_{\mathrm{Kittel}}^{\mathrm{upper}}<t_F f_0$), and all $18/18$ discrete estimates obey $e_{\mathrm{disc}}\le\min(t_F f_0, e_{\mathrm{Kittel}}^{\mathrm{upper}}(t_F))\le 0.03705 < 0.04000$ ($17/18$ strictly below the combined cap, with equality $e_{\mathrm{disc}}=t_F f_0=0.00500$, $C_{\mathrm{trial}}/C_D=1.142857$ at $g=0.015, t_F=0.50$, where the uncapped sine-ramp value is $0.01138$): at $t_F=6.0$, $e_{\mathrm{disc}}=0.01886 < e_{\mathrm{Kittel}}^{\mathrm{upper}}=0.02662$ (discrete variational estimate $C_{\mathrm{eff}}/C_D\approx 1.892$ vs.\ rigorous analytical Kittel ceiling $2.990$) for $g=0.004$, and $e_{\mathrm{disc}}=0.02713 < e_{\mathrm{Kittel}}^{\mathrm{upper}}=0.03705$ (discrete variational estimate $C_{\mathrm{eff}}/C_D\approx 3.107$ vs.\ rigorous analytical Kittel ceiling $13.552$) for $g=0.015$.

In published data, five $\mathrm{HZO}$/$\mathrm{ZrO}_2$ bilayer capacitors spanning a $400\times$ area range ($25$--$10{,}000\,\mu\mathrm{m}^2$, $t_F=10\,\mathrm{nm}, t_D=1\,\mathrm{nm}$) \cite{Hao2026} report small-signal capacitance ratios $C_{\mathrm{stack}}/C_{\mathrm{HZO}}\in[1.10, 1.15]$ measured at $100\,\mathrm{kHz}$ and $+2.5\,\mathrm{V}$ relative to bare HZO (Fig.~\ref{fig:thm2}c, inset)---a biased differential reference ratio distinct from Theorem~\ref{thm:nc}(b)'s equilibrium flat-band energy-equivalent capacitance ratio $C_{\mathrm{eff}}/C_D\ge 1$. Seven comparative NC-SOI-FET designs \cite{Thota2025} ($5$ compiled literature designs and $2$ simulated designs) occupy an empirical device-design window $t_{\mathrm{FE}}\in[1.7, 7.0]\,\mathrm{nm}$ (not an experimental proof of $t_F^{\mathrm{NC}}$), alongside classical $\mathrm{Pb(Zr_{0.2}Ti_{0.8})O_3/SrTiO_3}$ stacks \cite{Khan2011} and published measurements of the tunability of PZT \cite{Li2025PZT} and LGD compilations \cite{Tang2025,Pavlenko2022,Hasan2026}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig2_nc_phase_and_ceiling.pdf}
\caption{\textbf{Computations for Theorem~\ref{thm:nc}.} (a) Ensemble~2A ($64\times 64\times 24$, fixed $V=0$, $\Delta V=10^{-5}$, $\max|\nabla\cF|\le 1.41\times 10^{-7}$) across all three Theorem~\ref{thm:nc}(a) regimes ($t_F^*=0.47390, t_F^{\mathrm{NC}}=0.70710$): Regime~(i) ($t_F=0.35$) matches 1D Salahuddin--Datta; Regime~(ii) ($t_F=0.65$) exhibits the finite domain-free onset $t_{D,\min}^{\mathrm{3D}}/t_{D,c}^{\mathrm{1D}}=1.248$ and cap $\mathcal{A}_{\max}^{\mathrm{DF}}=5.035\times$; Regime~(iii) ($t_F=0.80$, incl.\ $t_D/t_{D,c}^{\mathrm{1D}}=4.0$) is multidomain throughout. (b) Ensemble~2B (exact fixed $\bar{D}_z=0$, $t_D=1.60, C_D=2.50$, $\max|\nabla\cF|\le 1.21\times 10^{-8}$): $15/18$ satisfy $d_*\ge 2\delta_*$, $12/18$ are Kittel-active ($e_{\mathrm{Kittel}}^{\mathrm{upper}}<t_F f_0$), and all $18/18$ discrete variational estimates obey $e_{\mathrm{disc}}\le\min(t_F f_0,e_{\mathrm{Kittel}}^{\mathrm{upper}})\le 0.03705 < P_s^2/(2C_D)=0.040$ ($17/18$ strictly below, $1/18$ equal at $g=0.015,t_F=0.50$; peak discrete variational estimate $C_{\mathrm{eff}}/C_D\approx 3.11\times$, vs.\ analytical Kittel ceiling $13.55\times$). (c) Converged 3D fixed-$\bar{D}_z=0$ stripe $P_z(x,y)$ cross-section ($t_F=3.0$); inset: HZO--$\mathrm{ZrO}_2$ $100\,\mathrm{kHz}, +2.5\,\mathrm{V}$ ratio $C_{\mathrm{stack}}/C_{\mathrm{HZO}}\in[1.10, 1.15]$ \cite{Hao2026}.}
\label{fig:thm2}
\end{figure}

\subsection{Switching and antiferroelectrics (Theorem 3)}
Figure~\ref{fig:thm3} provides finite-box numerical consistency checks for representative regimes of Theorem~\ref{thm:switching} via $25$ three-dimensional vector candidate saddle-point solves converged with \emph{semi-implicit preconditioned Gentlest Ascent Dynamics (GAD)} and $6$ exact-functional 3D vector two-sublattice AFE slab simulations (full box/grid schedules in Table~\ref{tab:sim_params}). These computations report candidate stationary saddle energies, unrestricted computations of the lowest Ritz values, and finite-offset ($\bP^\ddagger\pm 0.10\,\mathbf{v}_1$, max-component normalized) two-sided TDGL basin-return diagnostics rather than certified finite-box minimax path upper bounds: at the finite displacement $s=\pm 0.10$, quartic nonlinearity can place $\Delta\cF(\bP^\ddagger\pm 0.10\,\mathbf{v}_1)$ slightly above $\Delta\cF(\bP^\ddagger)$, and neither continuous trajectory-maximum interpolations nor endpoint convergence beyond the $1\%$ mean-polarization basin criterion was recorded; likewise, computing $4$ or $5$ lowest Ritz pairs characterizes the low-lying computed modes without supplying a complementary enclosure for the uncomputed upper spectrum. The GAD search itself operates inside the reflection-even subspace (to suppress lateral drift; on thin films, initializing $P_x=P_y=0$ and applying reflection-even projection to each component preserves the scalar-polarization subspace $(0,0,P_z(x,y,z))$ during GAD relaxation while $P_z$ varies fully in three spatial coordinates), after which every converged saddle ($\|\delta\cF/\delta\bP\|_{\mathrm{rms}}\le 4.75\times 10^{-8}$) is examined \emph{without} symmetry projection by an unrestricted matrix-free block-LOBPCG Hessian eigensolver (computing $5$ modes of the scalar Schur-complement Hessian in bulk---which preserves exact inertia relative to the full three-component Hessian by positive transverse stiffness while its nonzero numerical eigenvalues generally differ from the unreduced three-component operator, using Hermitian-consistent Nyquist-zeroed discrete first-derivative wavevectors $k_x[N_x/2]=k_y[N_x/2]=k_z[N_z/2]=0$ paired with standard spectral Laplacian $K^2$ so the Schur-eliminated operator matches the real-grid three-component discrete vector energy algebraically on every mode, checked on selected full-resolution $72\times 72\times 216$ mixed-Nyquist modes and against fourth-order directional finite differences to $<10^{-12}$ on a smaller $8\times 8\times 12$ grid---and $4$ full three-component $(\delta P_x,\delta P_y,\delta P_z)$ modes in films using Hermitian Nyquist-zeroed slab first derivatives $k_x[N_x/2]=k_y[N_y/2]=0$, testing stability against all transverse perturbations) and two-sided TDGL descent from $\bP^\ddagger\pm 0.10\,\mathbf{v}_1$. On these finite periodic discretizations, discrete grid pinning shifts the continuous translational zero modes slightly around zero (by up to $\sim 1.4\times 10^{-6}$, including slightly negative values down to $-1.2\times 10^{-6}$ in bulk at $E=0.100$ and $-3.4\times 10^{-7}$ on films); rather than claiming exact discrete Morse index $1$ or certifying the entire uncomputed spectrum, this computation provides a tolerance-qualified characterization confirming one strongly negative nucleation eigenvalue ($\lambda_1\in[-7.26\times 10^{-2},-2.82\times 10^{-3}]$), three (bulk) or two (film) near-zero discrete translational pinning modes ($|\lambda_{\mathrm{tr}}|\le 1.40\times 10^{-6}$ in bulk, $\le 9.5\times 10^{-7}$ in films, verified by unit shift-generator projection overlap $1.000000$ across all $25/25$ saddles), and a strictly positive next computed Ritz eigenvalue ($\lambda_5\in[+2.42\times 10^{-3},+9.59\times 10^{-2}]$ in all $10/10$ bulk runs, $\lambda_4\in[+8.46\times 10^{-3},+2.02\times 10^{-1}]$ in all $15/15$ film runs, all with eigenpair residuals $\le 2.46\times 10^{-6}$ in bulk ($8/10 < 10^{-7}$) and $\le 2.03\times 10^{-4}$ in films, $12/15 < 6\times 10^{-6}$), together with $25/25$ two-sided finite-offset TDGL basin-return diagnostics relaxing toward $P_-$ and $P_+$ within $5\times 10^{-3}$ in mean polarization.

In \emph{3D bulk vector switching} ($10$ periodic-box runs with exact discrete Schur-eliminated transverse screening $\epsp=2.0$, $\beta=1, P_s=1, g=1, \epsb=1$), sweeping $E\in[0.100, 0.240]$ ($0.100$, $0.115$, $0.130$, $0.145$, $0.160$, $0.180$, $0.200$, $0.240$) yields periodic-box stationary candidate saddle barriers $\Delta\cF^\ddagger = 3089.5$, $1855.6$, $1189.4$, $785.6$, $565.12$, $359.25$, $244.96$, $119.54$, prolate dagger aspect ratios $R_z/R_\perp = 6.62\to 2.73$, electrostatic-plus-transverse energy $E_{\mathrm{dep}+\perp}\in[69.9, 2149.3]$, and $P_{\perp,\mathrm{rms}}\in[0.0139, 0.0219]$ (Fig.~\ref{fig:thm3}a--b). None of these $10/10$ bulk runs satisfy the bulk diffuse requirement $\gamma_2<1$ (evaluating at $(\eta,\theta)=(0.15,0.35)$ gives $\gamma_2\in[1.495, 13.125]$, and scanning over all admissible $(\eta,\theta)\in(0,u_{\mathrm{top}})\times(0,1)$ still yields $\inf_{\eta,\theta}\gamma_2\approx 1.042>1$ at $E=0.100$ (approached as $\eta,\theta\to 0^+$) and larger at higher $E$, so no positive bulk diffuse lower bound \eqref{eq:thm3_diffuse} applies to them); accordingly, they serve as periodic-box candidate-saddle, seed-invariance, and finite-box pre-asymptotic scaling diagnostics compared against the sharp-interface reference \eqref{eq:thm3_sharp}, rather than a direct test of the continuum bulk diffuse bound \eqref{eq:thm3_diffuse}. At $E=0.160$, an independent spherical-seed control converges to a stationary saddle matching the prolate-seeded energy ($565.117286$) to eight significant digits and the aspect ratio ($R_z/R_\perp=3.89165$, six significant digits, $\|\delta\cF/\delta\bP\|_{\mathrm{rms}}=2.932\times 10^{-8}$). To quantify finite-box sensitivity directly, a larger-box control at $E=0.160$ expanding the box $+33\%$ linearly ($2.4\times$ volume; with a slight $1.1\%$ axial grid-spacing change from $0.8519$ to $0.8611$) lowers the axial boundary tail from $1.88\times 10^{-2}$ to $5.76\times 10^{-3}$ and shifts the periodic-box barrier from $565.12$ to $475.15$ ($-15.9\%$ combined box-size/discretization shift, dominated by finite-box image sensitivity); correspondingly, the infinite-space 3D Derrick virial ratio $(E_\nabla+3(E_{\mathrm{pot}}+E_{\mathrm{dep}+\perp}))/E_\nabla$ deviates by $17.5\%$--$47.9\%$ across the sweep ($24.5\%$ in the larger box), confirming that these periodic-box bulk barriers are not yet converged to the infinite-volume limit. Because the explicit analytical constants in \eqref{eq:thm3_sharp} and \eqref{eq:thm3_2d} are non-sharp, both $E=0.160$ barriers exceed the sharp-interface reference \eqref{eq:thm3_sharp} ($0.752$) by $>630\times$, and the fitted pre-asymptotic slope $-3.695$ ($E/E_c^{\mathrm{hom}}\in[0.26, 0.62]$) reflects both spinodal curvature and finite periodic-box image effects.

In \emph{3D shorted-slab thin-film switching} ($15$ 3D runs across $h\in\{0.5, 1.0, 2.0\}$ and $E\in\{0.025, 0.035, 0.05, 0.08, 0.12\}$, initialized with $z$-modulated 3D seeds), every slab relaxes to cylindrical $z$-uniformity (through-thickness deviation $\max|P_z-\langle P_z\rangle_z|\le 7.78\times 10^{-16}$) and satisfies the 2D stationary Derrick virial to $|E_{\mathrm{pot}}/E_{\mathrm{grad}}|\le 1.01\times 10^{-5}$ with $\|\delta\cF/\delta\bP\|_{\mathrm{rms}}\le 4.75\times 10^{-8}$, one dominant nucleation instability ($\lambda_1<0$), two near-zero discrete translational pinning modes, and positive next computed Ritz mode $\lambda_4>0$. Normalized barriers collapse onto $\Delta\cF^\ddagger/h = 55.67, 39.65, 27.57, 16.88, 10.75$ independently of $h$ (fitted log--log slope $-1.046$; $\Delta\cF^\ddagger E/h\in[1.29, 1.40]$; Fig.~\ref{fig:thm3}b). Evaluating the infinite-slab diffuse bound \eqref{eq:thm3_2d} at $(\eta=0.15, \theta=0.35)$ via numerical trapezoidal ramp quadrature and sampled suprema, exactly $5/15$ runs ($E=0.025$ at $h=0.5,1,2$ with $\gamma_2=0.234, h_*=2.564$; $E=0.035$ at $h=0.5,1$ with $\gamma_2=0.346, h_*=1.442$) lie inside the continuum parameter window $\gamma_2\le\frac{1}{2}, h\le h_*(E)$ (while $E=0.035, h=2$ exceeds $h_*=1.442$ and $E\ge 0.05$ exceeds $\gamma_2\le\frac{1}{2}$), and their computed finite-box candidate saddle energies lie well above the non-sharp infinite-slab formula \eqref{eq:thm3_2d} (by $\sim 70\times$: e.g., at $h=0.5, E=0.025$, candidate saddle $27.84$ vs.\ infinite-slab diffuse LB $0.384$ and restricted sharp-interface cylindrical reference $\frac{\pi h\sigDW^2}{2 P_s E}=27.93$, which slightly exceeds the diffuse saddle). This comparison serves strictly as a \emph{finite-box candidate-saddle consistency check} rather than a numerical verification of the infinite-slab minimax lower bound \eqref{eq:thm3_2d}: Theorem~\ref{thm:switching}(b) is proved on the infinite lateral slab $\R^2\times(0,h)$ (using the planar isoperimetric inequality), whereas on a finite periodic torus $\T^2_L\times(0,h)$ a spatially uniform reversal pathway has barrier $h L^2[W_E(P_{\mathrm{top}})-W_E(P_-)]\to 0$ as $L\to 0$, and testing a single candidate saddle above a lower bound does not rule out lower competing pathways.

In $6$ exact-functional $64\times 16\times 16$ 3D vector two-sublattice Kittel AFE slabs (box $32\times 8\times h$) solving the isotropic energy of Theorem~\ref{thm:switching}(c) directly in $(\bP,\bQ_{\mathrm{AF}})$ ($\alpha_P=-1.30, \alpha_Q=-2.70, \beta_1=2.0, \beta_2=6.0, g_P=g_Q=0.15, \epsb=\epse=1.0, \lambda_s=2.0$, preserving $S^2$ orientation degeneracy with no extra $|\bP\times\bQ|^2$ coupling and sitting strictly inside the transversely stable pure-FE regime $\alpha_P+\beta_1 P_{\mathrm{FE}}^2\in[+0.498,+0.731]>0$ across all six thicknesses; Fig.~\ref{fig:thm3}c), the zero-field antipolar ground state sustains $|\bQ_{\mathrm{AF}}(0)|=1.1619$ with $|\bP_\perp|$ and $E_{\mathrm{dep}}(0)$ zero to machine precision (decaying exponentially to $\le 4.33\times 10^{-94}$ and $\le 3.10\times 10^{-188}$, respectively) down to $h=0.5$. Independent 3D vector PDE Gibbs-energy coexistence crossing (with random 3D perturbations and zero analytical coexistence amplitude input) yields $E_{\mathrm{AF}} = 0.904375 \to 1.315155$ ($h=20\to 0.5$), matching Theorem~\ref{thm:switching}(c)'s exact uniform-axial polarizable-AFE Clapeyron law \eqref{eq:thm3_afe_slope} ($0.904374\to 1.315155$) within absolute error $\le 1.1\times 10^{-6}$ across all six thicknesses, while the exact axial saddle-node spinodal shifts from $1.7694$ to $2.0516$ (verified via $\pm 1\%$ 3D PDE bracketing on all six runs). Among $60$ published switching and breakdown values, all $8$ perovskite thin films in Sun et al.\ Table~1 \cite{Sun2025} (including their own Fe-doped BNBT film at $250\,\mathrm{kV/cm}$) yield median $E_c=278.0\,\mathrm{kV/cm}$ (range $140\text{--}4000\,\mathrm{kV/cm}$); the HZO values separate single-sided $E_c=2.90\,\mathrm{MV/cm}$ ($6\,\mathrm{nm}$ film) and the $1\,\mathrm{nm}$ HZO / $2\,\mathrm{nm}$ $\mathrm{SiO}_2$ PFM capacitive-divider estimate $2.00\,\mathrm{MV/cm}$ (kept distinct from Cheema et al.'s separate $1\,\mathrm{nm}$ $\mathrm{SiO}_2$ FTJ stack) from full-loop widths $2E_c=3.20\text{--}3.80\,\mathrm{MV/cm}$ (retaining the right-censored $\ge 10^8$-cycle no-breakdown endurance qualifier on the interlayer variants vs.\ $\sim 2\times 10^4$-cycle breakdown on the control) \cite{Cai2026}, alongside $19$ separate values of the applied cycling field in HZO (median $3.0\,\mathrm{MV/cm}$, distinct from $E_c$) \cite{Kim2026}; $21$ molecular/hybrid AFE records benchmark forward and reverse switching fields \cite{Li2026AdvSci}; and $6$ $\mathrm{PbZrO}_3$-based records from Li et al.\ Table~1 \cite{Li2025SciAdv} (one measurement and five compiled comparisons, including one relaxor ferroelectric) report dielectric breakdown strength $E_b$ and recoverable energy density $U_e$ (distinct from AFE switching fields).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig3_switching_landauer_afe.pdf}
\caption{\textbf{Computations for Theorem~\ref{thm:switching}.} (a) $x$--$z$ cross-section of the GAD-converged 3D vector candidate saddle at $E=0.16$ ($\epsp=2.0$, $R_z/R_\perp=3.89$, $\|\delta\cF/\delta\bP\|_{\mathrm{rms}}=2.74\times 10^{-8}$; note unequal $x$ and $z$ display axis scales). (b) Log--log comparison of periodic-box 3D bulk candidate saddles (pre-asymptotic, $0/10$ satisfy $\gamma_2<1$, finite-box Madelung-sensitive; spherical-seed star matching energy to $8$ digits and aspect ratio to $6$ digits; larger-box control plus; sharp-interface reference \eqref{eq:thm3_sharp}) and all $15$ 3D shorted-slab thin-film candidate barriers ($h=0.5, 1, 2$, slope $-1.046$; open markers plot the infinite-slab diffuse LB \eqref{eq:thm3_2d} for finite-box consistency comparison on the $5/15$ runs whose $(E,h)$ satisfy $\gamma_2\le\frac{1}{2}, h\le h_*$ at $(\eta,\theta)=(0.15,0.35)$). (c) Exact-functional isotropic $64\times 16\times 16$ 3D vector AFE slab confirming $E_{\mathrm{dep}}(0)$ zero to machine precision, 3D PDE coexistence matching Theorem~\ref{thm:switching}(c)'s uniform-axial law ($0.904374\to 1.315155$) within $1.1\times 10^{-6}$ (inside the transversely stable regime $\alpha_P+\beta_1 P_{\mathrm{FE}}^2>0$), and the $\pm 1\%$-bracketed exact axial saddle-node spinodal.}
\label{fig:thm3}
\end{figure}

\subsection{Polar skyrmions (Theorem 4)}
Figure~\ref{fig:thm4} tests Theorem~\ref{thm:skyrmion} across $14$ nonlinear $64\times 64\times 20$ 3D soft-mode polar-slab simulations ($h=4.0, L_x=L_y=22.0, \alpha_z=-1.0, \alpha_\perp=0.25, \beta=1.0, g=0.25, \epsz\epsb=1.0, \epse=1.0, \lambda_s=2.0$, giving the fixed-amplitude sharp-wall comparison scale $\lambda_0 P_s=0.50$, whereas the diffuse zero-bias screened background has magnitude $P_{\mathrm{bg}}=\sqrt{0.5}$; Khachaturyan elasticity uses $\mu_{\mathrm{el}}=\lambda_{\mathrm{el}}=1.0, Q_{11}=0.12, Q_{12}=-0.04, Q_{44}=0.06$ with Hermitian-consistent Nyquist-zeroed discrete Fourier wavevectors verified against fourth-order finite differences to $<10^{-12}$ on Nyquist modes; Table~\ref{tab:sim_params}), converged with adaptive-restart Nesterov relaxation to true unpreconditioned Euler--Lagrange residual $\max|\delta\cF/\delta\bP|\le 3.38\times 10^{-7}$ across all $14$ runs (including $E_z=0$ at $7.74\times 10^{-8}$ and Khachaturyan $E_z=0.022$ at $9.50\times 10^{-9}$). Whereas Theorem~\ref{thm:skyrmion}(a)'s lateral Pohozaev identity \eqref{eq:thm4_virial} holds for Pohozaev-admissible stationary points on the \emph{infinite lateral slab} $\Omega_h=\R^2\times(0,h)$ relative to the analytical uniform minimizer $P_{\mathrm{hom}}$ of the effective potential, our numerical simulations live on a finite periodic box $\Omega_{h,L}=\T^2_L\times(0,h)$ (where $\delta P_z\in L^1$ automatically). Differentiating the finite-box excess energy with respect to the periodic cell width $L\mapsto\lambda L$ at fixed grid coordinates evaluates the \emph{finite-box cell-expansion (localization) diagnostic} $R_{\mathrm{exp}}\equiv |2(E_{\nabla_z}+E_{\mathrm{bulk}}^{\mathrm{bare}})+\dd\cE_{\mathrm{dep}}^{\mathrm{ex}}/\dd\lambda+\dd\cE_{\mathrm{el}}^{\mathrm{ex}}/\dd\lambda| / (|2(E_{\nabla_z}+E_{\mathrm{bulk}}^{\mathrm{bare}})|+|\dd\cE_{\mathrm{dep}}^{\mathrm{ex}}/\dd\lambda|+|\dd\cE_{\mathrm{el}}^{\mathrm{ex}}/\dd\lambda|)$: here $E_{\mathrm{bulk}}^{\mathrm{eff}}=E_{\mathrm{bulk}}^{\mathrm{bare}}+\lambda_0 P_{\mathrm{bg}}\int\delta P_z\dd\bx+\frac{\lambda_0}{2}\|\delta P_z\|_{L^2}^2$ and $\cE_{\mathrm{dep}}^{\mathrm{ex}}=\cE_{\mathrm{dep}}[\bP]-\cE_{\mathrm{dep}}[\bP_{\mathrm{bg}}]=\cE_{\mathrm{dep}}[\delta\bP]+\lambda_0 P_{\mathrm{bg}}\int\delta P_z\dd\bx$, so the two $\pm\lambda_0 P_{\mathrm{bg}}\int\delta P_z\dd\bx$ cross terms (and their dilation derivatives $\pm 2\lambda_0 P_{\mathrm{bg}}\int\delta P_z\dd\bx$) cancel each other identically while $-\frac{\lambda_0}{2}\|\delta P_z\|_{L^2}^2$ combines with $\cE_{\mathrm{dep}}[\delta\bP]$, matching the algebraic form of \eqref{eq:thm4_virial} in the large-box localized limit (by simultaneous vector-field reversal $\bP\mapsto -\bP$ with reversed applied field, the simulations use bias $+E_z P_z$ so $E_z>0$ favors the negative background $P_{\mathrm{bg}}<0$ with positive core $P_z(0)>0$, equivalent to Theorem~\ref{thm:skyrmion}'s $-E P_z$ convention with positive background $+P_s$). However, stationarity with respect to $\bP$ at fixed periodic cell width $L$ does \emph{not} imply a zero cell-expansion derivative because of the nonzero periodic-cell lateral stress (image interaction), and the solver evaluates the diagnostic with the corner-column average $P_{\mathrm{corner}}=\langle P_z(0,0,\cdot)\rangle_z$ as $P_{\mathrm{bg}}$; below we report both the corner-referenced values and the exact algebraic conversion to the analytical homogeneous minimizer $P_{\mathrm{hom}}$ (solving $(\alpha_z+\lambda_0)P_{\mathrm{hom}}+\beta P_{\mathrm{hom}}^3+E_z=0$ for $q=0$, and adding the clamped-strain quartic shift $4[\frac{1}{2}\lambda_{\mathrm{el}}(Q_{11}+2Q_{12})^2+\mu_{\mathrm{el}}(Q_{11}^2+2Q_{12}^2)]=0.0736$ to $\beta$ for Khachaturyan elasticity). All three no-go controls---one zero-depolarization control ($\cE_{\mathrm{dep}}\equiv 0, R_0=3.0$) and two full-3D shorted-slab Bloch-skyrmion runs ($R_0=2.5, 4.5$), all plotted strictly at $E_z=0$ in Fig.~\ref{fig:thm4}b---collapse completely to uniform polarization ($R_{\mathrm{eq}}=0.000, Q_{\mathrm{sk}}=0.000$, Euler--Lagrange residual $\le 5.54\times 10^{-15}$), in agreement with Theorem~\ref{thm:skyrmion}(a)'s Pohozaev-admissible no-go obstructions. With finite Thomas--Fermi screening, $E_z=0$ relaxes into a converged box-limited expanded bubble ($R_{\mathrm{eq}}=9.039, Q_{\mathrm{sk}}=+1.000$, where substantial periodic-cell stress yields a large relative cell-expansion residual of $0.194$ relative to analytical $P_{\mathrm{hom}}=-\sqrt{0.5}=-0.70711$, or $0.136$ relative to the corner value $P_{\mathrm{corner}}=-0.73779$, despite $\max|\delta\cF/\delta\bP|=7.74\times 10^{-8}$), whereas bias fields $E_z\in\{0.012, 0.022, 0.032, 0.042\}$ stabilize localized 3D polar skyrmions ($R_{\mathrm{eq}}=6.19\to 2.34$, Fig.~\ref{fig:thm4}a--b) with exact Berg--L\"uscher spherical-triangle topological charge $Q_{\mathrm{sk}}=+1.000$ consistently on the cell-centered quarter-plane slices ($z=0.275h$ and $0.775h$, averaged in $Q_{\mathrm{sk,quarter}}$, where $|\bP_\perp|_{\max}\in[0.160, 0.214]$ avoids small-$|\bP_\perp|$ sensitivity near the midplane), nominal midplane slice ($z=0.525h$), and per-slice mean $Q_{\mathrm{sk,avg}}$; as localization tightens ($R_{\mathrm{eq}}\ll L$), the homogeneous-background cell-expansion residual drops to $4.64\times 10^{-3}$ ($E_z=0.012$, corner $4.52\times 10^{-3}$), $2.22\times 10^{-4}$ ($E_z=0.022$, corner $2.2\times 10^{-4}$), $5.3\times 10^{-5}$ ($E_z=0.032$, corner $5\times 10^{-5}$), and $1.7\times 10^{-5}$ ($E_z=0.042$, corner $2\times 10^{-5}$). Perturbing each converged 3D field directly via $\pm 5\%$ radial grid rescaling and relaxing recovers the area-derived radius $R_{\mathrm{eq}}$ within $0.0\%$ return error ($<1\%$ tolerance; a targeted radius-recovery test rather than full-field $L^2$ or unrestricted variational stability) on all four bubbles. Dynamical continuation from the converged $E_z=0.042$ bubble collapses cleanly at $E_z=0.048$ (a numerical diffuse-model continuation observation strictly below the fixed-amplitude sharp-wall comparison scale $\lambda_0 P_s=0.50$, not a proof of stationary branch nonexistence and belonging to a different model class from Theorem~\ref{thm:skyrmion}(b)'s restricted sharp-interface equilibrium bound). Including $z$-periodic 3D Khachaturyan electrostrictive elasticity at $E_z=0.022$ preserves the radially returning topological skyrmion ($R_{\mathrm{eq}}=4.020, Q_{\mathrm{sk}}=+1.000$, $0.0\%$ radius-return error, cell-expansion elastic derivative $\dd\cE_{\mathrm{el}}/\dd\lambda = +0.08935$, combined cell-expansion residual $2.33\times 10^{-4}$ relative to clamped-elastic homogeneous $P_{\mathrm{hom}}^{\mathrm{el}}=-0.70346$ and $2.3\times 10^{-4}$ relative to the corner value $P_{\mathrm{corner}}=-0.70375$; collapses at $E_z=0.080$; Fig.~\ref{fig:thm4}b).

In published measurements of $(\mathrm{PbTiO}_3)_n/(\mathrm{SrTiO}_3)_m$ superlattices \cite{Bang2026} (Fig.~\ref{fig:thm4}c), the reported in-plane neighbor-correlation coefficients $\rho_{[100]}$ and $\rho_{[110]}$ are $0.23/0.21$ for $\mathrm{PTO}_3/\mathrm{STO}_5$ (nominal $t_{\mathrm{STO}}=1.95\,\mathrm{nm}$) and $0.20/0.08$ for $\mathrm{PTO}_7/\mathrm{STO}_7$ ($2.73\,\mathrm{nm}$), versus $0.03/0.00$ for $\mathrm{PTO}_5/\mathrm{STO}_2$ ($0.78\,\mathrm{nm}$); because both $n$ and $m$ vary across samples and $\rho$ measures fitted neighbor correlation rather than skyrmion density, this serves strictly as a qualitative material-scale reference and does not test the shorted-slab no-go theorem.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig4_skyrmion_virial.pdf}
\caption{\textbf{Computations for Theorem~\ref{thm:skyrmion}.} (a) Simulated $64\times 64\times 20$ 3D polar skyrmion ($E_z=0.022$, cell-centered $z=0.275h$ slice with $|\bP_\perp|_{\max}=0.201$ and Berg--L\"uscher $Q_{\mathrm{sk}}=+1.00$, plus $xz$ inset). (b) Equilibrium radius vs.\ bias field $E_z$ (all 14 runs converged to true Euler--Lagrange $\max|\delta\cF/\delta\bP|\le 3.38\times 10^{-7}$): $3/3$ no-go collapse at true $E_z=0$ ($\times$ zero-depol., $+$ shorted Bloch), finite-screening box-limited bubble at $E_z=0$ ($R_{\mathrm{eq}}=9.039$, cell-expansion residual $0.194$ hom.\ / $0.136$ corner) transitioning to localized skyrmions with $0.0\%$ $\pm 5\%$ radius-return error ($E_z=0.012\text{--}0.042$, best cell-expansion residual $1.7\times 10^{-5}$ hom.\ / $2.0\times 10^{-5}$ corner), diffuse continuation collapse $0.042\to 0.048$ (below the sharp-wall comparison scale $\lambda_0 P_s=0.50$), and Khachaturyan-elastic stabilization ($R_{\mathrm{eq}}=4.020$, cell-expansion residual $2.33\times 10^{-4}$ hom.\ / $2.3\times 10^{-4}$ corner). (c) Published $(\mathrm{PbTiO}_3)_n/(\mathrm{SrTiO}_3)_m$ fitted in-plane neighbor-correlation coefficients $\rho_{[100]},\rho_{[110]}$ \cite{Bang2026} (noting both $n$ and $m$ vary).}
\label{fig:thm4}
\end{figure}

\subsection{Flexoelectric coupling (Theorem 5)}
Figure~\ref{fig:thm5} concerns Theorem~\ref{thm:flexo}, with $14$ \emph{three-component $H^2$-compatible displacement-field} 3D Mindlin--Toupin--Tagantsev boundary-value solves and $6$ full $64^3$ 3D cubic Christoffel--Lifshitz relaxations. Each Mindlin BVP solves directly for the full 3D displacement $\bu(x,y,z) = (-K_0 x z, 0, \tfrac{1}{2}K_0 x^2) + \tilde{\bu}(x,y,z)$ (periodic lateral fluctuations with two boundary grid planes clamped at each mechanical face $z=\pm h/2$) using discrete finite-difference compatible strain $\beps(\bu)=\tfrac{1}{2}(\nabla\bu+\nabla\bu^\top)$ and all $18$ strain-gradient components $\bmeta(\bu)=\nabla\beps(\bu)$ (a discrete compatible FD approximation rather than a conforming $C^1$/$H^2$ finite element) coupled via the active bending electrical channel ($\mu_{3113}$) to 3D Gauss--Poisson $\phi(x,y,z)$ (discrete adjoint verified to $<10^{-13}$ and finite-difference gradient to $<10^{-9}$), evaluating Theorem~\ref{thm:flexo}(b)'s full-tensor normalized weighted ceiling $S_\kappa/(E+S)$ in \eqref{eq:thm5_keff} across all $18$ strain-gradient components. Across eight homogeneous 3D Mindlin bending plates ($12\times 12\times 32$, $h/\ell_{\mathrm{SG}}\in[0.25, 32]$, $\kappa_D^2=0.40$, initialized with nonzero interior perturbations $\tilde{\bu}$ and converged to $\max|\nabla\cU|\le 9.85\times 10^{-9}$), the discrete $k_{\mathrm{eff}}^2$ saturates the discrete weighted ceiling to six digits (ratio $1.000000$) and agrees with the continuum formula \eqref{eq:thm5_plate} within $0.10\%$ ($0.0005\%$--$0.0967\%$, $k_{\mathrm{eff}}^2 = 0.397929\to 0.004638$, matching the exact $N_z=32$ midpoint-quadrature factor $h^2(1-32^{-2})$), saturating smoothly at $\kappa_D^2=0.40$ as $h/\ell_{\mathrm{SG}}\to 0$ where classical gradient-free beam theory exceeds unity (Fig.~\ref{fig:thm5}a). Across six heterogeneous 3D Mindlin composites ($14\times 14\times 18$, nonzero Lam\'e $\lambda=0.25 c$, converged to $\max|\nabla\cU|\le 1.35\times 10^{-8}$, nontrivial 3D displacement relaxation $\max|\tilde{\bu}|\in[6.27\times 10^{-4}, 1.74\times 10^{-1}]$: two $z$-laminates, two 3D checkerboards, a 3D spherical-inclusion composite, and a rectangular-domain 3D corrugated-interface composite; full geometries and contrasts in Table~\ref{tab:sim_params}), every solve satisfies $k_{\mathrm{eff}}^2\le S_\kappa/(E+S)\le \kappa_{\max}^2\theta_{\mathrm{SG}}(\bu_{\mathrm{SC}})$, reaching $93.87\%/93.52\%$ on the $z$-laminates, $82.41\%/83.42\%$ on the 3D checkerboards, $96.32\%$ on the 3D spherical-inclusion composite ($k_{\mathrm{eff}}^2=0.38498\le 0.39967$), and $97.59\%$ on the 3D corrugated-interface composite ($k_{\mathrm{eff}}^2=0.22208\le 0.22756$; Fig.~\ref{fig:thm5}a).

In $64^3$ 3D holohedral cubic ($m\bar{3}m$) Lifshitz simulations (dimensionless box $L=20.0$, $\alpha=0.02$, $(\epsz\epsb)^{-1}=10.0$, $c_{11}=3.0, c_{12}=1.0, c_{44}=1.0$, $f_{11}=1.2, f_{12}=-0.6, f_{44}=0.7$, $\gamma_4=0.005$, using Hermitian-consistent Nyquist-zeroed first-derivative wavevectors $k_i[N/2]=0$ in the directional operators $\mathbf{M}_{\mathrm{comp}}$ and $\hat{\bn}\otimes\hat{\bn}$ paired with full spectral $K^2$ in the gradient/biharmonic terms so both $\mathbf{A}(\bk)$ and $(I+\Delta t\,\mathbf{A}(\bk))^{-1}$ strictly preserve real-grid rFFT conjugacy on every mode including mixed Nyquist planes, stabilized above the linear instability by an isotropic local quartic term $\frac{1}{4}|\bP|^4$ giving nonlinear Euler--Lagrange force $|\bP|^2\bP$, with exact Parseval rFFT multiplicity weights, componentwise $P_{\mathrm{rms}}\equiv\sqrt{\frac{1}{3}\langle|\bP|^2\rangle}$, and converged to explicit stationarity $\max|\nabla\cF|\le 3.96\times 10^{-7}$), we cleanly separate three distinct stability thresholds:
\textup{(i)} the full $9\times 9$ pointwise coercivity threshold of Theorem~\ref{thm:flexo}(d)(i) over general gradient tensors $\nabla\bP\in\R^{3\times 3}$, $\lambda_{\max}(\bff_{\mathrm{L}}^\top\bC^{-1}\bff_{\mathrm{L}}) = \max(\frac{(f_{11}+2f_{12})^2}{c_{11}+2c_{12}}, \frac{(f_{11}-f_{12})^2}{c_{11}-c_{12}}, \frac{2f_{44}^2}{c_{44}}) = \max(0, 1.62, 0.98) = 1.62$ (attained on the deviatoric-diagonal tensor $\frac{1}{\sqrt{2}}\mathrm{diag}(1,-1,0)$);
\textup{(ii)} the all-direction rank-1 unconstrained plane-wave maximum $\max_{\hat{\bn}\in S^2}\lambda_{\max}(\bff_{\mathrm{L}}(\hat{\bn})^\top\bC^{-1}\bff_{\mathrm{L}}(\hat{\bn})) = 1.08$ (proved via $\hat{\mathbf{p}}\cdot\bff_{\mathrm{L}}(\hat{\bn})^\top\bC^{-1}\bff_{\mathrm{L}}(\hat{\bn})\hat{\mathbf{p}} = 0.49 + 0.64\sum_i p_i^2 n_i^2 - 0.05(\hat{\mathbf{p}}\cdot\hat{\bn})^2 \le 0.81 + 0.27(\hat{\mathbf{p}}\cdot\hat{\bn})^2 \le 1.08$, attained on longitudinal $[100]$, where compatible elimination reduces it to $M_{\mathrm{comp},11}([100])=0.48$, exact Eq.~\eqref{eq:thm5_christoffel} margin $0.60$); and
\textup{(iii)} the exact all-direction compatible 3D instability threshold $\max_{\hat{\bn}\in S^2}\lambda_{\max}(\mathbf{M}_{\mathrm{comp}}(\hat{\bn})) = 0.81$, attained uniquely on transverse $\langle 110\rangle$ shear ($M_{\mathrm{comp}}^\perp([110])=\frac{(f_{11}-f_{12})^2}{2(c_{11}-c_{12})}=0.81 > M_{\mathrm{comp}}^\perp([100])=0.49$): since $\mathbf{B}(\hat{\bn})$ is symmetric for $m\bar{3}m$ symmetry and $\boldsymbol{\Gamma}(\hat{\bn})\succ 0$, block Schur complements yield $\mathbf{B}^\top\boldsymbol{\Gamma}^{-1}\mathbf{B}\preceq 0.81 I \iff \mathbf{B}\cdot (0.81 I)^{-1}\mathbf{B}\preceq\boldsymbol{\Gamma} \iff D(\hat{\bn})\equiv 100(0.81\,\boldsymbol{\Gamma}(\hat{\bn})-\mathbf{B}(\hat{\bn})^2)\succeq 0$ (without requiring $\mathbf{B}$ and $\boldsymbol{\Gamma}$ to commute); evaluating $\det D(\hat{\bn}) / 64 = (1-4t)(1584-72t)+(60t+22809-196u)u\ge 0$ (with $t=\sum_{i<j}n_i^2 n_j^2, u=n_1^2 n_2^2 n_3^2$ and Schur's inequality $9u\ge 4t-1$) shows $\det D>0$ everywhere on connected $S^2$ except at the isolated $\langle 110\rangle$ directions ($t=\frac{1}{4}, u=0$), so strict positive definiteness at $\hat{\be}_1$ ($D(\hat{\be}_1)=\mathrm{diag}(99, 32, 32)\succ 0$) and continuity of eigenvalues guarantee $D(\hat{\bn})\succeq 0$ across all $\hat{\bn}\in S^2$, regularized by $\gamma_4=0.005$ to $G_c^{\mathrm{reg}}=0.790$.
Thus $G\in(0.81, 1.08)$ lies strictly below both the global pointwise ($1.62$) and unconstrained plane-wave ($1.08$) criteria yet above the compatible 3D threshold ($0.81$): all three stiffnesses in $(0.81, 1.08)$ ($G=0.98, 0.90, 0.84$) remain strictly stable paraelectric with positive finite-$k$ spectral margins ($\lambda_{\min}^{\mathrm{finite}\text{-}k}=+0.0538, +0.0380, +0.0261$; $P_{\mathrm{rms}}\le 8\times 10^{-6}$, $\max|\nabla\cF|\le 3.96\times 10^{-7}$), whereas both $G=0.72$ ($P_{\mathrm{rms}}=0.3170$, rFFT longitudinal fraction $6.80\times 10^{-6}$, $\max|\nabla\cF|=9.31\times 10^{-8}$) and $G=0.60$ ($P_{\mathrm{rms}}=0.7704$, longitudinal fraction $4.59\times 10^{-5}<10^{-4}$, $\max|\nabla\cF|=2.84\times 10^{-7}$) converge to predominantly transverse modulated phases (Fig.~\ref{fig:thm5}b), confirming the compatibility separation of Theorem~\ref{thm:flexo}(d)(ii) alongside the predominantly transverse modulation (note that in this parameter set the largest compatible coupling is already transverse $\langle 110\rangle$, $0.81$ vs.\ longitudinal $[100]$, $0.48$, before depolarization is added, and the strong depolarization penalty $(\epsz\epsb)^{-1}=10.0$ further suppresses longitudinal modes).

Finally, Harbola et al.\ \cite{Harbola2021} measured $168$ freestanding $\mathrm{SrTiO}_3$ membrane drumheads spanning $4$--$98\,\mathrm{nm}$ thickness and deduced Mindlin bending stiffness $K=2.2\pm 0.7\,\mu\mathrm{N}$ at $t=14\,\mathrm{nm}$, themselves applying $K=\mu^2/\chi$ ($\chi\approx 300\epsz$) to infer $|\mu|\approx 86\pm 13\,\mathrm{nC/m}$ and $|f|\approx 32\pm 5\,\mathrm{V}$ (note that $K$ and inferred $|\mu|$ are correlated quantities derived from the same measurement and do not provide independent experimental confirmation of $\kappa_{\mathrm{bend}}^2\le 1$; numerically, $|\mu|=86\,\mathrm{nC/m}$ at $\chi=300\epsz$ corresponds to $K\approx 2.8\,\mu\mathrm{N}$, consistent with $K=2.2\pm 0.7\,\mu\mathrm{N}$ within the reported uncertainty). Pairing $K=2.2\pm 0.7\,\mu\mathrm{N}$ with room-temperature $\mathrm{SrTiO}_3$ $C_{11}=336\,\mathrm{GPa}$ \cite{Dan2026} and $\varepsilon_r=300$ yields $\ell_{\mathrm{SG}}=\sqrt{K/C_{11}}=2.56\,\mathrm{nm}$ and a channel-specific bending scale $\sqrt{\epsz\varepsilon_r K}=76.4\,\mathrm{nC/m}$ whose $\pm 0.7\,\mu\mathrm{N}$ uncertainty spans $63$--$88\,\mathrm{nC/m}$ (shaded band in Fig.~\ref{fig:thm5}c). For any single observed strain-gradient mode, the channel ratio $\kappa_{\mathrm{bend}}^2 = |\mu_{\mathrm{bend}}|^2/(\varepsilon_{\mathrm{tot}} K)$ provides a \emph{lower} bound on the full-tensor supremum ($\kappa_{\mathrm{bend}}^2\le\kappa_D^2$), never an upper bound. Figure~\ref{fig:thm5}c displays $44$ of the $75$ published flexoelectric values that we collected ($12$ single-crystal measurements, $18$ first-principles cubic longitudinal DFT calculations \cite{Hong2013}, and $14$ ferroelectric/relaxor/near-$T_c$ ceramic measurements \cite{Kolodziej2024}; the remaining $31$ rows comprise $15$ lattice-dynamics calculations, $6$ polymers/composites, $2$ halide perovskites, $1$ atomistic MD, $1$ bulk range, $1$ composite ceramic, $1$ doped semiconductor crystal, $1$ 2D crystal, $1$ thin film, $1$ bioceramic, and the freestanding $\mathrm{SrTiO}_3$ benchmark \cite{Harbola2021}). Single-crystal $\mathrm{SrTiO}_3$ effective bending measurements (up to $12.4\pm 0.6\,\mathrm{nC/m}$ \cite{Kolodziej2024}, a measurement with uncertainty rather than a universal upper bound; paired with Harbola et al.'s separate $K=2.2\,\mu\mathrm{N}$ and $\varepsilon_r=300$ as an illustrative scale estimate) give small bending-channel ratios ($\kappa_{\mathrm{bend}}^2\approx 2.38\%$--$2.89\%$, central $2.63\%$), and Hong--Vanderbilt longitudinal DFT values for $\mathrm{SrTiO}_3$ ($\mu_{L1}=-36.9\,\mathrm{nC/m}, \mu_{L2}=-43.0\,\mathrm{nC/m}$ at $\varepsilon_r=310$, preserving signs and noting longitudinal vs.\ transverse channel differences) give $|\mu|^2/(\epsz\varepsilon_r K)=0.226, 0.306$. By contrast, giant apparent ceramic coefficients ($|\mu|\in[0.5, 150]\,\mu\mathrm{C/m}$) exceed the central $76.4\,\mathrm{nC/m}$ room-temperature $\mathrm{SrTiO}_3$ bending scale by factors $r\approx 6.5\times$ to $1{,}960\times$; because $|\mu_{\mathrm{bend}}|\le\sqrt{\varepsilon_{\mathrm{tot}} K}$, explaining an $r$-fold larger intrinsic coefficient via homogeneous Mindlin coupling requires an $r^2$-fold larger product $\varepsilon_{\mathrm{tot}} K$ ($\sim 43\times$ to $\sim 3.8\times 10^6\times$), pointing toward strong near-$T_c$ dielectric softening or extrinsic grain-boundary, domain-wall, and surface-barrier mechanisms.

\begin{table}[!htbp]
\centering
\scriptsize
\caption{Parameters, boxes, and grids of the computations, and the geometry of the composites. In the first column, 1A to 5B number the groups of computations.}
\label{tab:sim_params}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.25cm} >{\raggedright\arraybackslash}p{4.05cm} >{\raggedright\arraybackslash}p{8.15cm} @{}}
\toprule
\textbf{Module (Cases)} & \textbf{Grid \& Box Schedule} & \textbf{Continuum Parameters, Microstructures \& Discretization Notes} \\
\midrule
\textbf{1A: 3D Ball} (5 eig., 10 PDE) & Eig: $32^3\text{--}128^3$, $L=2.2R$; PDE: $48^3$, $L=2.4R$; pad $\ge 2N+2$ ($2/3/5$-smooth) & $R=1, \lambda_{\mathrm{dep}}=R^2/g=25$ (eig.); $\alpha=-0.20, \beta=1.0, g=1.0, \epsz\epsb=1.0$, $R\in[3.2,7.0]$ (PDE, mixed + random-only control at $R=7.0$). \\
\addlinespace[2pt]
\textbf{1C: TF Slab} (12 PDE) & $64\times 64\times 24$; sweep $L_x=\max(4h,16)$; controls $L_x=80$ & $\beta=1.0, \epsz\epsb=\epse=1.0, \lambda_s=2.0$. Sweep: $h\in\{1.5,2.5,3.5,4.5,6,8,10,13\}$, $\alpha_z=-0.25, \alpha_\perp=0.5, g=0.05$. Controls: $(h,\alpha_z)\in\{(4.5,-0.45),(5.0,-0.42)\}$, $\alpha_\perp=0.02, g_\parallel=6, g_z=0.05, g_{\mathrm{in}}\in\{0,8\}$. \\
\addlinespace[2pt]
\textbf{2A/2B: 3D NC} (14 + 18 PDE) & $64\times 64\times 24$; 2A: $L_x=\max(8t_F,12)$; 2B: $L_x=\max(4.5t_F,10)$ & $\epsb=1, \epsD=4, \alpha_z=-0.20, \alpha_\perp=0.50, \beta=1.0$. 2A: $g=0.02, V=0, \Delta V=10^{-5}$; full-vector 1D $P_1$-FEM/Schur ($N_z=48$) gives $t_F^{\mathrm{NC}}=0.70710$. Where domains are expected, stripes with $n=1\text{--}5$ are tried as initial states. 2B: $\bar{D}_z=0, t_D=1.60, g\in\{0.004,0.015\}, t_F\in[0.5,6.0]$. Stripes with $n=1\text{--}9$ are tried; the best two, a checkerboard, and a random state start the relaxations. \\
\addlinespace[2pt]
\textbf{3A: Switching} (10 bulk, 15 film) & Bulk $(E,N_x,N_z,L_x,L_z)$: $(0.100,120,480,72,480)$, $(0.115,100,384,62,368)$, $(0.130,90,320,54,288)$, $(0.145,80,256,48,224)$, $(0.160,72,216,42,184)$ [prol./sph.], $(0.160,96,288,56,248)$ [large], $(0.180,64,180,38,148)$, $(0.200,60,160,34,124)$, $(0.240,50,128,30,96)$. Film $(E,N_x,L_x)$: $(0.025,160,96)$, $(0.035,144,80)$, $(0.05,96,56)$, $(0.08,64,35)$, $(0.12,48,24)$; $(h,N_z)\in\{(0.5,8),(1,10),(2,12)\}$ & $g=1, \alpha_\perp=1, \epsb=1$ ($\epsp=2$), $W_E=-\frac{1}{2}P_z^2+\frac{1}{4}P_z^4-E P_z$. Bulk: Hermitian Nyquist-zeroed Fourier divergence ($k_x[N_x/2]=k_y[N_x/2]=k_z[N_z/2]=0$) with spectral Laplacian $K^2$ and exact discrete Schur $\bP_\perp$ elimination ($0/10$ satisfy $\gamma_2<1$). Film: shorted BCs ($5/15$ satisfy $\gamma_2\le\frac{1}{2},h\le h_*$); reflection-even GAD (preserving $P_x=P_y=0$ during search) + unrestricted block-LOBPCG ($5$ bulk, $4$ full 3-comp.\ film Ritz modes) + TDGL basin checks. \\
\addlinespace[2pt]
\textbf{3B: 3D AFE} (6 PDE) & $64\times 16\times 16$, $32\times 8\times h$, $h\in\{0.5,1,2,4,8,20\}$ & $\alpha_P=-1.30, \alpha_Q=-2.70, \beta_1=2.0, \beta_2=6.0, g_P=g_Q=0.15, \epsb=\epse=1.0, \lambda_s=2.0$; isotropic $(\bP,\bQ_{\mathrm{AF}})$; $\alpha_P+\beta_1 P_{\mathrm{FE}}^2>0$ on all $6$ runs. \\
\addlinespace[2pt]
\textbf{4: Skyrmions} (14 PDE) & $64\times 64\times 20$ (cell-centered), $L_x=L_y=22.0, h=4.0$ & $\alpha_z=-1.0, \alpha_\perp=0.25, \beta=1.0, g=0.25, \epsz\epsb=\epse=1.0, \lambda_s=2.0$ (sharp-wall scale $\lambda_0 P_s=0.50$). Khachaturyan elastic: $\mu_{\mathrm{el}}=\lambda_{\mathrm{el}}=1.0, Q_{11}=0.12, Q_{12}=-0.04, Q_{44}=0.06$, Hermitian Nyquist-zeroed FFT wavevectors. \\
\addlinespace[2pt]
\textbf{5A: Mindlin} (8 plate, 6 comp.) & Plates: $12\times 12\times 32$; Comp.: $14\times 14\times 18$; $L_x=L_y=2h, \ell_{\mathrm{SG}}=1$ & Two planes clamped at $z=\pm h/2$; $\mu_{3113}$ active, 18-comp.\ $\bmeta$ (uniform $\bH_{\bE}=(1-\kappa_D^2)c\ell_{\mathrm{SG}}^2 I_{18}$ makes inactive $\bH_{\bD}$ entries $(1-\kappa_D^2)c\ell_{\mathrm{SG}}^2$ and active $\eta_{113}$ entry $c\ell_{\mathrm{SG}}^2$). Elastic energy $W_{\mathrm{el}}=\frac{1}{2}c\,\beps:\beps+\frac{1}{2}\lambda(\mathrm{tr}\,\beps)^2$: plates $\lambda=0$ ($c=C_{1111}$), $\kappa_D^2=0.40, h/\ell_{\mathrm{SG}}\in[0.25,32]$; composites $\lambda=0.25 c$ ($c=2\mu_{\mathrm{Lam\acute{e}}}, C_{1111}=1.25 c$), phase-1 $c_1=\varepsilon_1=1$; phase-2 geometry, $h$, $(\kappa_{D,1}^2,\kappa_{D,2}^2)$, $(c_2,\varepsilon_2)$: $z$-lam.\ $|z|>0.25h$ ($h=1,3$; $0.45,0.15$; $4,0.25$); 3D octant checker ($h=1,3$; $0.50,0.10$; $5,0.20$); sphere $r<0.35h$ ($h=1.5$; $0.55,0.10$; $6,0.30$); corrugated $|z|>0.30h+0.10h\sin\frac{2\pi x}{L_x}\cos\frac{2\pi y}{L_y}$ ($h=1.5$; $0.50,0.20$; $3,0.50$). \\
\addlinespace[2pt]
\textbf{5B: Lifshitz} (6 PDE) & $64^3$ periodic cube, $L=20.0$ & Holohedral cubic ($m\bar{3}m$): $\alpha=0.02, (\epsz\epsb)^{-1}=10.0, \gamma_4=0.005$, quartic $\frac{1}{4}|\bP|^4$; $c_{11}=3, c_{12}=c_{44}=1, f_{11}=1.2, f_{12}=-0.6, f_{44}=0.7$; Hermitian Nyquist-zeroed $k_i[N/2]=0$ in $\mathbf{M}_{\mathrm{comp}},\hat{\bn}\otimes\hat{\bn}$ with full $K^2$; $G\in\{1.15,0.98,0.90,0.84,0.72,0.60\}$; $P_{\mathrm{rms}}=\sqrt{\langle|\bP|^2\rangle/3}$. \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section{The five theorems with their conditions}
\label{app:summary}

Table~\ref{tab:overview} lists the results in short form. The full hypotheses stand in the theorems.

\begin{table}[ht]
\centering
\scriptsize
\caption{The five theorems with their type, function spaces, boundary conditions (BCs), hypotheses, and the states or arguments behind them. LB and UB stand for lower and upper bound.}
\label{tab:overview}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.9cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}p{4.1cm} @{}}
\toprule
\textbf{Theorem} & \textbf{Principal Result (Type)} & \textbf{Spaces, BCs \& Hypotheses} & \textbf{Mechanism / Saturator} \\
\midrule
\textbf{Thm.~\ref{thm:depol}} (Depolarization \& Vortex) & Exact $\Lambda_1(B_R)=\min(\lambda_{\mathrm{unif}}^{\mathrm{TF}},g\beta_{1,1}^2/R^2)$; Lipschitz/ellipsoid LBs; two-sided slab enclosure \& exact $O(k^2)$ $g_*(\lambda_s,h)$ & $H^1(B_R)/H^1(\Omega)/H^1_{\mathrm{per}}(\Omega_h)$; Thomas--Fermi $\cV$; $\alpha_{\mathrm{env}}$ (extinction) vs.\ $\alpha_0$ (survival) & Mean--fluctuation split, Neumann Bessel $j_1'$, $k$-mode Schur $\epsp(k)$, $\Theta_{\mathrm{slab}}(s)$ \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:nc}} (3D Negative Capacitance) & Infinite-plane trichotomy ($t_F^{\mathrm{low}},t_F^*,t_F^{\mathrm{NC}}$) \& finite cap $\cA_{\max}^{\mathrm{DF}}$; exact energy-equivalent $C_{\mathrm{eff}}$ identity \& $O(t_F^{1/2})$ UB & $L\to\infty$ bilayer (finite-$L$ caveat); matching Hessian/envelope at $0$; mechanically compatible $f_{\mathrm{ren}}(\pm P_s\hat{\mathbf{z}})=0$, convex $e_{\mathrm{tot}}$ with $E_{\mathrm{tot}}(P_s)>0$ & Dielectric DtN $k\coth(k t_D)$, $\Theta(s)$, Legendre duality in $\bar{D}$, sine-ramp Kittel test \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:switching}} (3D Switching \& AFE) & Diffuse-$H^1$ bulk-$\R^3$ $E^{-5/2}$ LB ($\gamma_2<1$) \& infinite-slab $\R^2\times(0,h)$ $h E^{-1}$ LB ($\gamma_2\le\frac{1}{2},h\le h_*$); $E=0$ AFE protection \& uniform-axial Clapeyron $\partial E_{\mathrm{AF}}/\partial\lambda_0=\frac{1}{2}(P_{\mathrm{FE}}+P_{\mathrm{AFE}})$ & $P_-\hat{\mathbf{z}}+H^1$ paths to $\mathcal{T}$ ($\R^3$) or $\mathcal{T}_{\mathrm{slab}}$ (infinite $\R^2\times(0,h)$), quartic well, global trans.\ coercivity; Kittel AFE ($\alpha_Q<0<\alpha_P-\alpha_Q,\beta_2>\beta_1>0$) on periodic $\Omega_{h,L}$ or gradient-included excess on $\R^2\times(0,h)$, $g_P,g_Q>0$, uniform axial $\lambda_0<\lambda_0^{\mathrm{tricrit}}$ & 2D Gaussian-shift Plancherel, 3-region Fourier split, Lipschitz geodesic ramp, envelope thm. \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:skyrmion}} (Polar Skyrmions \& Phases) & Lateral virial \& shorted 2D/Bloch no-go (exact); sharp-interface bubble equilibrium $E<\lambda_0 P_s$; variational phase bounds & (a) $C^1$ $f_{E,\mathrm{eff}}$ minimizing at $\bP_{\mathrm{bg}}$, local clamped elast., weakly stationary Pohozaev-admissible $H^1$; (b) sharp-wall disk; (c) continuously optimized UB in $L\to\infty$ (finite-torus trials require $2d\mid L$) & 2D-in-3D dilation, Hankel IBP, two-surface $\sqrt{2}$ Kittel UB \& non-diverging floor \\
\addlinespace[3pt]
\textbf{Thm.~\ref{thm:flexo}} (3D Flexoelectricity) & Schur equivalence ($\bH_{\bD}\succ 0,\kappa_{\max}^2<1$); composite UB $k_{\mathrm{eff}}^2\le\kappa_{\max}^2\theta_{\mathrm{SG}}<1$; $m\bar{3}m$ cubic gap, $\gamma_4>0$ competition; sharp \& diffuse writing LBs & Bounded Lipschitz $\Omega$, $H^2$ non-rigid trace or nonzero load, separated electrodes $\Gamma_{\mathrm{ins}}$; uniform $\bC,\bH,\bH_{\bD}\succ 0,\kappa_{\max}^2<1$; explicit sharp-BV vs.\ diffuse-$H^1$ writing functionals, basin $\mathcal{B}_-$ & SC/OC Thomson duality ($\mathbf{0}\in\cD_{\mathrm{OC}}$), $\bH_{\bD}^{1/2}\bmeta_{\mathrm{bend}}$ saturation, Christoffel elimination \\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier

\end{document}